\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools}
\usepackage{booktabs,microtype,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{20,70,150}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\mathtoolsset{showonlyrefs}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}

\newtheorem{definition}[lemma]{Definition}

\theoremstyle{remark}

\newcommand{\Cinf}{\mathbb C_\infty}

\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\kinf}{k_\infty}
\newcommand{\Fq}{\mathbb F_q}

\newcommand{\FF}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\HF}{\operatorname{HF}}
\newcommand{\Max}{\operatorname{Max}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\U}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\cK}{\mathcal K}
\newcommand{\cO}{\mathcal O}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fq}{\mathfrak q}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fP}{\mathfrak P}

\newcommand{\Dt}[1]{\mathcal D_t^{[#1]}}
\newcommand{\Kinf}{K_\infty}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Y}{\mathcal Y}
\newcommand{\GG}{\mathcal G}
\newcommand{\rank}{\operatorname{rank}}

\newtheorem{fact}[lemma]{Fact}
\theoremstyle{plain}
\newtheorem{theoremsec}[lemma]{Theorem}

\title{A Unified Schanuel Inequality for Drinfeld Modules}
\author{Aleksandar Todorov\\
\small Faculty of Science and Engineering, University of Groningen\\
\small Broerstraat 5, Groningen, 9712 CP, the Netherlands\\
\small \href{mailto:atodorov.rs@gmail.com}{atodorov.rs@gmail.com}}
\date{}

\begin{document}
\maketitle
\vspace{0.5em}

\begin{abstract}
Let $q$ be a prime power, let $\mathbb{F}_q$ be the finite field with $q$ elements and let $k=\mathbb{F}_q(\theta)$. We prove a lower bound for the transcendence degree of the values of exponentials of Drinfeld modules that contains, in a single statement, an analogue of Schanuel's conjecture for numbers and an analogue of Ax's theorem for formal families. The arguments may be arbitrary elements of the completed algebraic closure $\mathbb{C}_\infty$ of $\mathbb{F}_q((1/\theta))$, formal power series over any algebraically closed field containing $k$, or formal families of elements of $\mathbb{C}_\infty$, and a family of dimension $h$ contributes $h$ to the bound. The theorem also takes into account the derivatives of the exponential with respect to $\theta$ of every order, which may differ from one argument to the next, several Drinfeld modules at once, and the relations forced by endomorphisms, periods and purely inseparable restriction of scalars. As consequences, we prove Denis's analogue of Schanuel's conjecture for the Carlitz exponential together with its strengthening by derivatives of all orders, an Ax-Schanuel theorem for the Carlitz exponentials of several ranks that covers numbers and formal families at once, and Schanuel inequalities with derivatives for Drinfeld modules of every rank. We also show that the iterates of the Carlitz exponential at $1$ are algebraically independent. The proof uses a recently introduced method, which transfers algebraic relations among the values to relations among generating functions along the backward Frobenius orbit of $\theta$, which we generalize to formal families and derivatives of every order. The results of this paper are formally verified in the Lean~4 proof assistant.
\end{abstract}
\vspace{0.8em}

\vspace{1em}

\section{Introduction}\label{sec:intro}

Schanuel's conjecture is a fundamental statement about the values of the exponential function. It predicts that if complex numbers $z_1,\ldots,z_n$ are linearly independent over $\mathbb Q$, then
\begin{equation*}
 \trdeg_{\mathbb Q}\mathbb Q\bigl(z_1,\ldots,z_n,e^{z_1},\ldots,e^{z_n}\bigr)\geq n,
\end{equation*}
where $\trdeg_FE$ denotes the transcendence degree of a field extension $E/F$ \cite{lang1966}. It contains the transcendence of $e$ and $\pi$ and the Lindemann-Weierstrass theorem \cite{hermite1873,lindemann1882} as special cases. In 1971, Ax proved the analogous statement for power series \cite{ax_on_schanuels}. If $f_1,\ldots,f_n\in t\mathbb C[[t]]$ are linearly independent over $\mathbb Q$, then the transcendence degree of $\mathbb C(f_1,\ldots,f_n,e^{f_1},\ldots,e^{f_n})$ over $\mathbb C$ is at least $n+1$. The two bounds differ by one, and the difference has a geometric meaning. The power series $f_1,\ldots,f_n$ describe a family of points of dimension one, whereas a tuple of numbers is a single point, that is, a family of dimension zero. For families of higher dimension, Ax's theorem gives $n$ plus the dimension of the family. Both statements are therefore instances of a single inequality, in which the arguments vary in a family of dimension $h$, the base field is $\mathbb Q$ when the family is a point and $\mathbb C$ when it is formal, and the bound is $n+h$.

In this paper we prove an inequality of this kind in the arithmetic of function fields of positive characteristic, where the exponential function is replaced by the exponentials of Drinfeld modules. Let $q$ be a power of a prime $p$, let $\Fq$ be the finite field with $q$ elements and let $\theta$ be an indeterminate. We define $k=\Fq(\theta)$ and $\kinf=\Fq((\theta^{-1}))$, normalized by $\abs\theta=q$. We denote by $\Cinf$ the completion of an algebraic closure of $\kinf$ and by $\bar k$ the algebraic closure of $k$ in $\Cinf$. The Carlitz exponential is
\begin{equation*}
 e_C(z)=\sum_{j\geq0}\frac{z^{q^j}}{D_j},
\end{equation*}
where $D_0=1$ and $D_j=(\theta^{q^j}-\theta)D_{j-1}^q$ for $j\geq1$. It is an entire $\Fq$-linear function on $\Cinf$ which satisfies $e_C(\theta z)=\theta e_C(z)+e_C(z)^q$, and its kernel is $\Fq[\theta]\widetilde\pi$ for the Carlitz period $\widetilde\pi$ \cite{carlitz1935,goss1996}. The elements $e_C(1)$ and $\widetilde\pi$ are the function field analogues of $e$ and $2\pi i$.

In 1995, Denis proposed an analogue of Schanuel's conjecture for the Carlitz exponential \cite{denis1995}. In the form stated by Pellarin \cite[Conjecture~2.1]{pellarin2017}, it predicts that if $u_1,\ldots,u_n\in\Cinf$ are linearly independent over $k$, then
\begin{equation}\label{eq:denis}
 \trdeg_kk\bigl(u_1,\ldots,u_n,e_C(u_1),\ldots,e_C(u_n)\bigr)\geq n.
\end{equation}
Denis also proposed a strengthening in which the derivatives of $e_C$ with respect to $\theta$ are adjoined. For an integer $a\geq0$, let $e_C^{[a]}$ be the series obtained from $e_C$ by replacing each coefficient $1/D_j$ by its hyperderivative of order $a$ with respect to $\theta$, that is, by the coefficient of $w^a$ in the expansion of $1/D_j(\theta+w)$ in powers of $w$. In particular $e_C^{[0]}=e_C$. The strengthened conjecture \cite{denis1995}, \cite[Conjecture~2.2]{pellarin2017} predicts that for $u_1,\ldots,u_n$ as above,
\begin{equation}\label{eq:denis-der}
 \trdeg_kk\bigl(u_i,e_C^{[a]}(u_i):1\leq i\leq n,\ 0\leq a\leq N\bigr)\geq(N+1)n
\end{equation}
for $N=p-1$. For orders below $p$ the ordinary derivatives with respect to $\theta$ differ from the hyperderivatives by invertible factorials, so it does not matter which of them is used. It is natural to expect \eqref{eq:denis-der} for every $N\geq0$.

Several cases of these conjectures were known. When the arguments are algebraic over $k$, the inequality \eqref{eq:denis} is the analogue of the Lindemann-Weierstrass theorem proved by Thiery \cite{thiery1995}, and when the values $e_C(u_i)$ are algebraic it is Papanikolas's theorem on Carlitz logarithms \cite[Theorem~1.2.6]{papanikolas2008}, proved with the criterion of Anderson, Brownawell and Papanikolas \cite{abp2004}. In 1995, Denis established the algebraic independence of $e_C(1)$ and $\widetilde\pi$ for $q\geq3$ \cite[Corollary~2(a)]{denis1995}, a result first announced in \cite{denis1993cras}, and Todorov proved this for every $q$, together with \eqref{eq:denis-der} for algebraic arguments and every $N$, even with $\widetilde\pi$ adjoined \cite{todorov2026factorial}. Recently, Baker proposed a proof of \eqref{eq:denis} for arbitrary arguments \cite[Theorem~1]{baker2026frobenius}, by a new method that transfers relations among special values to relations among functions along the backward Frobenius orbit $\theta,\theta^{1/q},\theta^{1/q^2},\ldots$, and extended it to Drinfeld modules of every rank \cite{baker2026rank}. As Baker notes, his theorem does not cover the forms with derivatives \cite[Section~1.3]{baker2026frobenius}. On the functional side, analogues of Ax's theorem in positive characteristic were proved by Kowalski and by Binyamini, Novikov and Saettone \cite{kowalski2012,kowalski2019,bns2026pilazannier,bns2026j}. For the Carlitz exponential, such an analogue was obtained independently and concurrently by Baker \cite[Theorem~3.1]{baker2026quasiminimality} and by Todorov \cite{todorov2026ax}, whose theorem also covers the Carlitz exponentials of several ranks and their hyperderivatives over an arbitrary algebraically closed field containing $k$.

Our main theorem combines these directions. It gives one lower bound which holds for numbers over $k$ and for formal families over an algebraically closed field, in which a family of dimension $h$ contributes $h$, and which takes into account derivatives of every order, chosen separately for each argument, several Drinfeld modules at once and the relations forced by their endomorphisms and periods. Each of the results on the Carlitz exponential mentioned above is a special case, and so are the conjecture \eqref{eq:denis-der} for every $N$ and an Ax-Schanuel theorem for families of values of the Carlitz exponentials of several ranks.

\subsection{Drinfeld modules and their observations}\label{ssec:intro-drinfeld}

Let $Q_0$ be a power of $q$ and let $T$ be an indeterminate. A Drinfeld module of rank $r\geq1$ over $\FF_{Q_0}[T]$ is given by an additive polynomial
\begin{equation*}
 \phi_T(Z)=\theta Z+\sum_{j=1}^r\kappa_jZ^{Q_0^j},\qquad\kappa_1,\ldots,\kappa_r\in\bar k,\quad\kappa_r\neq0.
\end{equation*}
Every polynomial in $T$ with coefficients in $\FF_{Q_0}$ then acts on the additive group by composition and addition, with constants acting by multiplication. The exponential $e_\phi$ of $\phi$ is the unique power series of the form $e_\phi(Z)=\sum_{n\geq0}c_nZ^{Q_0^n}$ with $c_0=1$ that satisfies $e_\phi(\theta Z)=\phi_T(e_\phi(Z))$. It defines an entire $\FF_{Q_0}$-linear function on $\Cinf$ whose kernel $\Lambda_\phi$ is a discrete $\FF_{Q_0}[\theta]$-submodule of rank $r$, the period lattice \cite[Chapter~4]{goss1996}. The Carlitz module $C$ is the case $Q_0=q$, $r=1$ and $\kappa_1=1$. More generally, for an integer $r\geq1$ we write $C^{(r)}$ for the Carlitz module of $\FF_{q^r}$, the module over $\FF_{q^r}[T]$ with $C^{(r)}_T(Z)=\theta Z+Z^{q^r}$, and $e_r$ for its exponential. Thus $e_1=e_C$, and $e_r$ is the Carlitz exponential of the larger constant field $\FF_{q^r}$.

A Drinfeld module of rank $r$ has, besides its exponential, quasi-periodic functions, and the values we study include these and their derivatives. For $1\leq j\leq r$ and $a\geq0$, let $\gamma_{\phi,j,a}$ be the entire additive series
\begin{equation}\label{eq:gamma}
 \gamma_{\phi,j,a}(Z)=\sum_{n\geq0}\frac{c_n^{Q_0^j}Z^{Q_0^{n+j}}}{\bigl(\theta^{Q_0^{n+j}}-\theta\bigr)^{a+1}}.
\end{equation}
For a positive integer $l$ and an argument $u$, the \emph{observation of length $l$} at $u$ is the tuple
\begin{equation*}
 \Y_{\phi,l}(u)=\bigl(u,\ e_\phi(u),\ \gamma_{\phi,j,a}(u):1\leq j\leq r,\ 0\leq a<l\bigr).
\end{equation*}
These series arise as Taylor coefficients of the Anderson generating functions of $\phi$, defined in Section~\ref{ssec:intro-method}, and $l$ is the number of Taylor coefficients retained. For $l=1$ the values $\gamma_{\phi,j,0}(u)$ with $j<r$ are the quasi-logarithms of $u$, and the last one is determined by the identity $\sum_j\kappa_j\gamma_{\phi,j,0}(u)=e_\phi(u)-u$. When the coefficients of $\phi$ are separable over $k$, the observation of length $l$ at $u$ generates over $\bar k$ the same field as $u$ together with the coefficient hyperderivatives of order less than $l$ of $e_\phi$ and of the quasi-periodic functions at $u$ (Lemma~\ref{tri}). For the Carlitz module of $\FF_{q^r}$ this field is $\bar k(u,e_r^{[a]}(u):0\leq a<l)$, where $e_r^{[a]}$ is obtained from $e_r$ by differentiating the coefficients as above.

A morphism $\phi\to\psi$ of Drinfeld modules over $\Fq[T]$ is an additive polynomial $P$ with $P\circ\phi_T=\psi_T\circ P$, and a nonzero morphism is an isogeny. The linear coefficient $dP$ of a nonzero morphism is nonzero and satisfies $P(e_\phi(u))=e_\psi((dP)u)$. The differentials of the endomorphisms of $\phi$ form a ring whose field of fractions $E_\phi$ is a finite extension of $k$, the endomorphism field. The $k$-vector space $k\Lambda_\phi$ spanned by the periods is an $E_\phi$-vector space of dimension $r/[E_\phi:k]$. For example, the endomorphisms of $C^{(r)}$ over $\Fq[T]$ are the polynomials $C^{(r)}_a$ with $a\in\FF_{q^r}[T]$, so its endomorphism field is $k_r=\FF_{q^r}(\theta)$ \cite[Theorem~5]{todorov2026ax}.

The endomorphism field can be inseparable over $k$, and then its inseparable degree enters the count. Let $m_\phi$ be the inseparable degree of $E_\phi$ over $k$. We show in Section~\ref{sec:norm} that $\phi$ is isogenous, by an isogeny with differential one, to a module $\phi'$ whose endomorphisms include an element $D$ with differential $\theta^{1/m_\phi}$ and $m_\phi$-fold composite $D^{\circ m_\phi}=\phi'_T$. Raising the coefficients of $D$ to the power $m_\phi$ gives a Drinfeld module $\phi^\natural$ of rank $r/m_\phi$ with separable endomorphism field $E_\phi^{m_\phi}$, whose exponential satisfies $e_{\phi^\natural}(u^{m_\phi})=e_{\phi'}(u)^{m_\phi}$. We call $\phi^\natural$ the \emph{normalization} of $\phi$. When $E_\phi$ is separable over $k$, we have $m_\phi=1$ and $\phi^\natural$ is isogenous to $\phi$.

\subsection{Families of arguments}\label{ssec:intro-families}

The arguments vary in formal families. Let $C$ be an algebraically closed field containing $\bar k$. A \emph{formal family} over $C$ is a quotient $S=C[[X_1,\ldots,X_b]]/\fp$ of a ring of formal power series by a prime ideal, together with elements $x_1,\ldots,x_n$ of its maximal ideal that topologically generate $S$, in the sense that substituting the $x_i$ defines a surjection from a ring of formal power series over $C$ onto $S$. Its dimension $h=\dim S$ is the Krull dimension, and we write $L$ for the field of fractions of $S$. We work in one of the following two settings.
\begin{enumerate}
\item[(N)] \emph{Numbers.} Here $C=\Cinf$, the arguments are $\xi_i=a_i+x_i$ with $a_i\in\Cinf$, and the base field is $B=k$. For an entire additive series $f$ with coefficients in $\bar k$ we define $f(\xi_i)=f(a_i)+f(x_i)$, which is the expansion of $f$ at $a_i$. Taking $S=\Cinf$, so that $h=0$ and all $x_i$ vanish, the arguments are arbitrary elements $a_i$ of $\Cinf$.
\item[(F)] \emph{Functions.} Here $C$ is arbitrary, the arguments are $\xi_i=x_i$, the base field is $B=C$, and additive series are evaluated by formal substitution.
\end{enumerate}
All fields generated by the values lie in $L$. For instance, in setting (F) with $S=C[[X]]$ and $x_1,\ldots,x_n\in XC[[X]]$, we have $h=1$, which is the situation of Ax's theorem. In setting (N), two arguments $X$ and $X+c$ with $c\in\Cinf$ nonzero form a family of dimension one, and over $k$ their difference $c$ and the difference $e_C(c)$ of their exponentials still carry transcendence degree.

\subsection{The main theorem}\label{ssec:intro-main}

Let $\phi_1,\ldots,\phi_n$ be Drinfeld modules as in Section~\ref{ssec:intro-drinfeld}, with repetitions allowed, let $l_1,\ldots,l_n\geq1$ be lengths, and let $\xi_1,\ldots,\xi_n$ be arguments in one of the two settings. To state the bound for modules over $\Fq[T]$ we transport all arguments to a common set of representative modules. We replace each $\phi_i$ by its normalization, the argument $\xi_i$ by $\xi_i^{m_i}$ and the length $l_i$ by $m_il_i$, where $m_i=m_{\phi_i}$. We then group the normalized modules into isogeny classes, indexed by $\lambda$, choose a representative $\psi_\lambda$ in each class and an isogeny from each member to it, and let $\beta_i$ be the differential of the isogeny from $\phi_i^\natural$. We also define
\begin{equation*}
 u_i=\beta_i\xi_i^{m_i},\qquad b_i=m_il_i.
\end{equation*}
Now, let $E_\lambda$ and $n_\lambda$ be the endomorphism field and the rank of $\psi_\lambda$. For $j\geq1$, let $W_{\lambda j}$ be the $E_\lambda$-vector space spanned by the $u_i$ with $i$ in the class $\lambda$ and $b_i\geq j$. In setting (N) let $P_\lambda=k\Lambda_{\psi_\lambda}$ be the rational period space, and in setting (F) let $P_\lambda=0$. We define
\begin{equation*}
 C_{\lambda j}=W_{\lambda j}\cap P_\lambda,\qquad d_{\lambda j}=\dim_{E_\lambda}\bigl(W_{\lambda j}/C_{\lambda j}\bigr),
\end{equation*}
so that $d_{\lambda j}$ counts the directions available at order $j-1$ that are independent modulo periods. Finally, in setting (N) let $g$ be the transcendence degree over $\bar k$ of the field generated by the observations $\Y_{\psi_\lambda,j}(c)$ with $c\in C_{\lambda j}$, for all $\lambda$ and $j$, and in setting (F) let $g=0$. Only finitely many levels $j$ are nonzero, and the field defining $g$ is generated by finitely many observations (Lemma~\ref{isog}).

\begin{theorem}[Main Theorem]\label{thm:main}
Let $\phi_1,\ldots,\phi_n$ be Drinfeld modules over $\bar k$, let $l_1,\ldots,l_n\geq1$, and let $\xi_1,\ldots,\xi_n$ be arguments in setting \textup{(N)} or \textup{(F)}, varying in a formal family of dimension $h$ with base field $B$. Then
\begin{equation}\label{eq:main}
 \trdeg_BB\bigl(\Y_{\phi_i,l_i}(\xi_i):1\leq i\leq n\bigr)\ \geq\ h+\Delta
\end{equation}
in each of the following two cases.
\begin{enumerate}
\item[(a)] If every $\phi_i$ is a Drinfeld module over $\Fq[T]$, then
\begin{equation*}
 \Delta=g+\sum_\lambda n_\lambda\sum_{j\geq1}d_{\lambda j}.
\end{equation*}
\item[(b)] If every $\phi_i$ is a Carlitz module $C^{(r_i)}$ for some $r_i\geq1$, regarded over $\FF_{q^{r_i}}[T]$, then
\begin{equation*}
 \Delta=\sum_{r\geq1}\sum_{j\geq1}\dim_{k_r}\Span_{k_r}\{\xi_i:r_i=r,\ l_i\geq j\}.
\end{equation*}
\end{enumerate}
\end{theorem}

In case (a), the number $\Delta$ does not depend on the choices made in the normalization, and it equals the transcendence degree of the Anderson generating functions underlying the observations (Theorem~\ref{joint}). The theorem therefore says that every algebraic relation among the generating functions that survives evaluation is accounted for, and that the evaluation adds the dimension of the family. A direction counted in $d_{\lambda j}$ contributes $n_\lambda$, the number of entries of a Taylor column of $\psi_\lambda$, at the order $j-1$. Linear relations among the arguments over the endomorphism field, relations with periods, isogenies and purely inseparable restriction of scalars are exactly the reasons for which the count drops. The period term $g$ is needed because the period fields of different modules can overlap. For instance the Carlitz period lies in the period field of every Drinfeld module over $\Fq[T]$ \cite[Section~1.5]{baker2026rank}.

Case (b) concerns the Carlitz exponentials of several ranks over their own constant fields, with arbitrary lengths. Viewed over $\Fq[T]$, the module $C^{(r)}$ has rank $r$, and the factor $n_\lambda=r$ in case (a) compensates the $r-1$ additional quasi-logarithms in its observations. Hence, when no linear combination of the arguments over $k_r$ is a period, case (b) follows from case (a) by discarding these quasi-logarithms, and this includes all of setting (F). When periods occur among the arguments, the period term $g$ involves the joint period field of the modules $C^{(r)}$ over $\Fq[T]$, which contains $\widetilde\pi$ for every $r$, and case (b) gives the sharper count.

\subsection{Consequences}\label{ssec:intro-consequences}

We now list the main consequences of Theorem~\ref{thm:main}. They are proved in Section~\ref{sec:consequences}. The first is the conjecture of Denis with derivatives of every order.

\begin{corollary}[Denis's conjecture with derivatives]\label{cor:denis}
Let $u_1,\ldots,u_n\in\Cinf$ be linearly independent over $k$ and let $l_1,\ldots,l_n\geq1$. Then
\begin{equation*}
 \trdeg_kk\bigl(u_i,e_C^{[a]}(u_i):1\leq i\leq n,\ 0\leq a<l_i\bigr)\geq l_1+\cdots+l_n.
\end{equation*}
In particular \eqref{eq:denis} holds, and \eqref{eq:denis-der} holds for every $N\geq0$.
\end{corollary}

For $N=0$ this is Baker's theorem \cite[Theorem~1]{baker2026frobenius}, and for $N=p-1$ it is the conjecture of Denis in the form of \cite[Conjecture~2.2]{pellarin2017}. For arguments that are not linearly independent, the right side becomes $\sum_{j\geq1}\dim_k\Span_k\{u_i:l_i\geq j\}$. The next consequence is an Ax-Schanuel theorem for families of values of the Carlitz exponentials of several ranks.

\begin{corollary}[Schanuel and Ax for Carlitz exponentials]\label{cor:carlitz}
Let $r_1,\ldots,r_n\geq1$ and $l_1,\ldots,l_n\geq1$, and let $\xi_1,\ldots,\xi_n$ be arguments in setting \textup{(N)} or \textup{(F)}, varying in a formal family of dimension $h$ with base field $B$. Then
\begin{equation*}
 \trdeg_BB\bigl(\xi_i,e_{r_i}^{[a]}(\xi_i):1\leq i\leq n,\ 0\leq a<l_i\bigr)
 \geq h+\sum_{r\geq1}\sum_{j\geq1}\dim_{k_r}\Span_{k_r}\{\xi_i:r_i=r,\ l_i\geq j\}.
\end{equation*}
\end{corollary}

In setting (F) with lengths that are constant on each rank, this is the main theorem of \cite{todorov2026ax}, and for a single rank and length one it is the analogue of Ax's theorem for the Carlitz exponential. In setting (N) with $S=\Cinf$ and a single rank it is Corollary~\ref{cor:denis}. In setting (N) with $h>0$ it treats translated families of numbers, in which constants and moving arguments occur together.

For Drinfeld modules of higher rank, the most transparent case of Theorem~\ref{thm:main} is that of a single module. Let $\phi$ be a Drinfeld module of rank $r$ over $\Fq[T]$ with endomorphism field $E=E_\phi$, and for $j\geq1$ let $\rho_j$ be the dimension of the $E$-vector space spanned by the arguments $\xi_i$ with $l_i\geq j$.

\begin{corollary}[Drinfeld modules of every rank]\label{cor:single}
In both settings,
\begin{equation*}
 \trdeg_BB\bigl(\Y_{\phi,l_i}(\xi_i):1\leq i\leq n\bigr)\geq h+r\sum_{j\geq1}\rho_j,
 \qquad
 \trdeg_BB\bigl(\xi_i,e_\phi(\xi_i):1\leq i\leq n\bigr)\geq h+\rho_1.
\end{equation*}
If the coefficients of $\phi$ are separable over $k$, then
\begin{equation*}
 \trdeg_BB\bigl(\xi_i,e_\phi^{[a]}(\xi_i):1\leq i\leq n,\ 0\leq a<l_i\bigr)\geq h+\sum_{j\geq1}\rho_j.
\end{equation*}
\end{corollary}

For numbers and length one, the first two inequalities are parts of a theorem of Baker \cite[Theorem~A]{baker2026rank}. Adjoining the observations of length $l$ at a basis of the period lattice, the bound becomes $h+lr^2/[E:k]+lrd$, where $d$ is the dimension of the span of the remaining arguments modulo $k\Lambda_\phi$. For algebraic exponential values and $h=0$ this is an equality, and for $l=1$ it is the count of Chang and Papanikolas for periods and logarithms of Drinfeld modules \cite[Theorems~1.2.2 and~1.2.3]{changpapanikolas2012}. For algebraic arguments, hyperderivatives of periods, logarithms and quasi-logarithms were treated by Namoijam \cite[Theorems~1.1.3 and~1.1.4]{namoijam2025} and, for Anderson modules, by Maurischat and Namoijam \cite[Theorem~E]{maurischatnamoijam2026}.

Taking periods among the arguments gives results on the Carlitz period. The period $\widetilde\pi$ lies in $\kinf(\lambda_\theta)$, where $\lambda_\theta^{q-1}=-\theta$, and the hyperderivatives with respect to $\theta$ extend uniquely from $k$ to this field \cite{maurischat2022}. We write $\widetilde\pi^{(a)}$ for the hyperderivative of order $a$ of $\widetilde\pi$.

\begin{corollary}[Carlitz periods]\label{cor:periods}
Let $\alpha_1,\ldots,\alpha_n\in\bar k$ be linearly independent over $k$, and let $l_0,l_1,\ldots,l_n\geq1$. Then the elements
\begin{equation*}
 \widetilde\pi^{(a)}\quad\text{and}\quad e_C^{[a]}(\alpha_i),
\end{equation*}
where $0\leq a<l_0$ in the first case and $1\leq i\leq n$, $0\leq a<l_i$ in the second, are algebraically independent over $k$. In particular, $\widetilde\pi$ and all its hyperderivatives are algebraically independent over $k$, and $e_C(1)$ and $\widetilde\pi$ are algebraically independent over $k$ for every $q$.
\end{corollary}

The algebraic independence of $\widetilde\pi$ and its hyperderivatives is a theorem of Maurischat \cite[Theorem~0.1]{maurischat2022}, that of $e_C(1)$ and $\widetilde\pi$ is due to Denis for $q\geq3$ \cite[Corollary~2(a)]{denis1995} and to Todorov for every $q$ \cite{todorov2026factorial}, and the case $l_0=1$ with equal lengths $l_1=\cdots=l_n$ is \cite[Theorem~5]{todorov2026factorial}. Without the period, the corollary contains Thiery's theorem \cite{thiery1995}, and the case in which the roles of the arguments and the values are exchanged gives Papanikolas's theorem \cite{papanikolas2008}. Since the arguments in Corollary~\ref{cor:denis} are arbitrary, the inequality can also be iterated.

\begin{corollary}[Iterated exponentials]\label{cor:iterations}
Let $z_0=1$ and $z_{i+1}=e_C(z_i)$ for $i\geq0$. Then $z_1,\ldots,z_n$ are algebraically independent over $k$ for every $n\geq1$.
\end{corollary}

In Section~\ref{sec:consequences} we prove a version for trees of values of the exponential and the quasi-periodic functions of a Drinfeld module of any rank, with derivatives whose order may change from vertex to vertex, which extends \cite[Theorem~C]{baker2026rank}. Finally, Theorem~\ref{thm:main} bounds the dimension of analytic subvarieties of graphs. Let $\mathbb B$ be a closed polydisc over $\Cinf$ with input coordinates $U_1,\ldots,U_n$, and let $\varphi(U)$ be the tuple of the functions $e_{r_i}^{[a]}(U_i)$ for $0\leq a<l_i$, as in Corollary~\ref{cor:carlitz}.

\begin{corollary}[Analytic subvarieties of graphs]\label{cor:intersections}
Let $W$ be an algebraic set over $\bar k$ in the coordinates $(U,\varphi)$, and let $Y$ be an irreducible component of the analytic subset of $\mathbb B$ defined by the equations $P(U,\varphi(U))=0$ for $P$ in the ideal of $W$. If for every $r$ the coordinates $U_i$ with $r_i=r$ are linearly independent over $k_r$ as functions on $Y$, then
\begin{equation*}
 \dim W\geq\dim Y+l_1+\cdots+l_n.
\end{equation*}
\end{corollary}

Thus an algebraic set can meet the graph of these functions in an analytic set of unexpectedly large dimension only if the coordinates satisfy a linear relation over $k_r$. In Section~\ref{sec:consequences} we also give a form of Theorem~\ref{thm:main} for several modules in which the joint field of periods is adjoined, which recovers the bounds of \cite[Theorem~D]{baker2026rank}.

\subsection{The method}\label{ssec:intro-method}

The proof has a numerical half and a functional half. Both concern the Anderson generating functions. Let $\phi$ be a Drinfeld module over $\FF_{Q_0}[T]$ and let $t$ be a new variable. For an argument $u$ we define
\begin{equation*}
 f_{\phi,u}(t)=\sum_{b\geq0}e_\phi\Bigl(\frac{u}{\theta^{b+1}}\Bigr)t^b,\qquad
 G_{\phi,u}=\bigl(\sigma f_{\phi,u},\sigma^2f_{\phi,u},\ldots,\sigma^rf_{\phi,u}\bigr)^{\mathsf t},
\end{equation*}
where $\sigma$ raises the coefficients of a power series in $t$ to the power $Q_0$. Let $\Dt a$ be the hyperderivative of order $a$ with respect to $t$, and write $\GG_{\phi,l}(u)$ for the tuple of the columns $\Dt aG_{\phi,u}$ with $0\leq a<l$. The column $\Dt aG_{\phi,u}$ converges at $t=\theta$, and its entries there are the values $\gamma_{\phi,j,a}(u)$ of \eqref{eq:gamma}, although $f_{\phi,u}$ itself may have a pole at $\theta$. The numerical half of the proof is the following transfer theorem.

\begin{theorem}[From functions to numbers]\label{thm:transfer}
Let $\phi_1,\ldots,\phi_n$ be Drinfeld modules over $\bar k$, possibly over different rings $\FF_{Q_i}[T]$, let $l_1,\ldots,l_n\geq1$ and let $\xi_1,\ldots,\xi_n$ be arguments in setting \textup{(N)} or \textup{(F)}. Then
\begin{equation}\label{master}
 \trdeg_BB\bigl(\Y_{\phi_i,l_i}(\xi_i):i\bigr)\ \geq\ h+\trdeg_{L(t)}L(t)\bigl(\GG_{\phi_i,l_i}(\xi_i):i\bigr),
\end{equation}
where the field on the right is formed inside $L((t))$. Moreover, let $\mathcal D$ be a collection of entire power series in the input variables with coefficients in a single finite extension of $k$, such that $D(\xi)\neq0$ for every $D\in\mathcal D$, and let $d\geq0$. Suppose that for every complete algebraically closed extension $M$ of $\Cinf$ and every $u\in M^n$ with $D(u)\neq0$ for all $D\in\mathcal D$ one has $\trdeg_{M(t)}M(t)(\GG_{\phi_i,l_i}(u_i):i)\geq d$. Then the left side of \eqref{master} is at least $h+d$.
\end{theorem}

In setting (N), the field on the right of \eqref{master} already contains all arguments and all values on the left, so only algebraic independence in the new variable $t$ has to be proved. The content of the theorem is that this independence survives evaluation at $t=\theta$, with an additional contribution from the dimension of the family. For arbitrary functions even the first assertion would fail, since multiplication by $t-\theta$ preserves functional independence and destroys all values. The reason it holds here is the Frobenius structure. For the Carlitz module, comparison of coefficients gives $\sigma f_{C,u}=(t-\theta)f_{C,u}+e_C(u)$. Hence $G=\sigma f_{C,u}$ satisfies $\sigma G=(t-\theta^q)G+e_C(u)^q$ and $G(\theta)=e_C(u)-u$. Once the pair $(u,e_C(u))$ is known, iteration determines the values
\begin{equation*}
 (\sigma^NG)(\theta)=G\bigl(\theta^{1/q^N}\bigr)^{q^N}
\end{equation*}
by polynomial operations, and these are values of one analytic function at the distinct points $\theta^{1/q^N}$ of the backward Frobenius orbit. Over a discretely valued field, the powers of $\theta^{1/q^N}$ of low degree have absolute values in distinct cosets of the value group, so a polynomial of small degree cannot vanish at $\theta^{1/q^N}$ without vanishing identically. This genericity of the backward orbit is the principle proposed by Baker \cite[Section~1.2]{baker2026frobenius}. We give a complete proof in Sections~\ref{sec:idea} to~\ref{sec:transfer}. The directions of the family are marked by additional variables with transcendental residues, and an interpolation estimate along the backward orbit (Lemma~\ref{lem:interpolation}) controls polynomials in all of them at once. The new ingredient is a specialization argument which reduces an arbitrary formal family, over a field that carries no topology, to an isolated point over a discretely valued field without losing the dimension of the family (Section~\ref{sec:specialization}). Ultrafilters on the set of degrees organize the approximate algebraic relations that replace Liouville inequalities.

The functional half computes the right side of \eqref{master}. For modules over $\Fq[T]$, we compute it from the Galois action on the division towers $e_\phi(u/\theta^b)$, which are the Taylor coefficients of $f_{\phi,u}$ at $t=0$. The linear part of this action is controlled by Pink's open image theorem \cite[Theorem~0.2]{pink1997}, and the translations by a Kummer argument at the prime $T$, following Baker \cite[Sections~4 and~7]{baker2026rank}. The Taylor coefficients enter through the topology of $\Fq((t))$, and restriction of scalars of inseparable degree $m$ turns length $l$ into length $ml$ (Lemma~\ref{reshape}). For the Carlitz exponentials of several ranks we give an elementary proof by difference equations, which separates the ranks by the divisors of the generating functions along Frobenius orbits and handles Taylor coefficients of order divisible by $p$ by taking powers in groups of truncated power series (Section~\ref{sec:scalar}).

\subsection{Organization}

Section~\ref{sec:conventions} collects notation and standard facts. Section~\ref{sec:series} studies the exponential and its generating functions. Sections~\ref{sec:idea} to~\ref{sec:specialization} prove the Frobenius lifting theorem and the specialization proposition, and Section~\ref{sec:transfer} deduces Theorem~\ref{thm:transfer}. Sections~\ref{sec:norm} and~\ref{sec:galois} compute the functional transcendence degree for modules over $\Fq[T]$, and Section~\ref{sec:joint} proves case (a) of Theorem~\ref{thm:main}. Section~\ref{sec:scalar} proves case (b). The consequences are proved in Section~\ref{sec:consequences}, and Section~\ref{sec:formal} describes the formalization.

\paragraph{Formal verification.} All theorems and corollaries of this paper have been formally verified in the Lean~4 proof assistant \cite{demoura2021lean4} using the Mathlib library \cite{mathlib2020}. Pink's open image theorem and the Tate conjecture for Drinfeld modules, which we use in Section~\ref{sec:galois}, enter the formal statements as hypotheses. The Lean source is available on \href{https://github.com/atodorov284/unified-drinfeld-schanuel}{GitHub} \cite{unifieddrinfeldschanuel}, and the formalization and the statements it contains are described in Section~\ref{sec:formal}. The formalization has been independently verified and registered in the Palomar registry \cite{palomar2026unifiedschanuel}.

\section{Notation and preliminaries}\label{sec:conventions}

\subsection{Fields, norms and Frobenius twists}
Unless otherwise specified, rings of coefficients are commutative and all fields have characteristic $p$. For a power $B$ of $p$ and a tuple $x=(x_1,\ldots,x_m)$ of elements of a ring we write $x^{[B]}=(x_1^B,\ldots,x_m^B)$. If $P$ is a polynomial with coefficients in $\mathbb F_B$, then $P(x^{[B]})=P(x)^B$.

By valued fields we mean fields with a non-Archimedean absolute value. For a tuple $x$ in a valued field we write $\norm x$ for the maximum of the absolute values of its entries, and for matrices we use the maximum of the absolute values of the entries. If $K$ is a valued field, the \textit{Gauss norm} of a polynomial $\sum_\alpha c_\alpha t^\alpha\in K[t_1,\ldots,t_m]$ is $\max_\alpha\abs{c_\alpha}$. It is multiplicative by Gauss's lemma, so it extends to an absolute value on $K(t_1,\ldots,t_m)$. The completion of $K(t_1,\ldots,t_m)$ for this absolute value is called the \textit{Gauss completion}. If $K$ is complete, the Tate algebra $K\langle t_1,\ldots,t_m\rangle$ of power series whose coefficients tend to zero embeds isometrically into the Gauss completion. When $K$ carries a discrete valuation, the Gauss completion of $K(t)$ is discretely valued with the same value group as $K$, and its residue field is the rational function field over the residue field of $K$ in the reductions of the variables, since a polynomial of Gauss norm one reduces to a nonzero polynomial.

For a complete valued field $M$ and a real number $\varrho>0$ we write $\norm f_\varrho=\max_i\abs{c_i}\varrho^i$ for a power series $f=\sum_ic_it^i$ with $\abs{c_i}\varrho^i\to0$. Such series are the analytic functions on the closed disc $\abs t\le\varrho$, the norm $\norm{\cdot}_\varrho$ is multiplicative, and $\abs{f(\tau)}\le\norm f_\varrho$ whenever $\abs\tau\le\varrho$. For $\varrho=1$ this is the Gauss norm. We denote by $\mathcal A_\varrho(M)$ the ring of these functions. In particular $\mathcal A_q(M)\subset M\langle t\rangle$ and $\norm f\le\norm f_q$ for the Gauss norm.

Let $B$ be a power of $p$. On rings of power series or rational functions in variables $t,z,w,\epsilon$ with coefficients in a perfect field $M$, the \textit{coefficient Frobenius} $\sigma_B$ raises every coefficient to the $B$-th power and fixes the variables. It is a ring automorphism of $M(t)$, of $M[[t]]$, of $M((t))$, of $M\langle t\rangle$ and an endomorphism of $\mathcal A_\varrho(M)$ for $\varrho\ge1$, and it extends continuously to the Gauss completion of $M(t,z)$ with $\norm{\sigma_Bf}=\norm f^B$. It must be distinguished from the entrywise power $x\mapsto x^{[B]}$ of numerical coordinates.

\subsection{Hasse derivatives}
Let $R$ be a ring. For a power series $f\in R[[t]]$ and $a\ge0$ the \textit{Hasse derivative} $\Dt af$ is the coefficient of $\epsilon^a$ in $f(t+\epsilon)\in R[[t,\epsilon]]$. The same definition applies to polynomials in several variables and to analytic functions, where $\Dt a(\sum_ic_it^i)=\sum_i\binom ia c_it^{i-a}$. We use the following standard rules. For $N\ge0$ the truncated Taylor map
\[
J_N(f)=\sum_{a=0}^N\Dt af\,\epsilon^a\in R[[t]][\epsilon]/(\epsilon^{N+1})
\]
is a ring homomorphism (the Leibniz rule), and it commutes with every coefficient Frobenius. For a polynomial $F(X)$ in one variable over $R$ and elements $\alpha,\beta$ of $R$ one has $\mathcal D_X^{[j]}\bigl(F(\alpha X+\beta)\bigr)=\alpha^j(\mathcal D_X^{[j]}F)(\alpha X+\beta)$, and the Taylor formula $F(X+Y)=\sum_j(\mathcal D_X^{[j]}F)(X)Y^j$ holds. For a monomial, $\mathcal D_X^{[j]}X^d=\binom djX^{d-j}$. For an analytic function on $\abs t\le\varrho$ one has $\norm{\Dt af}_\varrho\le\varrho^{-a}\norm f_\varrho$, because the binomial coefficients are integers.

For a rational function $f(\theta)\in k$ the hyperderivative $f^{[a]}$ of Section~\ref{sec:intro} is the Hasse derivative with respect to $\theta$, so $f(\theta+w)=\sum_af^{[a]}w^a$.

\subsection{Closed sets, loci and degrees}\label{ssec:degrees}
Let $F$ be a field with algebraic closure $\bar F$. A closed set over $F$ is the common zero set in $\A^m(\bar F)$ of a family of polynomials with coefficients in $F$, and we say that a polynomial vanishes on a closed set if it vanishes at all of its $\bar F$-points. A closed set over $F$ is $F$-irreducible if it is not the union of two proper closed subsets over $F$. Dimensions are taken over $\bar F$. The \textit{ideal} $I(Z)\subset F[x]$ of a closed set $Z$ over $F$ consists of the polynomials over $F$ which vanish on $Z$, and for $H\ge0$ we write $\HF_Z(H)$ for the dimension over $F$ of the space of polynomials over $F$ of degree at most $H$ modulo those vanishing on $Z$.

If $K\supseteq F$ is a field and $a\in K^m$, the \textit{locus} of $a$ over $F$ is the closed set over $F$ defined by all polynomials over $F$ vanishing at $a$. It is $F$-irreducible, its dimension is $\trdeg_FF(a)$, and $a$ is a generic point of it in the sense that every polynomial over $F$ vanishing at $a$ vanishes on the locus. If $a$ lies on an $F$-irreducible closed set $V$ contained in the locus, then $V$ equals the locus.

The \textit{degree} $\deg Z$ of a closed set $Z\subset\A^m(\Omega)$ over an algebraically closed field $\Omega$ is the sum of the degrees of the projective closures of its irreducible components, whatever their dimensions. We use the following facts, due to Heintz \cite{heintz1983}.

\begin{fact}\label{fact:heintz}
Let $Z,Z'\subset\A^m(\Omega)$ be closed sets.
\begin{enumerate}
\item $\deg(Z\cap Z')\le\deg Z\cdot\deg Z'$. A hypersurface defined by a polynomial of degree $D$ has degree at most $D$, and an affine linear subspace has degree one.
\item The Zariski closure of the image of $Z$ under an affine linear map has degree at most $\deg Z$.
\item $Z$ is the common zero set of polynomials of degree at most $\deg Z$.
\end{enumerate}
\end{fact}

The degree of a closed set over $F$ is defined over $\bar F$, and it does not change under extension of $\bar F$ to a larger algebraically closed field.

\subsection{Affinoid algebras}\label{ssec:affinoid}
Let $K$ be a complete valued field. An affinoid algebra over $K$ is a quotient of a Tate algebra $K\langle Y_1,\ldots,Y_n\rangle$, normed by the residue norm, and its set of maximal ideals is denoted $\Max$. We use the following standard facts, for which we refer to \cite[Chapters 5-7]{bgr1984} and \cite[Chapters 2-3]{bosch2014}.

\begin{fact}\label{fact:affinoid}
Let $\mathcal B$ be an affinoid algebra over $K$.
\begin{enumerate}
\item $\mathcal B$ is Noetherian and Jacobson, and all its ideals are closed. Every maximal ideal has a residue field which is finite over $K$. If $K$ is algebraically closed, every maximal ideal is the kernel of evaluation at a point with coordinates in $K$, and the affinoid Nullstellensatz holds: an element which vanishes at all common zeros of an ideal $I$ has a power in $I$.
\item The supremum seminorm $\norm f_{\sup}=\sup_{\fm\in\Max\mathcal B}\abs{f(\fm)}$, computed in an algebraic closure of $K$, equals $\lim_n\norm{f^n}^{1/n}$ for the residue norm. On a Tate algebra it equals the Gauss norm.
\item The Tate algebra $K\langle Y_1,\ldots,Y_n\rangle$ is a Noetherian factorial domain of Krull dimension $n$. A finite injective homomorphism of affinoid algebras preserves Krull dimension.
\item Weierstrass division and preparation hold in $K\langle Y_1,\ldots,Y_n\rangle$ with respect to $Y_n$-distinguished elements. For every nonzero $f$ there are integers $e_1,\ldots,e_{n-1}\ge1$ such that the image of $f$ under the automorphism $Y_i\mapsto Y_i+Y_n^{e_i}$ $(i<n)$, $Y_n\mapsto Y_n$, is $Y_n$-distinguished after multiplication by a scalar.
\item If $y\in K^n$ with $\norm y\le1$ and $\fm_y$ is the kernel of evaluation at $y$, the $\fm_y$-adic completion of $K\langle Y\rangle$ is $K[[Y-y]]$.
\end{enumerate}
\end{fact}

The completion statement in (e) is elementary: every element of $K\langle Y\rangle$ is congruent modulo $\fm_y^j$ to a polynomial of degree less than $j$ in $Y-y$, because $K\langle Y\rangle=K\langle Y-y\rangle$ when $\norm y\le1$.

We also use the following facts from commutative algebra \cite{matsumura1986}. The completion of a Noetherian local ring is faithfully flat over it, and flat ring homomorphisms satisfy going down. If $\Lambda$ is a field, $R$ is a finitely generated $\Lambda$-algebra which is a domain and $\Lambda'$ is a field extension of $\Lambda$, then every irreducible component of $\Spec(R\otimes_\Lambda\Lambda')$ has dimension $\dim R$ \cite[Section 4]{ega4}, and the local ring of $\Spec(R\otimes_\Lambda\Lambda')$ at every closed point has dimension $\dim R$.

\section{The exponential and its generating functions}\label{sec:series}
Let $\phi$ be a module as in the introduction. For this section let $b=Q_0$, $\sigma=\sigma_b$, $e=e_\phi$, $f_u=f_{\phi,u}$ and $G_u=G_{\phi,u}$. The coefficients of the exponential are determined by $c_0=1$ and, for $n\ge1$,
\begin{equation}\label{crec}
 (\theta^{b^n}-\theta)c_n=\sum_{j=1}^{\min(n,r)}\kappa_j c_{n-j}^{b^j}.
\end{equation}
They lie in the finite extension of $k$ generated by the coefficients of $\phi_T$. If $s_n=b^{-n}\log_q|c_n|$, with $\log_q0=-\infty$, then $s_n\le\max_j s_{n-j}-1+C_1 b^{-n}$ for a fixed $C_1\ge0$. At least $n/r$ applications of this inequality are needed to reach $s_0$, and the positive errors have bounded sum. Thus $s_n\le C_2-n/r$. This proves convergence on every bounded disc over any complete extension of $\kinf$ containing the coefficients. It also proves uniqueness by comparison of coefficients. On a sufficiently small closed disc $e(Z)-Z$ has Lipschitz constant less than one. Iteration of $F\mapsto Z-(e(F)-F)$ in the algebra of analytic functions on that disc gives an inverse $\log_\phi$ there. Both $e$ and its inverse preserve distances there by the ultrametric inequality.

\subsection{The difference equation}
Summing a geometric series for each $n$ gives
\[
 f_u(t)=\sum_{n\ge0}\frac{c_nu^{b^n}}{\theta^{b^n}-t},\qquad
 \sigma^j f_u(t)=\sum_{n\ge0}\frac{c_n^{b^j}u^{b^{n+j}}}{\theta^{b^{n+j}}-t},
\]
for $|t|<q$ and $1\le j\le r$, respectively. The bound on $s_n$ gives uniform convergence for bounded $u$ on every smaller closed disc, and for $j>0$ on $|t|\le q$. Indeed the term before summing over the exponent $i$ of $t$ is bounded by $|c_n|^{b^j}|u|^{b^{n+j}}q^{-(i+1)b^{n+j}}|t|^i$. This proves the evaluation formula in the introduction. All identities also hold after formal substitution, by taking coefficients in $u$ first. We write $F_j(u)=\sigma^jf_u(\theta)$ for $1\le j\le r$.

Shifting the summation index gives $f_{\theta u}=tf_u+e(u)$. Applying the functional equation to its coefficients yields
\begin{equation}\label{tel}
 (t-\theta)f_u=\sum_{j=1}^r\kappa_j\sigma^j f_u-e(u),\qquad
 \sum_{j=1}^r\kappa_j F_j(u)=e(u)-u .
\end{equation}
For the second identity only the $n=0$ term of $(t-\theta)f_u$ survives at $\theta$. Twisting the first identity once gives
\begin{equation}\label{comp}
 \sigma G_u=A_\phi(t)G_u+b_\phi(e(u)).
\end{equation}
The first $r-1$ rows of $A_\phi$ shift entries up by one. Its last row is $\kappa_r^{-b}(t-\theta^b,-\kappa_1^b,\ldots,-\kappa_{r-1}^b)$. Only the last entry of $b_\phi(v)$ can be nonzero and it is $\kappa_r^{-b}v^b$. In particular $\det A_\phi=(-1)^{r-1}\kappa_r^{-b}(t-\theta^b)$. Applying $J_{l-1}$ gives an affine equation for $\GG_{\phi,l}(u)$ whose matrix is block triangular with $l$ copies of $A_\phi$ on the diagonal.

\subsection{Changing the variable of differentiation}
Suppose the coefficients of $\phi_T$ lie in a finite separable extension $K/k$. The substitution $\theta\mapsto\theta+w$ extends uniquely to a homomorphism $K\to K[[w]]$ reducing to the identity modulo $w$. Indeed a primitive element lifts uniquely by its separable polynomial. This lift converges for sufficiently small $w$, by the analytic implicit function theorem, or by Newton iteration on a disc where the derivative stays a unit after scaling. For any of the series $e,F_j$ use a superscript $[a]$ for the coefficient of $w^a$ after this substitution on its coefficients.

\begin{lemma}\label{tri}
Over $\bar k$ the entries of $\Y_{\phi,l}(u)$ generate the same field as
\[
 u,\quad e^{[a]}(u),\quad F_j^{[a]}(u),
\]
where $0\le a<l$ and $1\le j<r$. This holds in both settings.
\end{lemma}
\begin{proof}
Denote the shifted exponential value by $v(w)$ and the shifted column by $G(w,t)=\sum_{a\ge0}H_a(t)w^a$, with $H_0=G_u$. On a sufficiently small closed $w$-disc the shifted $\kappa_j$ are bounded and the shifted $\kappa_r$ is invertible. The same estimate as in \eqref{crec}, with the norm on this disc, proves uniform convergence since the norm of the inverse denominator is $q^{-b^n}$. The positive twists in the partial fractions are therefore analytic jointly for $|t|\le q$ and small $w$.

Let $\sigma$ act trivially on both variables. The shifted form of \eqref{comp} is
\[
 (\sigma G)(w^b,t)=A(w,t)G(w,t)+b(w).
\]
Here $A(w,t)$ uses $(\theta+w)^b$ and $\kappa_j(w)^b$ and the last entry of $b(w)$ is $\kappa_r(w)^{-b}v(w)^b$. Solve for $G$ using $A(w,t)^{-1}$. Its coefficients in $w$ have possible finite poles only at $\theta^b$. For $a>0$, comparison of coefficients expresses $H_a$ in terms of $\sigma H_i$ and coefficients of $v$ with $i$ and the orders of those coefficients at most $\lfloor a/b\rfloor<a$. Induction, using \eqref{comp} to eliminate $\sigma H_0$, expresses $H_a$ as an affine function of $G_u$ with coefficients polynomial in the lower coefficients of $v$ over $\bar k(t)$. Twisting introduces poles only at $\theta^{b^j}$ for $j\ge1$. All these functions are regular at $\theta$.

The coefficient of $w^a$ in $G(w,\theta+w)$ is
\[
 \Dt aG_u(\theta)+\sum_{i=1}^a\Dt{a-i}H_i(\theta).
\]
The sum uses only earlier orders. The entries on the left are precisely $F_j^{[a]}(u)$, including $j=r$. The shifted second identity of \eqref{tel} expresses $v(w)$ in terms of these entries and $u$. Conversely its last coefficient multiplier $\kappa_r(w)$ is invertible, so we can eliminate the last entry at every order. Induction proves both inclusions. These triangular operations are polynomial identities in additive series with algebraic coefficients, so they also hold formally and after translation.
\end{proof}

Without separability we retain the $t$-derivatives. Indeed a substitution carrying $\theta$ to $\theta+w$ cannot be extended to $\theta^{1/p}$ in a power series ring in $w$, since a $p$-th power has no linear term.

\section{Approximate algebraic relations}\label{sec:idea}
We explain the role of isolation before giving the estimates. Suppose a point of an algebraic variety lies on an analytic graph. If the intersection has positive dimension, we can prescribe additional coordinates that make the point isolated. Each independent coordinate so fixed contributes one to the eventual bound. The coordinates will be chosen by finite projection. To measure their contribution after Frobenius iteration we need independent residues as well as a discrete value group.

This section and the next two give a proof of the form of Baker's backward orbit argument \cite[Appendix E]{baker2026frobenius} that we need. The key difficulty is that a polynomial of modest degree can take an arbitrarily small nonzero value at a transcendental point. We first impose all sufficiently small relations on an auxiliary algebraic set. We then prove, using the analytic graph, that the auxiliary set contains the original point. The distinction between small values and zero values is essential in this argument.

\subsection{Degree bounds for approximate loci}\label{sec:effective}

In this section $\FF$ is a finite field.

\begin{lemma}\label{lem:degree}
Let $Z\subseteq\A^m$ be a closed set over $\FF$.
\begin{enumerate}
\item If $Z$ is the common zero set of polynomials of degree at most $D\ge1$, then $\deg Z\le D^m$.
\item For every $H\ge0$ the space of polynomials over $\bar\FF$ of degree at most $H$ vanishing on $Z$ has a basis consisting of polynomials over $\FF$. In particular $Z$ is the common zero set of polynomials over $\FF$ of degree at most $\deg Z$.
\item If $Z$ is nonempty of dimension $e$, then $\HF_Z(H)\le2^m\max(1,\deg Z)^m(H+1)^e$ for all $H\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $Z=V(f_1,\ldots,f_s)$ and $Z_i=V(f_1,\ldots,f_i)$. For a closed set $Y$ let $\delta(Y)=\sum_CD^{\dim C}\deg C$, the sum over the irreducible components $C$ of $Y$. Then $\delta(Z_0)=D^m$. Let $C$ be a component of $Z_i$. If $f_{i+1}$ vanishes on $C$, then $C$ is contained in $Z_{i+1}$. Otherwise every component of $C\cap V(f_{i+1})$ has dimension $\dim C-1$, and by Fact~\ref{fact:heintz}(a) their degrees add up to at most $D\deg C$, so they contribute at most $D^{\dim C}\deg C$. Every component of $Z_{i+1}$ arises in one of these two ways, so $\delta(Z_{i+1})\le\delta(Z_i)$. Hence $\deg Z\le\delta(Z)\le D^m$.

(b) The space in question is stable under the absolute Galois group of $\FF$, since $Z$ is. A Galois stable subspace of a finite-dimensional space defined over a perfect field has a basis over that field, as one sees from its basis in reduced row echelon form. The second assertion follows from Fact~\ref{fact:heintz}(c).

(c) Choose a degree-compatible monomial order. The polynomials over $\FF$ of degree at most $H$ modulo those vanishing on $Z$ have as a basis the monomials of degree at most $H$ which are not leading monomials of elements of $I(Z)$. Let $S$ be a set of $e+1$ coordinates. The closure of the projection of $Z$ to $\A^S$ has dimension at most $e$ and degree at most $\deg Z$ by Fact~\ref{fact:heintz}(b). By (b) applied in $\A^S$, there is a nonzero polynomial over $\FF$ of degree at most $\deg Z$ in the variables of $S$ vanishing on $Z$. Its leading monomial divides every monomial whose exponents at all variables of $S$ are at least $\deg Z$. Hence a standard monomial has at most $e$ exponents which are at least $\max(1,\deg Z)$. Counting the standard monomials by the set of their large exponents, of which there are at most $2^m$ choices, bounding those exponents by $H$ and the others by $\deg Z$, gives the estimate. When $e=m$ the estimate holds trivially.
\end{proof}

We use the weak effective Nullstellensatz of Koll\'ar \cite{kollar1988}. In a fixed number of variables, if polynomials of degrees at most $D$ have no common geometric zero, there is a certificate for $1$ whose degrees are bounded by a polynomial in $D$. One can avoid exceptional degrees in the sharp version by cubing the equations. Applying this assertion to $f_1,\ldots,f_s,1-Yg$ in one more variable and then setting $Y=1/g$ gives the following form. If $g$ vanishes on the common zero set of the $f_i$, then
\begin{equation}\label{eq:EN}
 g^e=\sum_i g_i f_i
\end{equation}
with $e\ge1$ and all degrees bounded polynomially in $1+\deg g+\max_i\deg f_i$. Indeed clearing the powers of $g$ costs at most the degree in $Y$ times $\deg g$ in additional degree. For $g=0$ the assertion is immediate. The identity descends to the field of definition by linear algebra.
\subsection{Asymptotic notation}\label{ssec:asymptotic}
Let $\U$ be a free ultrafilter on the set of positive integers. A statement about a sequence indexed by $\ell$ holds \textit{for $\U$-most $\ell$} if the set of $\ell$ for which it holds belongs to $\U$. Let $(c_\ell)$ be a sequence of nonnegative real numbers. It is \textit{negligible} if for every $C\ge1$ one has $c_\ell\le q^{-\ell^C}$ for $\U$-most $\ell$. It is \textit{moderate} if there is $C\ge1$ with $c_\ell\le q^{\ell^C}$ for $\U$-most $\ell$, and a sequence of positive numbers has \textit{moderate inverse} if the sequence of inverses is moderate. A sequence of integers is \textit{polynomially bounded} if it is at most $\ell^C$ for some $C$ and $\U$-most $\ell$. A product of a negligible sequence and a moderate sequence is negligible, and so is the $e_\ell$-th root of a negligible sequence when $1\le e_\ell$ is polynomially bounded, because the defining inequality may be required for every exponent $C$. Since $\U$ is an ultrafilter, a sequence with values in a finite set is constant for $\U$-most $\ell$, and if a property holds for $\U$-most $\ell$ and another fails for $\U$-most $\ell$, then the first holds and the second fails simultaneously for $\U$-most $\ell$. A \textit{sequence of polynomials of polynomially bounded degree} is a sequence $(P_\ell)$ of polynomials over $\FF$ in a fixed number of variables whose degrees are polynomially bounded.

\subsection{Approximate loci}

\begin{lemma}[compare {\cite[Section~3.4]{baker2026frobenius}}]\label{lem:approx}
Let $K$ be a valued field containing $\FF$ on which the absolute value is trivial on $\FF$. Let $\fa\in K^m$ and let $X\subseteq\A^m$ be a closed set over $\FF$ containing $\fa$. There is a sequence $(\cV_\ell)$ of $\FF$-irreducible closed subsets of $X$ of polynomially bounded degree and of constant dimension for $\U$-most $\ell$, with the following properties.
\begin{enumerate}
\item For every $C$, the supremum of $\abs{P(\fa)}$ over all polynomials $P$ over $\FF$ of degree at most $\ell^C$ vanishing on $\cV_\ell$ is a negligible sequence.
\item The same holds for polynomials with coefficients in $\mathbb F_{Q^{m_\ell}}$, where $Q=\abs\FF$ and $m_\ell\le\ell^C$, provided these fields are contained in $K$.
\item For every $C$ there is $C'$ such that for $\U$-most $\ell$ every polynomial $P$ over $\FF$ of degree at most $\ell^C$ which does not vanish on $\cV_\ell$ satisfies $\abs{P(\fa)}\ge q^{-\ell^{C'}}$.
\end{enumerate}
In particular, a sequence of polynomials of polynomially bounded degree whose values at $\fa$ are negligible vanishes on $\cV_\ell$ for $\U$-most $\ell$.
\end{lemma}

\begin{proof}
Call a sequence $(\mathcal G_\ell)$ of finite sets of polynomials over $\FF$ admissible if each $\mathcal G_\ell$ contains a fixed finite set of equations defining $X$, if the degrees of the elements of $\mathcal G_\ell$ are polynomially bounded, and if $\max_{f\in\mathcal G_\ell}\abs{f(\fa)}$ is negligible. The constant sequence of defining equations of $X$ is admissible. The dimension of the zero set of $\mathcal G_\ell$ takes values in $\{-1,0,\ldots,m\}$, so for each admissible sequence it is constant for $\U$-most $\ell$. Choose an admissible sequence for which this dimension $e$ is minimal, and let $Z_\ell$ be the zero set of $\mathcal G_\ell$.

Let $(P_\ell)$ be a sequence of polynomials of polynomially bounded degree vanishing on $Z_\ell$, and let $R=\max(1,\norm\fa)$. By \eqref{eq:EN} there are $e_\ell$ and identities $P_\ell^{e_\ell}=\sum g_if_i$ over $\FF$ with $f_i\in\mathcal G_\ell$, in which $e_\ell$ and all degrees are bounded by a polynomial $S_\ell$ in $\ell$ that depends only on the degree bounds. All coefficients have absolute value at most one, so evaluation at $\fa$ gives $\abs{P_\ell(\fa)}^{e_\ell}\le R^{S_\ell}\max_{f\in\mathcal G_\ell}\abs{f(\fa)}$. Hence $(P_\ell(\fa))$ is negligible, and the bound depends only on the degree bounds and not on the particular sequence. Taking $P_\ell=1$ shows $Z_\ell\ne\emptyset$, so $e\ge0$.

By Lemma~\ref{lem:degree}(a), $\deg Z_\ell$ is polynomially bounded. If $Z_\ell$ is the whole ambient space we use the single defining polynomial zero. Let $C_1,\ldots,C_k$ be the $\FF$-irreducible components of $Z_\ell$. By Lemma~\ref{lem:degree}(b) each $C_i$ is the zero set of finitely many polynomials over $\FF$ of degree at most $\deg C_i$, and we choose such a family together with one of its members $g_i$ of maximal absolute value at $\fa$. The product $g_1\cdots g_k$ vanishes on $Z_\ell$ and has degree at most $\deg Z_\ell$, so its value at $\fa$ is negligible. Since $k\le\deg Z_\ell$ is polynomially bounded, $\min_i\abs{g_i(\fa)}$ is negligible. Adding to $\mathcal G_\ell$ the family defining a component where this minimum is attained gives an admissible sequence whose zero set is that component. By minimality its dimension is $e$ for $\U$-most $\ell$, and we let $\cV_\ell$ be this component. The argument of the previous paragraph proves (a).

For (b), let $P$ have coefficients in $\mathbb F_{Q^{m_\ell}}$ and vanish on $\cV_\ell$. Its Galois conjugates over $\FF$ also vanish on $\cV_\ell$. Writing $P=\sum_j\omega_jP_j$ for a basis $(\omega_j)$ of $\mathbb F_{Q^{m_\ell}}$ over $\FF$, and using that the matrix of conjugates of the $\omega_j$ is invertible, all $P_j$ vanish on $\cV_\ell$. Their values at $\fa$ are uniformly negligible by (a), and so is $\abs{P(\fa)}\le\max_j\abs{P_j(\fa)}$.

For (c), suppose first that $(P_\ell)$ is a sequence of polynomially bounded degree with negligible values at $\fa$ which does not vanish on $\cV_\ell$ for $\U$-most $\ell$. Adding $P_\ell$ to the defining family of $\cV_\ell$ gives an admissible sequence whose zero set is a proper closed subset of the $\FF$-irreducible set $\cV_\ell$, hence of dimension less than $e$, contradicting minimality. Now suppose that (c) fails for some $C$. Then for every $j$ the set of $\ell$ for which some $P$ of degree at most $\ell^C$, not vanishing on $\cV_\ell$, satisfies $\abs{P(\fa)}<q^{-\ell^j}$ lies in $\U$. For each $\ell$ choose such a $P_\ell$ for the largest $j\le\ell$ for which one exists, and an arbitrary polynomial if there is none. The resulting sequence has negligible values and does not vanish on $\cV_\ell$ for $\U$-most $\ell$, which we have just excluded. The final assertion is the special case of this argument. The uniformity in (a) and (b) follows from the uniformity of the bound in the second paragraph.
\end{proof}

\section{Interpolation over discretely valued fields}\label{sec:gauss}

From now on $Q$ is a fixed power of $q$, $\FF=\mathbb F_Q$, and $\Kinf=\FF((\theta^{-1}))$ with $\abs\theta=q$. Thus $\Kinf$ is a finite extension of $\kinf$.

\begin{definition}\label{def:gauss}
Let $h\ge0$. A \textit{Gauss field of dimension $h$} is a complete discretely valued field $L$ containing $\Kinf$, with absolute value extending that of $\Kinf$, together with elements $\zeta_1,\ldots,\zeta_h\in L$ of absolute value one, such that the residues $\bar\zeta_1,\ldots,\bar\zeta_h$ are algebraically independent over $\FF$ and the residue field $\kappa_L$ of $L$ is a finite extension of $\FF(\bar\zeta_1,\ldots,\bar\zeta_h)$. The tuple $\delta_0=(\theta,\zeta_1,\ldots,\zeta_h)$ is called the \textit{marking} of $L$. We always write $M$ for the completion of an algebraic closure of $L$, and for a power $B$ of $p$ we let $\delta_0^{1/B}=(\theta^{1/B},\zeta_1^{1/B},\ldots,\zeta_h^{1/B})\in M^{h+1}$, using the unique $B$-th roots.
\end{definition}

\begin{lemma}\label{lem:gaussbasic}
Let $L$ be a Gauss field of dimension $h$ with marking $\delta_0$.
\begin{enumerate}
\item There is an integer $e_L\ge1$ with $\abs{L^\times}=q^{\mathbb Z/e_L}$.
\item Let $\FF'\subset M$ be a finite field and let $P\in\FF'[x_0,x_1,\ldots,x_h]$ be nonzero. Then $\abs{P(\delta_0)}\ge1$. In particular the coordinates of $\delta_0$ are algebraically independent over $\FF'$.
\item The field $\Kinf$ with the empty tuple is a Gauss field of dimension zero. A finite extension of a Gauss field, with the same elements $\zeta_j$, is a Gauss field of the same dimension. If $L$ is a Gauss field of dimension $h$ and $\zeta_{h+1},\ldots,\zeta_{h+h'}$ are indeterminates, the Gauss completion of $L(\zeta_{h+1},\ldots,\zeta_{h+h'})$ is a Gauss field of dimension $h+h'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The value group is a discrete subgroup of the positive reals containing $q$, hence cyclic, generated by $q^{1/e_L}$ for some $e_L\ge1$.

(b) Write $P=\sum_Jp_J(x_0)x'^J$ with $x'=(x_1,\ldots,x_h)$ and $p_J\in\FF'[x_0]$, and let $D$ be the maximal degree of a nonzero $p_J$. Nonzero elements of $\FF'$ have absolute value one, so $\abs{p_J(\theta)}=q^{\deg p_J}$. The reduction of $\theta^{-D}P(\delta_0)$ is $\sum_J\lambda_J\bar\zeta^J$, where $\lambda_J$ is the leading coefficient of $p_J$ if $\deg p_J=D$ and zero otherwise. This is nonzero because the $\bar\zeta_j$ are algebraically independent over the algebraic extension $\FF'$ of $\FF$. Hence $\abs{P(\delta_0)}=q^D\ge1$.

(c) The first two assertions are clear. For the third, the Gauss norm on $L(\zeta_{h+1},\ldots)$ has the value group of $L$ and residue field $\kappa_L(\bar\zeta_{h+1},\ldots)$, with the new residues transcendental, and completion preserves both.
\end{proof}

\begin{lemma}[compare {\cite[Lemma~3.3]{baker2026frobenius}}]\label{lem:interpolation}
Let $L$ be a Gauss field of dimension $h$ with marking $\delta_0$. There are positive integers $e_L$ and $l_L$, with $l_L$ a power of $p$, such that the following holds. Let
\[
P(t,z)=\sum_{i,J}c_{i,J}t^iz^J\in L[t,z_1,\ldots,z_h],
\]
where the sum runs over $0\le i\le D$ and multi-indices $J$ with $0\le J_j\le E$ for every $j$. If $B$ is a power of $p$ with $B>e_LD$ and $B\ge l_L(E+1)$, then
\[
\norm P\ \le\ \abs{P(\delta_0^{1/B})}\ \le\ q^{D/B}\norm P,
\]
where $\norm P=\max\abs{c_{i,J}}$ is the Gauss norm.
\end{lemma}

\begin{proof}
Let $e_L$ be as in Lemma~\ref{lem:gaussbasic}(a). Let $\kappa_s$ be the separable closure of $\FF(\bar\zeta)$ in $\kappa_L$ and choose a power $l_L$ of $p$ with $\kappa_L^{l_L}\subseteq\kappa_s$. Since $\FF$ is perfect, $\bar\zeta$ is a $p$-basis of $\FF(\bar\zeta)$. It remains a $p$-basis of $\kappa_s$: on the one hand $[\kappa_s:\kappa_s^p]=[\FF(\bar\zeta):\FF(\bar\zeta)^p]=p^h$ by the tower law applied to $\FF(\bar\zeta)^p\subseteq\kappa_s^p\subseteq\kappa_s$ and $\FF(\bar\zeta)^p\subseteq\FF(\bar\zeta)\subseteq\kappa_s$, and on the other hand $\kappa_s$ is both separable and purely inseparable over $\kappa_s^p(\bar\zeta)$, hence equal to it. It follows that for every power $b$ of $p$ the monomials $\bar\zeta^{K/b}$ with $0\le K_j<b$ form a basis of $\kappa_s^{1/b}$ over $\kappa_s$.

We claim that the elements $\bar\zeta^{J/B}$ with $0\le J_j\le E$ are linearly independent over $\kappa_L$. Since $\kappa_L\subseteq\kappa_s^{1/l_L}$, a relation $\sum_Ja_J\bar\zeta^{J/B}=0$ with $a_J\in\kappa_L$ can be rewritten by expanding $a_J=\sum_Ka_{J,K}\bar\zeta^{K/l_L}$ with $a_{J,K}\in\kappa_s$ and $0\le K_j<l_L$. This gives $\sum_{J,K}a_{J,K}\bar\zeta^{(J+KB/l_L)/B}=0$. Since $E<B/l_L$, the exponents $J+KB/l_L$ are pairwise distinct and lie in $[0,B)^h$, so all $a_{J,K}$ vanish.

Let $S_i=\sum_Jc_{i,J}\zeta^{J/B}$. If some $c_{i,J}\ne0$, dividing by a coefficient $c_{i,J}$ of maximal absolute value and reducing gives a nontrivial $\kappa_L$-linear combination of the $\bar\zeta^{J/B}$, which is nonzero, so $\abs{S_i}=\max_J\abs{c_{i,J}}\in q^{\mathbb Z/e_L}$. Now $P(\delta_0^{1/B})=\sum_i\theta^{i/B}S_i$. If two nonzero terms with indices $i\ne i'$ had the same absolute value, then $q^{(i-i')/B}\in q^{\mathbb Z/e_L}$, which is impossible because $0<e_L\abs{i-i'}\le e_LD<B$. Hence the absolute value of the sum is the maximum of $q^{i/B}\abs{S_i}$, which lies between $\norm P$ and $q^{D/B}\norm P$.
\end{proof}

\section{Frobenius systems and the lifting theorem}\label{sec:lifting}

The integer $h$ in this section counts independent residue variables. It need not equal the dimension of the initial formal family. We keep the notation of Section~\ref{sec:gauss}, and we write $\sigma=\sigma_Q$.

\subsection{Statement}

\begin{definition}\label{def:system}
A \textit{Frobenius system} consists of integers $h\ge0$, $m\ge h+1$ and $D\ge0$, a matrix $A\in\mathrm{Mat}_D(\FF[x,t])$, a column $b\in\FF[x,t]^D$ and a column $y\in\FF[x]^D$, where $x=(x_0,\ldots,x_{m-1})$. We define $d=h+1$ and call $\delta(x)=(x_0,\ldots,x_h)$ the \textit{marking coordinates}. On the affine space with coordinates $(x,t,z,Y)$, where $z=(z_1,\ldots,z_h)$ and $Y=(Y_1,\ldots,Y_D)$, we consider the polynomial maps
\[
\Phi(x,t,z,Y)=\bigl(x^{[Q]},t,z,A(x,t)Y+b(x,t)\bigr),\qquad S(x)=\bigl(x,\delta(x),y(x)\bigr).
\]
For $N\ge0$ the iterate is $\Phi^N(x,t,z,Y)=(x^{[Q^N]},t,z,A_N(x,t)Y+b_N(x,t))$ with $A_N(x,t)=A(x^{[Q^{N-1}]},t)\cdots A(x,t)$ and a suitable column $b_N$.
\end{definition}

We take $A_0$ to be the identity and $b_0=0$. Summing the geometric progression of degrees gives the following bounds. If $c_\Phi\ge1$ bounds the degrees of the entries of $A$, $b$ and $y$, then the entries of $A_N$ and $b_N$ have degree at most $2c_\Phi Q^N$, and for every polynomial $P$ in $(x,t,z,Y)$ the polynomial $P\circ\Phi^N\circ S$ in $x$ has degree at most $4c_\Phi^2Q^N\deg P$.

\begin{definition}\label{def:point}
Let a Frobenius system be given, and let $L$ be a Gauss field of dimension $h$ with marking $\delta_0$. A \textit{point} of the system over $L$ is a pair $(\eta,G)$ consisting of $\eta\in L^m$ with $\delta(\eta)=\delta_0$ and a column $G\in\mathcal A_q(M)^D$ such that
\[
\sigma G=A(\eta,t)G+b(\eta,t),\qquad G(\theta)=y(\eta).
\]
We write $X$ for the locus of $\eta$ over $\FF$ and $\cK$ for the Gauss completion of $M(t,z_1,\ldots,z_h)$. The point is \textit{admissible} if it satisfies the following four conditions.
\begin{enumerate}
\item[(L1)] For every $N\ge1$ and every $\FF$-irreducible closed set $V\subseteq X$ whose projection by $\delta$ to $\A^d$ is dominant, $\det A_N(x,x_0)$ does not vanish identically on $V$.
\item[(L2)] There are $\varrho_0\in\abs{M^\times}$ with $0<\varrho_0\le1$ and $C_0\ge1$, and for every $x\in M^m$ with $\delta(x)=\delta_0$ and $\norm{x-\eta}\le\varrho_0$ a column $G_x\in\mathcal A_q(M)^D$, such that $G_\eta=G$, $\norm{G_x}_q\le C_0$, $\norm{G_x-G_{x'}}_q\le C_0\norm{x-x'}$, $\sigma G_x=A(x,t)G_x+b(x,t)$ for $x\in X(M)$, the matrix $A(x,t)$ is invertible in $\mathrm{Mat}_D(\cK)$ with $\norm{A(x,t)^{-1}}\le C_0$ and $\norm{b(x,t)}\le C_0$, and each coordinate of the function $x\mapsto G_x(\theta)$ on this ball belongs to the Tate algebra of the ball.
\item[(L3)] There are real numbers $\lambda>1$ and $c_{\mathrm a}\ge1$ and, for every $j\ge0$, a column $G_j=\mathcal A_j/\beta_j$ with $\mathcal A_j\in L[t]^D$ and $\beta_j\in L[t]$ of degrees at most $c_{\mathrm a}(j+1)$, such that $\beta_j$ has Gauss norm one, $\abs{\beta_j(\tau)}=1$ for all $\tau\in M$ with $\abs\tau\le q$, and $\norm{G_j-G}_q\le q^{-\lambda^j}$.
\item[(L4)] With $E(x)=y(x)-G_x(\theta)$, there is $\varrho_1\in(0,\varrho_0]$ such that $\eta$ is the only $x\in X(M)$ with $\delta(x)=\delta_0$, $\norm{x-\eta}\le\varrho_1$ and $E(x)=0$.
\end{enumerate}
\end{definition}

In (L2) the Tate algebra of the ball is $M\langle(x''-\eta'')/\varpi_0\rangle$, where $x''$ are the coordinates of $x$ other than the marking coordinates and $\varpi_0\in M$ has absolute value $\varrho_0$. By (L2) the map $E$ is Lipschitz on the ball, with a constant $C_1$.

\begin{theoremsec}[Frobenius lifting]\label{thm:lifting}
Let $(\eta,G)$ be an admissible point of a Frobenius system over a Gauss field $L$ of dimension $h$, and let $X$ be the locus of $\eta$ over $\FF$. Then
\[
\dim X\ \ge\ d+\trdeg_{M(t)}M(t)(G).
\]
\end{theoremsec}

The rest of this section is devoted to the proof. Let $(\eta,G)$ be an admissible point, with the data in (L1)-(L4), and define
\[
\fa=(\eta,t,z,G)\in\cK^{m+d+D},
\]
and for a power $B=Q^N$ of $Q$ we write $\delta_N=\delta_0^{1/B}$. On $\mathcal A_q(M)[z]$ we use the norm $\norm{\sum_Jh_Jz^J}_{q,1}=\max_J\norm{h_J}_q$. It is multiplicative, it dominates the Gauss norm of $\cK$, and it bounds the absolute values of evaluations at points $(\tau,\zeta')$ with $\abs\tau\le q$ and $\norm{\zeta'}\le1$.

\subsection{Orbit identities}

\begin{lemma}\label{lem:orbit}
One has $\Phi(\fa)=\sigma(\fa)$, where $\sigma$ acts coordinatewise on $\cK$, and for every $N\ge0$, with $B=Q^N$,
\[
\Phi^N(S(\eta))=\bigl(\eta,\delta_N,G(\theta^{1/B})\bigr)^{[B]}.
\]
\end{lemma}

\begin{proof}
The first identity is the difference equation for $G$, together with $\eta^{[Q]}=\sigma(\eta)$ and the fact that $\sigma$ fixes $t$ and $z$. Iterating the difference equation gives $\sigma^NG=A_N(\eta,t)G+b_N(\eta,t)$. Evaluating at $t=\theta$, and using that $\sigma^NG(\theta)=G(\theta^{1/B})^B$ for a power series with coefficients raised to the $B$-th power, together with $G(\theta)=y(\eta)$ and $\delta_N^{[B]}=\delta_0$, gives the second identity.
\end{proof}

\subsection{Approximate loci and the dimension estimate}
We apply Lemma~\ref{lem:approx} to the point $\eta$ of the valued field $M$ and the closed set $X$, and to the point $\fa$ of $\cK$ and the closed set $X\times\A^{d+D}$, using the same ultrafilter. We obtain $\FF$-irreducible closed sets $\cV_\ell\subseteq X$ and $\cW_\ell\subseteq X\times\A^{d+D}$ of polynomially bounded degrees, whose dimensions $v$ and $w$ are constant for $\U$-most $\ell$. In the rest of this section every statement depending on $\ell$ is meant for $\U$-most $\ell$, and we usually suppress the index $\ell$.

\begin{proposition}\label{prop:dimension}
\leavevmode
\begin{enumerate}
\item $\cW\subseteq\cV\times\A^{d+D}$, the projection of $\cW$ to $\cV\times\A^d$ is dominant, and the projection $\delta$ of $\cV$ to $\A^d$ is dominant.
\item $\Phi(\cW)\subseteq\cW$ and $S(\cV)\subseteq\cW$.
\item For every $a\ge1$ there is a polynomially bounded sequence of integers $N=N_\ell(a)$ with the following property. Let $B=Q^N$. For every polynomial $P$ over $\FF$ in $(x,t,z,Y)$ of degree at most $\ell^a$, if $P\circ\Phi^N\circ S$ vanishes on $\cV$, then $P$ vanishes on $\cW$. Moreover $B$ is polynomially bounded.
\item $w\le2v$.
\end{enumerate}
In particular, with $\nu=v-d$ and $\mu=w-v-d$, one has $0\le\mu\le\nu$.
\end{proposition}

\begin{proof}
(a) Let $P$ be a polynomial over $\FF$ of degree at most $\deg\cV$ in $x$ vanishing on $\cV$. Its value at $\eta$ is negligible, and this value is also its value at $\fa$, so $P$ vanishes on $\cW$ by Lemma~\ref{lem:approx}. These polynomials cut out $\cV$ by Lemma~\ref{lem:degree}(b), which gives the inclusion. If $\delta(\cV)$ were not dense in $\A^d$, then by Fact~\ref{fact:heintz}(b) and Lemma~\ref{lem:degree}(b) there would be a nonzero polynomial over $\FF$ in $\delta$ of polynomially bounded degree vanishing on $\cV$. Its value at $\eta$ is its value at $\delta_0$, which has absolute value at least one by Lemma~\ref{lem:gaussbasic}(b). This contradicts Lemma~\ref{lem:approx}(a). Similarly, if the projection of $\cW$ to $\cV\times\A^d$ were not dominant, there would be a polynomial $P(x,t,z)=\sum_{i,J}P_{i,J}(x)t^iz^J$ over $\FF$ of polynomially bounded degree vanishing on $\cW$ but not on $\cV\times\A^d$. The Gauss norm of $P(\fa)=P(\eta,t,z)$ is $\max_{i,J}\abs{P_{i,J}(\eta)}$, so all $P_{i,J}(\eta)$ are negligible, uniformly in $(i,J)$, and all $P_{i,J}$ vanish on $\cV$ by Lemma~\ref{lem:approx}, which is a contradiction. In each of these arguments, if the conclusion failed for $\U$-most $\ell$ we would choose a witness for each such $\ell$ and obtain a sequence to which Lemma~\ref{lem:approx} applies.

(b) Let $P$ be a polynomial over $\FF$ of degree at most $\deg\cW$ vanishing on $\cW$. Then $P\circ\Phi$ has polynomially bounded degree, and by Lemma~\ref{lem:orbit} its value at $\fa$ is $\sigma(P(\fa))$, whose norm is $\norm{P(\fa)}^Q$ and hence negligible. By Lemma~\ref{lem:approx}, $P\circ\Phi$ vanishes on $\cW$. Since such $P$ cut out $\cW$, this proves $\Phi(\cW)\subseteq\cW$.

For the second inclusion, let $P$ be as before and let $H_P=\deg P$. Using the approximants of (L3) with $j=\ell$, consider
\[
R(t,z)=\beta_\ell(t)^{H_P}P\bigl(\eta,t,z,\mathcal A_\ell/\beta_\ell\bigr)\in L[t,z].
\]
Its degree in $t$ is at most $H_P(1+c_{\mathrm a}(\ell+1))$ and its degree in each $z_j$ is at most $H_P$. All arguments $G$ and $G_\ell$ have $\norm{\cdot}_{q,1}$ bounded by a constant, so the polynomial $P(\eta,t,z,\cdot)$ of degree $H_P$, whose coefficients are bounded by a moderate quantity, changes by at most a moderate multiple of $\norm{G_\ell-G}_q\le q^{-\lambda^\ell}$ when $G$ is replaced by $G_\ell$. Since $q^{-\lambda^\ell}$ is negligible and $\beta_\ell$ has Gauss norm one, the Gauss norm of $R$ is at most the maximum of $\norm{P(\fa)}$ and a negligible quantity, so it is negligible. Evaluating at $(\theta,\zeta)$ multiplies the Gauss norm by at most $q^{\deg_tR}$, which is moderate, so $R(\theta,\zeta)$ is negligible. Since $\abs{\beta_\ell(\theta)}=1$ and $\abs{G_\ell(\theta)-G(\theta)}\le q^{-\lambda^\ell}$, the value $P(\eta,\theta,\zeta,G(\theta))=P(S(\eta))$ is negligible. All bounds are uniform in $P$, so $P\circ S$ vanishes on $\cV$ by Lemma~\ref{lem:approx}, and hence $S(\cV)\subseteq\cW$.

(c) Let $H_a=\ell^a$. Choose $N$ minimal such that $B=Q^N$ satisfies $B>e_LH_a(1+c_{\mathrm a}(\ell+1))$ and $B\ge l_L(H_a+1)$, with $e_L,l_L$ as in Lemma~\ref{lem:interpolation}. Then $B$ is polynomially bounded. Let $P$ have degree at most $H_a$ and suppose that $P\circ\Phi^N\circ S$ vanishes on $\cV$. Its degree is at most $4c_\Phi^2BH_a$, which is polynomially bounded, so its value at $\eta$ is negligible, uniformly in $P$. By Lemma~\ref{lem:orbit}, and since $P$ has coefficients in $\FF$,
\[
\abs{P(\eta,\delta_N,G(\theta^{1/B}))}=\abs{P(\Phi^N(S(\eta)))}^{1/B},
\]
which is negligible because $B$ is polynomially bounded. Define $R$ from $P$ as in (b). Since $\abs{\beta_\ell(\theta^{1/B})}=1$ and $\abs{G_\ell(\theta^{1/B})-G(\theta^{1/B})}\le q^{-\lambda^\ell}$, the value $R(\delta_N)$ is negligible. By the choice of $B$, Lemma~\ref{lem:interpolation} applies to $R$ and shows that the Gauss norm of $R$ is negligible. As in (b) this implies that $\norm{P(\fa)}$ is negligible, uniformly in $P$, and Lemma~\ref{lem:approx} shows that $P$ vanishes on $\cW$.

(d) Let $a\ge1$ and let $N$ and $B$ be as in (c). By (c), the map $P\mapsto P\circ\Phi^N\circ S$ induces an injective $\FF$-linear map from polynomials of degree at most $H_a=\ell^a$ modulo those vanishing on $\cW$ to polynomials of degree at most $4c_\Phi^2BH_a$ modulo those vanishing on $\cV$. By Lemma~\ref{lem:degree}(c),
\[
\HF_\cW(H_a)\le\HF_\cV(4c_\Phi^2BH_a)\le2^m\max(1,\deg\cV)^m(4c_\Phi^2BH_a+1)^v\le\ell^{C+2av}
\]
for a constant $C$ which does not depend on $a$, because $\deg\cV$ is polynomially bounded and $B$ is at most a fixed multiple of $H_a\ell$. If $w\ge2v+1$, some $2v+1$ coordinates are algebraically independent on the $\FF$-irreducible set $\cW$, and their monomials of degree at most $H_a$ are linearly independent modulo $I(\cW)$, so $\HF_\cW(H_a)\ge\binom{H_a+2v+1}{2v+1}\ge\ell^{a(2v+1)}/(2v+1)!$. For $a>C$ this contradicts the upper bound. Hence $w\le2v$. Finally, (a) gives $v\ge d$ and $w\ge v+d$.
\end{proof}

\subsection{A point of the approximate locus in the fixed fibre}

\begin{lemma}\label{lem:near}
For $\U$-most $\ell$ there is $\hat x_\ell\in\cV_\ell(M)$ with $\delta(\hat x_\ell)=\delta_0$, such that $\norm{\hat x_\ell-\eta}$ is negligible.
\end{lemma}

\begin{proof}
Write $x=(\delta,s)$, where $s$ denotes the coordinates other than the marking coordinates, and let $\Delta=\deg\cV$, which is polynomially bounded. The ring $\FF[\cV]\otimes_{\FF[\delta]}\FF(\delta)$ is a localization of the domain $\FF[\cV]$, since $\delta$ is dominant, and it is a finitely generated $\FF(\delta)$-algebra of dimension $\nu=v-d$. Since the coordinates of $\delta_0$ are algebraically independent over $\FF$ by Lemma~\ref{lem:gaussbasic}(b), the substitution $\delta\mapsto\delta_0$ defines an embedding $\FF(\delta)\to M$, and the fibre $\cV_{\delta_0}=\Spec(\FF[\cV]\otimes_{\FF[\delta]}M)$ is the base change of the generic fibre. By the facts recalled in Section~\ref{ssec:affinoid}, every irreducible component of $\cV_{\delta_0}$ has dimension $\nu$, and so does the generic fibre over an algebraic closure $\Omega$ of $\FF(\delta)$. Its degree as a closed subset of $\A^{m-d}(\Omega)$ is at most $\Delta$ by Fact~\ref{fact:heintz}(a), because it is a linear section of $\cV_\Omega$.

Let $\FF'\subset M$ be the finite field with $Q^j$ elements, where $j$ is the least integer with $Q^j>\max(1,\Delta)$, so that $j$ is polynomially bounded. We choose linear forms $\Lambda_1,\ldots,\Lambda_\nu$ in $s$ with coefficients in $\FF'$ such that the projection $\Lambda=(\Lambda_1,\ldots,\Lambda_\nu)$ is finite on the generic fibre. Let $Z_\infty$ be the intersection of the projective closure of the geometric generic fibre with the hyperplane at infinity. It has dimension $\nu-1$ and degree at most $\Delta$, and it has at most $\Delta$ irreducible components. For a component $C'$ choose a point of $C'$ and a nonzero coordinate of it. The coefficient vectors in $\FF'^{\,m-d}$ of linear forms vanishing at that point form a proper subspace, which contains at most a fraction $1/\abs{\FF'}$ of all vectors. Since $\Delta<\abs{\FF'}$, there is a form $\Lambda_1$ over $\FF'$ which vanishes identically on no component of $Z_\infty$. Then $Z_\infty\cap\{\Lambda_1=0\}$ has dimension $\nu-2$, degree at most $\Delta$ and at most $\Delta$ components, and we continue in the same way. After $\nu$ steps the common zero set of the $\Lambda_i$ at infinity does not meet the projective closure of the generic fibre, so the linear projection $\Lambda$ is finite on it \cite[Chapter I, Section 5.3]{shafarevich2013}. Finiteness descends from $\Omega$ to $\FF'(\delta)$ and is preserved by the base change to $M$, so $\Lambda\colon\cV_{\delta_0}\to\A^\nu_M$ is finite. Since $\FF'(\delta)[\Lambda]$ is a polynomial ring of dimension $\nu$ which maps finitely into the coordinate ring of the generic fibre, this map is injective, and it stays injective after the flat base change to $M$. By lying over, $\Lambda$ maps $\cV_{\delta_0}(M)$ onto $M^\nu$. If $\nu=0$ the empty projection has the same properties.

Let $s_1,\ldots,s_k$ be the points of $\cV_{\delta_0}(M)$ with $\Lambda(s_i)=\Lambda(s(\eta))$. This set is nonempty, and $k\le\Delta$ by Fact~\ref{fact:heintz}(a). For each $i$ with $s_i\ne s(\eta)$, divide $s_i-s(\eta)$ by a coordinate of maximal absolute value and reduce to the residue field of $M$. Avoiding the resulting $k$ nonzero linear conditions on coefficient vectors over $\FF'\subseteq\kappa_M$, we find a linear form $\Lambda_*$ over $\FF'$ with
\[
\abs{\Lambda_*(s_i-s(\eta))}=\norm{s_i-s(\eta)}
\]
for $1\le i\le k$.

Consider the linear map $(\delta,s)\mapsto(\delta,\Lambda(s),\Lambda_*(s))$ to $\A^{d+\nu+1}$. Every geometric component of $\cV$ dominates $\A^d$, since these components are conjugate under the Galois group of $\FF$, and on the generic fibre the map $(\Lambda,\Lambda_*)$ is finite. Hence the closure $Y$ of the image of $\cV$ is a hypersurface, all of whose components dominate $\A^d$, of degree at most $\Delta$ by Fact~\ref{fact:heintz}(b). Let $\Psi(\delta,\lambda,T)\in\FF'[\delta,\lambda,T]$ be a squarefree equation of $Y$, of degree at most $\Delta$. Since no component of $Y$ lies over a proper closed subset of $\A^d$, $\Psi$ generates the ideal of the image of the generic fibre in $\FF'(\delta)[\lambda,T]$. The function $\Lambda_*$ is integral over $\FF'(\delta)[\Lambda]$ on the generic fibre, so this ideal contains a polynomial which is monic in $T$. Comparing leading coefficients in $T$, the leading coefficient of $\Psi$ in $T$ is a unit of $\FF'(\delta)[\lambda]$, that is, a nonzero polynomial $c(\delta)\in\FF'[\delta]$.

The polynomial $\Psi(\delta(x),\Lambda(s(x)),\Lambda_*(s(x)))$ has coefficients in $\FF'$, vanishes on $\cV$ and has polynomially bounded degree. By Lemma~\ref{lem:approx}(b) its value at $\eta$ is negligible. On the other hand $\abs{c(\delta_0)}\ge1$ by Lemma~\ref{lem:gaussbasic}(b). Because the map from the generic fibre to its image is finite and taking images commutes with flat base change, the image of $\cV_{\delta_0}$ under $(\Lambda,\Lambda_*)$ is the zero set of $\Psi(\delta_0,\lambda,T)$. Hence every root $\tau$ of the polynomial $\Psi(\delta_0,\Lambda(s(\eta)),T)$, which has positive and polynomially bounded degree $k'$, is of the form $\Lambda_*(s_i)$ for some $i$. Factoring this polynomial over $M$ and evaluating at $T=\Lambda_*(s(\eta))$, we obtain
\[
\min_\tau\abs{\Lambda_*(s(\eta))-\tau}^{k'}\le\frac{\abs{\Psi(\delta_0,\Lambda(s(\eta)),\Lambda_*(s(\eta)))}}{\abs{c(\delta_0)}},
\]
so some root $\tau=\Lambda_*(s_i)$ is negligibly close to $\Lambda_*(s(\eta))$. By the choice of $\Lambda_*$, the point $\hat x_\ell=(\delta_0,s_i)$ has the required property.
\end{proof}

\subsection{Vertical relations}
We now hold the coordinates $(x,t,z)$ fixed and study the equations in $Y$. The generic fibre has dimension $\mu$, so we expect $D-\mu$ independent equations. In positive characteristic the equations over the ground field may all have zero derivative in a given direction. We therefore differentiate in new variables $Z_i$ representing a common $p$-power of the $Y_i$. We need the power, the degrees of the equations and the degrees of their coefficients to be bounded at the same time.

Let $\mathsf F=\FF(\cV)(t,z)$ be the function field of $\cV\times\A^d$, and let $\bar{\mathsf F}$ be an algebraic closure. By Proposition~\ref{prop:dimension}(a) the generic fibre of the projection $\cW\to\cV\times\A^d$ is a closed subset of $\A^D$ over $\mathsf F$ of dimension $\mu$. For a power $J$ of $p$ and an integer $H\ge0$ let $\mathcal J_{J,H}$ be the $\mathsf F$-vector space of polynomials $P\in\mathsf F[Z_1,\ldots,Z_D]$ of degree at most $H$ such that $P(Y^{[J]})$ vanishes on the geometric generic fibre of $\cW$. Let $c=D-\mu$.

\begin{lemma}\label{lem:vertical}
There are a power $J$ of $p$ and an integer $H$, both polynomially bounded, and polynomials $P_1,\ldots,P_{n_J}\in\FF[x,t,z,Z]$ of polynomially bounded degree, with the following properties.
\begin{enumerate}
\item Each $P_j(x,t,z,Y^{[J]})$ vanishes on $\cW$.
\item Regarded as elements of $\mathsf F[Z]$, the $P_j$ form a basis of $\mathcal J_{J,H}$ over $\mathsf F$, and the space of polynomials over $\bar{\mathsf F}$ of degree at most $H$ with the defining property of $\mathcal J_{J,H}$ is $\mathcal J_{J,H}\otimes_{\mathsf F}\bar{\mathsf F}$.
\item Some $c\times c$ minor $\Delta(x,t,z,Y)$ of the matrix $\bigl(\partial P_j/\partial Z_i\bigr)(x,t,z,Y^{[J]})$ does not vanish identically on $\cW$. For $c=0$ we take $\Delta=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $R\subseteq\A^D(\bar{\mathsf F})$ be the geometric generic fibre. It is a linear section of $\cW$ after base change, so $\deg R\le\deg\cW$ by Fact~\ref{fact:heintz}(a), and all its components have dimension $\mu$. If $\mu=D$ we take $J=H=1$ and no polynomials. Assume $\mu<D$.

For each component $R_i$ of $R$ the differentials of the coordinate functions span the space of differentials of the function field of $R_i$ over $\bar{\mathsf F}$, which has dimension $\mu$ because $\bar{\mathsf F}$ is perfect. The condition that the differentials of $\mu$ given linear forms in $Y$ are linearly independent is a nonempty open condition on their coefficients, so over the infinite field $\bar{\mathsf F}$ we may choose linear forms $\ell_1,\ldots,\ell_\mu$ which form a separating transcendence basis of the function field of every $R_i$. Complete them to linear coordinates $\ell_1,\ldots,\ell_D$. For $j>\mu$ let $h_j$ be the product of the distinct irreducible equations of the closures of the images of the components $R_i$ under $(\ell_1,\ldots,\ell_\mu,\ell_j)$. Then $h_j$ vanishes on $R$ and $\deg h_j\le\deg R$ by Fact~\ref{fact:heintz}(b). On each $R_i$, the factor of $h_j$ defining the image of $R_i$ has nonzero partial derivative in $\ell_j$, because $\ell_j$ is separable over $\bar{\mathsf F}(\ell_1,\ldots,\ell_\mu)$ in the function field of $R_i$, while the other factors do not vanish at the generic point of $R_i$. Since $h_j$ depends only on $\ell_1,\ldots,\ell_\mu,\ell_j$, the matrix of partial derivatives of $h_{\mu+1},\ldots,h_D$ with respect to $\ell_{\mu+1},\ldots,\ell_D$ is diagonal with nonzero diagonal entries at the generic point of each $R_i$. Hence the gradients of the $h_j$ have rank $c$ there.

Let $H=\deg R$. Choose polynomials $F_1,\ldots,F_\varsigma$ over $\FF$ of polynomially bounded degree defining $\cW$, and regard them as elements of $\mathsf F[Y]$. Their common zero set over $\bar{\mathsf F}$ is $R$. For $P\in\bar{\mathsf F}[Z]$ of degree at most $H$ let $P^{1/J}$ be the polynomial whose coefficients are the $J$-th roots of those of $P$, so that $P(Y^{[J]})=P^{1/J}(Y)^J$. By \eqref{eq:EN}, if $P^{1/J}$ vanishes on $R$, then $(P^{1/J})^e\in\sum_i\bar{\mathsf F}[Y]F_i$ with $e$ and the degrees of the multipliers bounded by a polynomial in $H$ and the degrees of the $F_i$, independently of $J$. Choose $J$ to be a power of $p$ at least this bound. Multiplying by $(P^{1/J})^{J-e}$ shows that $P$ has the defining property if and only if $P(Y^{[J]})=\sum_ig_iF_i$ with multipliers of a fixed polynomially bounded degree. The map $P\mapsto P(Y^{[J]})$ is $\mathsf F$-linear, so the space of such $P$ is the projection to the coefficients of $P$ of the solution space of a homogeneous linear system with coefficients in $\mathsf F$, of polynomially bounded size. Solution spaces and their projections commute with extension of scalars, which proves the second assertion of (b) once a basis is chosen.

The entries of this linear system are polynomials in $(x,t,z)$ over $\FF$ restricted to $\cV\times\A^d$, of polynomially bounded degree. Choosing a nonzero maximal minor and applying Cramer's rule gives a basis of the solution space whose entries are polynomials of polynomially bounded degree. Projecting to the coefficients of $P$ and choosing a maximal linearly independent subset gives polynomials $P_1,\ldots,P_{n_J}$ over $\FF$ forming a basis of $\mathcal J_{J,H}$. Each $P_j(x,t,z,Y^{[J]})$ vanishes on the generic fibre, and it vanishes on $\cW$ because $\FF[\cW]$ is a domain which embeds into the coordinate ring of the generic fibre.

Finally, let $h_j^{(J)}$ be obtained from $h_j$ by raising the coefficients to the $J$-th power. Then $h_j^{(J)}(Y^{[J]})=h_j(Y)^J$ vanishes on $R$, so $h_j^{(J)}$ lies in the $\bar{\mathsf F}$-span of the $P_j$, and
\[
\frac{\partial h_j^{(J)}}{\partial Z_i}(Y^{[J]})=\Bigl(\frac{\partial h_j}{\partial Y_i}(Y)\Bigr)^J .
\]
Hence the matrix $(\partial P_j/\partial Z_i)(Y^{[J]})$ has rank at least $c$ at the generic point of each $R_i$, and some $c\times c$ minor is nonzero there. Such a minor is a polynomial function on $\cW$ which does not vanish on the generic fibre, hence not on $\cW$.
\end{proof}

From now on, $J$, $H$, the rows $P_1,\ldots,P_{n_J}$ and the minor $\Delta$ are those of Lemma~\ref{lem:vertical}.

\subsection{The analytic branch and the contraction}
By (L2), for $x$ with $\delta(x)=\delta_0$ and $\norm{x-\eta}\le\varrho_0$ we have the column $G_x$ and $E(x)=y(x)-G_x(\theta)$, with $E(\eta)=0$.

\begin{lemma}\label{lem:contract}
There is a constant $C_2$ such that for $\U$-most $\ell$ the following holds. For every $x\in\cV_\ell(M)$ with $\delta(x)=\delta_0$ and $\norm{x-\eta}\le q^{-\ell^{C_2}}$ one has
\[
P_j\bigl(x,t,z,G_x^{[J]}\bigr)=0\quad\text{in }\cK
\]
for $1\le j\le n_J$.
\end{lemma}

\begin{proof}
If $n_J=0$ there is nothing to prove. For a polynomial $P(x,t,z,Z)$ we define
\[
P^\Phi(x,t,z,Z)=P\bigl(x^{[Q]},t,z,A(x,t)^{[J]}Z+b(x,t)^{[J]}\bigr),
\]
where $A^{[J]}$ and $b^{[J]}$ denote entrywise powers. Since $J$ is a power of $p$, the polynomial $P^\Phi(x,t,z,Y^{[J]})$ is the composite of $(x,t,z,Y)\mapsto P(x,t,z,Y^{[J]})$ with $\Phi$. Hence $P_j^\Phi(x,t,z,Y^{[J]})$ vanishes on $\cW$ by Proposition~\ref{prop:dimension}(b), and $P_j^\Phi$ defines an element of $\mathcal J_{J,H}$. The map $P\mapsto P^\Phi$ on $\mathsf F[Z]_{\le H}$ is the composition of the Frobenius $f(x,t,z)\mapsto f(x^{[Q]},t,z)$ of $\mathsf F$, applied to coefficients, with an affine change of variables. The latter is invertible over $\mathsf F$ because $\det A(x,t)$ does not vanish on $\cV\times\A^d$, which follows from (L1) with $N=1$ after substituting $t=x_0$. A field endomorphism maps linearly independent coefficient vectors to linearly independent ones, since it maps a nonzero maximal minor to a nonzero element. Hence the $P_j^\Phi$ are linearly independent and form another basis of $\mathcal J_{J,H}$. In particular all minors of size $n_J+1$ of the coefficient matrix of the $2n_J$ polynomials $P_1,\ldots,P_{n_J},P^\Phi_1,\ldots,P^\Phi_{n_J}$ vanish on $\cV\times\A^d$.

Let $\varphi(x,t,z)$ be a nonzero $n_J\times n_J$ minor of the coefficient matrix of $P_1,\ldots,P_{n_J}$. Its degree is polynomially bounded, and one of its coefficients as a polynomial in $(t,z)$ does not vanish on $\cV$. By Lemma~\ref{lem:approx}(c) the Gauss norm of $\varphi(\eta,t,z)$ has moderate inverse. Polynomials over $\FF$ of polynomially bounded degree are bounded by moderate quantities and are Lipschitz with moderate constants on fixed bounded sets. Hence, if $C_2$ is large enough, $\norm{\varphi(x,t,z)}^{-1}$ is moderate for all $x$ in the stated ball. Let $x\in\cV(M)$ be such a point. The vanishing of the minors of size $n_J+1$ specializes to $x$, so the specialized polynomials $P_j(x,t,z,Z)$ and $P_j^\Phi(x,t,z,Z)$ span the same $n_J$-dimensional $\cK$-subspace $\mathcal J_x$ of $\cK[Z]_{\le H}$. Indeed the transformed rows remain independent since coefficient Frobenius preserves a nonzero minor and the specialized affine substitution is invertible. Since $\delta(x)=\delta_0$, we have $P_j^\Phi(x,t,z,Z)=\sigma(P_j(x,t,z,\cdot))\bigl(A(x,t)^{[J]}Z+b(x,t)^{[J]}\bigr)$, where $\sigma$ acts on the coefficients in $\cK$.

Equip $\cK[Z]_{\le H}$ with the maximum of the Gauss norms of the coefficients and define
\[
\alpha_x=\sup\bigl\{\norm{P(t,z,G_x^{[J]})}:P\in\mathcal J_x,\ \norm P\le1\bigr\},
\]
which is finite. Let $P\in\mathcal J_x$ with $\norm P\le1$. Since the $P_j^\Phi(x,\cdot)$ span $\mathcal J_x$ and $\sigma$ is bijective on $\cK$, there is $P'\in\mathcal J_x$ with $P(Z)=\sigma(P')(A(x,t)^{[J]}Z+b(x,t)^{[J]})$. Then $\sigma(P')(Z)=P\bigl((A(x,t)^{-1})^{[J]}(Z-b(x,t)^{[J]})\bigr)$, because entrywise powers commute with matrix inversion, and the bounds in (L2) give $\norm{P'}^Q=\norm{\sigma(P')}\le C_0^{2JH}$. The difference equation in (L2) gives $(\sigma G_x)^{[J]}=A(x,t)^{[J]}G_x^{[J]}+b(x,t)^{[J]}$, hence
\[
P(t,z,G_x^{[J]})=\sigma(P')\bigl((\sigma G_x)^{[J]}\bigr)=\sigma\bigl(P'(t,z,G_x^{[J]})\bigr),
\]
and therefore $\norm{P(t,z,G_x^{[J]})}\le C_0^{2JH}\alpha_x^Q$. Taking the supremum, $\alpha_x\le C_0^{2JH}\alpha_x^Q$, so either $\alpha_x=0$ or $\alpha_x\ge C_0^{-2JH/(Q-1)}$, a quantity with moderate inverse.

On the other hand, $P_j(x,t,z,Y^{[J]})$ is a polynomial of polynomially bounded degree vanishing on $\cW$, so $\norm{P_j(\eta,t,z,G^{[J]})}$ is negligible. By (L2) and the moderate bounds on coefficients, $\norm{P_j(x,t,z,G_x^{[J]})}$ is at most this negligible quantity plus a moderate multiple of $\norm{x-\eta}$. Every $P\in\mathcal J_x$ with $\norm P\le1$ is a combination of the $P_j(x,\cdot)$ whose coefficients are bounded by a moderate quantity, by Cramer's rule with the pivot minor $\varphi(x,t,z)$. Hence $\alpha_x$ is bounded by a negligible quantity plus a moderate multiple of $\norm{x-\eta}$. Enlarging $C_2$, this bound is smaller than $C_0^{-2JH/(Q-1)}$ on the ball, so $\alpha_x=0$, which proves the lemma.
\end{proof}

\subsection{Controlling the error by a subtuple}
The algebraic section $y(x)$ and the analytic section $G_x(\theta)$ now satisfy common equations. Their Jacobian need not have the required rank at the original section. We use the interpolation estimate a second time to find an iterate at which a suitable minor is nonzero, and transfer that information back to the original coordinates.

\begin{lemma}\label{lem:control}
There are a set $I\subseteq\{1,\ldots,D\}$ with $\abs I=\mu$, a constant $C_3$, and a moderate sequence $K_\ell\ge1$ such that for $\U$-most $\ell$
\[
\norm{E(x)}\le K_\ell\,\norm{E_I(x)}
\]
for all $x\in\cV_\ell(M)$ with $\delta(x)=\delta_0$ and $\norm{x-\eta}\le q^{-\ell^{C_3}}$. Here $E_I$ is the subtuple of $E$ indexed by $I$, and its norm is zero if $I$ is empty.
\end{lemma}

\begin{proof}
If $\mu=D$ take $I=\{1,\ldots,D\}$ and $K_\ell=1$. Assume $c=D-\mu>0$. Choose $a$ with $\ell^a\ge\deg\Delta$ and let $N$ and $B=Q^N$ be as in Proposition~\ref{prop:dimension}(c). Since $\Delta$ does not vanish on $\cW$, the polynomial $\Delta\circ\Phi^N\circ S$ does not vanish on $\cV$. For $1\le j\le n_J$ we define
\[
Q_j(x,Z)=P_j\bigl(x^{[B]},\delta(x),A_N(x,x_0)^{[J]}Z+b_N(x,x_0)^{[J]}\bigr),
\]
whose degrees are polynomially bounded. By the chain rule, the matrix $(\partial Q_j/\partial Z_i)(x,y(x)^{[J]})$ is the product of the matrix $(\partial P_j/\partial Z_i)$ evaluated at $\Phi^N(S(x))$, with $Y$ replaced by $Y^{[J]}$, and of $A_N(x,x_0)^{[J]}$. The first factor has a $c\times c$ minor equal to $\Delta\circ\Phi^N\circ S$, which does not vanish on $\cV$, and the second factor is invertible at the generic point of $\cV$ by (L1). Hence some $c\times c$ minor of the product, with rows in a set $\mathcal R'$ and columns in a set $I'$, does not vanish on $\cV$. Let $I$ be the complement of $I'$, so $\abs I=\mu$. The value of this minor at $\eta$ has moderate inverse by Lemma~\ref{lem:approx}(c), and for $C_3$ large enough the same holds at all $x$ in the stated ball, by moderate Lipschitz bounds.

Let $x$ be in the ball and on $\cV$. The polynomials $Q_j(x,Z)$ vanish at $Z=y(x)^{[J]}$, because $S(\cV)\subseteq\cW$, $\Phi(\cW)\subseteq\cW$ and the $P_j(x,t,z,Y^{[J]})$ vanish on $\cW$. They also vanish at $Z=G_x(\theta)^{[J]}$. Indeed, applying $\sigma^N$ to the identity of Lemma~\ref{lem:contract} and using $\sigma^NG_x=A_N(x,t)G_x+b_N(x,t)$ gives
\[
P_j\bigl(x^{[B]},t,z,A_N(x,t)^{[J]}G_x^{[J]}+b_N(x,t)^{[J]}\bigr)=0 .
\]
The left side is an analytic function of $t$ on $\abs t\le q$ which is polynomial in $z$ and vanishes in $\cK$. Hence all its coefficients vanish, and we may evaluate at $t=\theta$, $z=(\zeta_1,\ldots,\zeta_h)$, which gives the claim because $\delta(x)=(\theta,\zeta)$.

Since $J$ is a power of $p$, $y(x)^{[J]}-G_x(\theta)^{[J]}=E(x)^{[J]}$. The Taylor formula in $Z$ around $y(x)^{[J]}$ gives, for each $j$,
\[
\begin{aligned}0&=Q_j\bigl(x,y(x)^{[J]}-E(x)^{[J]}\bigr)\\ &=-\sum_i\frac{\partial Q_j}{\partial Z_i}\bigl(x,y(x)^{[J]}\bigr)E_i(x)^J\\ &\quad+\sum_{\abs\gamma\ge2}\bigl(\mathcal D^{[\gamma]}_ZQ_j\bigr)\bigl(x,y(x)^{[J]}\bigr)\bigl(-E(x)^{[J]}\bigr)^\gamma .\end{aligned}
\]
The Hasse derivatives $\mathcal D^{[\gamma]}_ZQ_j$ have coefficients in $\FF$ and polynomially bounded degree, and are evaluated at points of moderately bounded norm, so the second sum has absolute value at most $K'_\ell\norm{E(x)}^{2J}$ for a moderate $K'_\ell$ when $\norm{E(x)}\le1$. Solving the equations indexed by $\mathcal R'$ for the coordinates indexed by $I'$, using the inverse of the chosen minor, we obtain a moderate $K''_\ell\ge1$ with
\[
\norm{E(x)}^J\le K''_\ell\max\bigl(\norm{E_I(x)}^J,\norm{E(x)}^{2J}\bigr).
\]
Enlarging $C_3$ we may assume $K''_\ell\norm{E(x)}^J<1$ on the ball, using the Lipschitz bound for $E$ and $E(\eta)=0$. Then the maximum cannot be attained by the second term unless $E(x)=0$, so $\norm{E(x)}^J\le K''_\ell\norm{E_I(x)}^J$, and $K_\ell=K''_\ell$ works.
\end{proof}

\subsection{Finite maps and the end of the proof}

\begin{lemma}\label{lem:finite}
Let $M$ be a complete algebraically closed valued field and let $\mathcal A$ be a nonzero quotient of $M\langle w_1,\ldots,w_\mu,s_1,\ldots,s_n\rangle$. If $\sup_{\Max\mathcal A}\abs{s_i}<1$ for every $i$, then $\mathcal A$ is a finite module over the image of $M\langle w\rangle$.
\end{lemma}

\begin{proof}
By Fact~\ref{fact:affinoid}(b) there is $e\ge1$ such that the residue norm of each $s_i^e$ is less than one, so there are representatives $f_i$ of $s_i^e$ in $M\langle w,s\rangle$ of Gauss norm at most some $\lambda<1$. Every $g\in M\langle w,s\rangle$ can be written as $g=r+\sum_is_i^eg_i$, where $r$ is a combination of the monomials $s^\alpha$ with $0\le\alpha_i<e$ with coefficients in $M\langle w\rangle$, and where $r$ and the $g_i$ have Gauss norm at most $\norm g$: assign each monomial with some exponent $\alpha_i\ge e$ to the first such index. In $\mathcal A$ we may replace $s_i^e$ by $f_i$, which gives $\bar g=\bar r+\bar g_1$ with $g_1=\sum_if_ig_i$ of Gauss norm at most $\lambda\norm g$. Iterating, $\bar g=\sum_{n\ge0}\bar r_n$, where $r_n$ has Gauss norm at most $\lambda^n\norm g$, and the series converges because ideals of affinoid algebras are closed. Hence the monomials $s^\alpha$ with $0\le\alpha_i<e$ generate $\mathcal A$ over $M\langle w\rangle$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lifting}]
The dimension estimate gives $\mu\le\nu$. We will obtain the opposite inequality by making the $\mu$ selected error coordinates into a finite map on a nonempty domain of dimension $\nu$. Equality will force that map to take the value zero.

Choose $\varrho\in\abs{M^\times}$ with $\varrho\le\varrho_1$. Let $\mathcal D$ be the affinoid algebra of the fibre ball $\{x\in X(M):\delta(x)=\delta_0,\ \norm{x-\eta}\le\varrho\}$, namely the quotient of the Tate algebra of the ball by the equations of $X$ with $\delta=\delta_0$. By (L2) the coordinates of $E$ belong to $\mathcal D$, and by (L4) their only common zero in $\Max\mathcal D$ is $\eta$. By the affinoid Nullstellensatz, some power of each coordinate of $x-\eta$ lies in the ideal generated by the coordinates of $E$. Taking a common exponent $B_0$ and bounding the supremum norms of the finitely many multipliers, we obtain a constant $C_4$ with
\begin{equation}\label{eq:loja}
\norm{x-\eta}^{B_0}\le C_4\norm{E(x)}
\end{equation}
for all $x\in X(M)$ with $\delta(x)=\delta_0$ and $\norm{x-\eta}\le\varrho$.

Let $I$, $C_3$ and $K_\ell$ be as in Lemma~\ref{lem:control}. Choose $C_5\ge C_3$ such that $\gamma_\ell=q^{-\ell^{C_5}}\le\varrho$, and then $C_6$ such that $\epsilon_\ell=q^{-\ell^{C_6}}$ satisfies $C_4K_\ell\epsilon_\ell\le q^{-1}\gamma_\ell^{B_0}$. Both radii lie in $q^{\mathbb Z}\subseteq\abs{M^\times}$. Consider
\[
\mathcal B_\ell=\bigl\{x\in\cV_\ell(M):\delta(x)=\delta_0,\ \norm{x-\eta}\le\gamma_\ell,\ \norm{E_I(x)}\le\epsilon_\ell\bigr\}.
\]
The point $\hat x_\ell$ of Lemma~\ref{lem:near} lies in $\mathcal B_\ell$, since its distance to $\eta$ is negligible and so is $\norm{E(\hat x_\ell)}$ by the Lipschitz bound. For every $x\in\mathcal B_\ell$, Lemma~\ref{lem:control} and \eqref{eq:loja} give $\norm{x-\eta}\le q^{-1/B_0}\gamma_\ell$.

Let $s$ be the coordinates other than the marking coordinates, choose $\varpi\in M$ with $\abs\varpi=\gamma_\ell$ and $\varepsilon\in M$ with $\abs\varepsilon=\epsilon_\ell$, and let $\mathcal A_\ell$ be the quotient of $M\langle w_i,s'_k:i\in I\rangle$, where $s'=(s-s(\eta))/\varpi$, by the generators of $I(\cV_\ell)$ with $\delta=\delta_0$ and by the elements $w_i-E_i/\varepsilon$. Then $\Max\mathcal A_\ell=\mathcal B_\ell$, the supremum of each $\abs{s'_k}$ on it is at most $q^{-1/B_0}<1$, and Lemma~\ref{lem:finite} shows that $\mathcal A_\ell$ is finite over the image of $M\langle w_i:i\in I\rangle$, whose Krull dimension is at most $\mu$.

We show that $\dim\mathcal A_\ell\ge\nu$. By Fact~\ref{fact:affinoid}(e), the completion of $\mathcal A_\ell$ at the maximal ideal of $\hat x_\ell$ is the quotient of a power series ring in $w-w(\hat x_\ell)$ and $s'-s'(\hat x_\ell)$ by the same equations, and the equations $w_i-E_i/\varepsilon$ allow the variables $w_i$ to be eliminated. Hence this completion is isomorphic to the completion of the local ring of the scheme $\cV_{\delta_0}$ of the proof of Lemma~\ref{lem:near} at the point $\hat x_\ell$. That local ring has dimension $\nu$, because $\cV_{\delta_0}$ is the base change of the generic fibre, a domain of dimension $\nu$ finitely generated over $\FF(\delta)$. Completion preserves dimension, so $\dim\mathcal A_\ell\ge\nu$.

Since $\mathcal A_\ell$ is integral over the image of $M\langle w_i:i\in I\rangle$, the dimension of this image is at least $\nu$. By Proposition~\ref{prop:dimension}, $\mu\le\nu$. A nonzero ideal of the domain $M\langle w_i\rangle$ has quotient of dimension at most $\mu-1$, so the map $M\langle w_i:i\in I\rangle\to\mathcal A_\ell$ is injective and $\mu=\nu$. By lying over, the maximal ideal of $M\langle w_i\rangle$ at $w=0$ is the contraction of a maximal ideal of $\mathcal A_\ell$, which corresponds to a point $x_\ell\in\mathcal B_\ell$ with $E_I(x_\ell)=0$. Lemma~\ref{lem:control} gives $E(x_\ell)=0$, and (L4) gives $x_\ell=\eta$, since $x_\ell\in X(M)$ and $\norm{x_\ell-\eta}\le\varrho_1$. When $\mu=0$ the same argument applies with $M$ in place of $M\langle w\rangle$. Thus $\eta\in\cV_\ell$, and since $\cV_\ell\subseteq X$ is $\FF$-irreducible and $\eta$ is a generic point of $X$, we conclude $\cV_\ell=X$ and $v=\dim X$.

Choose one $\ell$ for which all statements proved so far hold. We show that every polynomial $P$ over $\FF$ vanishing on $\cW=\cW_\ell$ vanishes at $\fa$. Since $\eta\in\cV$, Proposition~\ref{prop:dimension}(b) gives $P(\Phi^N(S(\eta)))=0$ for all $N\ge0$, hence $P(\eta,\delta_N,G(\theta^{1/Q^N}))=0$ by Lemma~\ref{lem:orbit}. For $j\ge0$ let $R_j=\beta_j^{\deg P}P(\eta,t,z,\mathcal A_j/\beta_j)$. Its degree in $t$ is at most $c'(j+1)$ for a constant $c'$ and its degree in $z$ is bounded. For given $j$ choose $N$ so large that Lemma~\ref{lem:interpolation} applies to $R_j$ with $B=Q^N$. Then
\[
\norm{R_j}\le\abs{R_j(\delta_N)}=\abs{P(\eta,\delta_N,G_j(\theta^{1/B}))-P(\eta,\delta_N,G(\theta^{1/B}))}\le C'q^{-\lambda^j},
\]
with $C'$ independent of $j$. Since $\beta_j$ has Gauss norm one, $\norm{P(\fa)}\le\max(\norm{R_j},C'q^{-\lambda^j})$, which tends to zero. Hence $P(\fa)=0$, and $\cW$ contains the locus of $\fa$ over $\FF$.

The variables $t,z_1,\ldots,z_h$ are algebraically independent over $M$, and $G$ has coordinates in the Gauss completion $\cK_t$ of $M(t)$. Elements of $\cK_t$ algebraically independent over $M(t)$ remain so over $M(t,z)$, because the monomials in $z$ are linearly independent over $\cK_t$ for the Gauss norm. Therefore
\[
\begin{aligned}
w&\ge\trdeg_\FF\FF(\eta,t,z,G)\\
 &=\dim X+d+\trdeg_{\FF(\eta)(t,z)}\FF(\eta)(t,z)(G)\\
 &\ge\dim X+d+\trdeg_{M(t)}M(t)(G).
\end{aligned}
\]
Combined with $w\le2v=2\dim X$ from Proposition~\ref{prop:dimension}(d), this proves the theorem.
\end{proof}

\section{Specialization to isolated Gauss points}\label{sec:specialization}

Theorem~\ref{thm:lifting} applies to an isolated point over a Gauss field. In this section we show that every formal family can be replaced by such a point without losing its dimension, which is the step that connects the lifting theorem with Theorem~\ref{thm:transfer}.

\subsection{Normalization and generic embeddings}

\begin{lemma}\label{lem:noether}
Let $K$ be a complete valued field and let $\fP$ be a prime ideal of $K\langle Y_1,\ldots,Y_n\rangle$. Let $H=\dim K\langle Y\rangle/\fP$. There are polynomials $\chi_1,\ldots,\chi_H\in\mathbb F_p[Y_1,\ldots,Y_n]$ such that the homomorphism $K\langle\chi_1,\ldots,\chi_H\rangle\to K\langle Y\rangle/\fP$ sending the $j$-th variable to the class of $\chi_j$ is finite and injective.
\end{lemma}

\begin{proof}
We argue by induction on $n$. If $\fP=0$ take $\chi_j=Y_j$. Otherwise choose $0\ne f\in\fP$ and, by Fact~\ref{fact:affinoid}(d), integers $e_i$ such that $f$, written in the variables $Y'_i=Y_i-Y_n^{e_i}$ for $i<n$ and $Y'_n=Y_n$, is $Y'_n$-distinguished up to a scalar. The substitution $Y_i\mapsto Y_i+Y_n^{e_i}$ is an automorphism of $K\langle Y\rangle$ with inverse $Y_i\mapsto Y_i-Y_n^{e_i}$, and $K\langle Y\rangle=K\langle Y'\rangle$. By Weierstrass division, $K\langle Y'\rangle/(f)$ is finite over $K\langle Y'_1,\ldots,Y'_{n-1}\rangle$, and hence so is $K\langle Y\rangle/\fP$. Let $\fP'$ be the kernel of $K\langle Y'_1,\ldots,Y'_{n-1}\rangle\to K\langle Y\rangle/\fP$, a prime ideal. By induction there are polynomials $\chi_j$ over $\mathbb F_p$ in $Y'_1,\ldots,Y'_{n-1}$ such that $K\langle\chi\rangle\to K\langle Y'_1,\ldots,Y'_{n-1}\rangle/\fP'$ is finite and injective. The composite is finite and injective, and the $\chi_j$ are polynomials over $\mathbb F_p$ in $Y$. The number of variables equals $H$ because finite injective maps preserve dimension.
\end{proof}

\begin{lemma}\label{lem:embedding}
Let $K$ be a complete discretely valued field, let $\mathcal B=K\langle Y_1,\ldots,Y_n\rangle/\fP$ with $\fP$ prime, and let $\chi_1,\ldots,\chi_H$ be as in Lemma~\ref{lem:noether}. Let $K'$ be the Gauss completion of $K(\chi_1,\ldots,\chi_H)$, where the $\chi_j$ are regarded as indeterminates. There are a finite extension $L$ of $K'$ and an injective ring homomorphism $\iota\colon\mathcal B\to L$ extending the inclusion $K\langle\chi\rangle\subseteq K'$, such that $\abs{\iota(f)}\le\norm f_{\sup}$ for all $f\in\mathcal B$. With $u=\iota(Y)\in L^n$, one has $\norm u\le1$ and $\iota(g)=g(u)$ for every $g\in K\langle Y\rangle$.
\end{lemma}

\begin{proof}
Let $T=K\langle\chi\rangle$. Its Gauss norm is multiplicative, so $\Frac(T)$ embeds into $K'$. The field $\Frac(\mathcal B)$ is finite over $\Frac(T)$, and we choose an embedding of it over $\Frac(T)$ into an algebraic closure of $K'$, and let $L$ be the compositum of its image with $K'$. Let $\iota$ be the restriction to $\mathcal B$. Let $f\in\mathcal B$ and let $\mu_f(X)=X^d+c_1X^{d-1}+\cdots+c_d$ be its minimal polynomial over $\Frac(T)$. Since $f$ is integral over the normal domain $T$ (Fact~\ref{fact:affinoid}(c)), the $c_i$ lie in $T$. The kernel of $T[X]\to\mathcal B$, $X\mapsto f$, is generated by $\mu_f$, as one sees by division by the monic polynomial $\mu_f$. Let $y$ be a maximal ideal of $T$ and $\tau$ a root of the reduction of $\mu_f$ at $y$ in an algebraic closure. Since $\mathcal B$ is integral over $T[f]$, lying over gives a maximal ideal of $\mathcal B$ at which $f$ takes the value $\tau$, so $\abs\tau\le\norm f_{\sup}$. As the $c_i$ are elementary symmetric functions of these roots, $\abs{c_i(y)}\le\norm f_{\sup}^i$ for all $y$, and by Fact~\ref{fact:affinoid}(b) the Gauss norm of $c_i$ is at most $\norm f_{\sup}^i$. In $K'$ the element $\iota(f)$ is a root of $\mu_f$, whose coefficients have absolute value at most $\norm f_{\sup}^i$, so $\abs{\iota(f)}\le\norm f_{\sup}$. Applied to $Y_i$ this gives $\norm u\le1$. For a polynomial $g$ the identity $\iota(g)=g(u)$ holds since $\iota$ is a ring homomorphism. A general $g$ is a limit of polynomials $g_n$ for the Gauss norm, and $\abs{\iota(g)-\iota(g_n)}\le\norm{g-g_n}_{\sup}\le\norm{g-g_n}$ while $g_n(u)\to g(u)$.
\end{proof}

\subsection{The specialization proposition}

\begin{proposition}\label{prop:special}
Let $L_c$ be a Gauss field of dimension $b$ with marking $(\theta,\zeta_1,\ldots,\zeta_b)$. Let $a\in\mathbb Z$, let $X=(X_1,\ldots,X_n)$ be variables, and let $\mathcal T=L_c\langle\theta^aX_1,\ldots,\theta^aX_n\rangle$ be the Tate algebra of the polydisc $\norm X\le q^{-a}$. Let $\varphi_1,\ldots,\varphi_{m'}\in\mathcal T$, and let $\gamma=(\gamma_1,\ldots,\gamma_g)\in L_c^g$ be elements algebraic over $\FF(\theta,\zeta_1,\ldots,\zeta_b)$ among which $\zeta_1,\ldots,\zeta_b$ occur. Let $\mathfrak J$ be a finite set of polynomials over $\FF$ in variables $(x_0,\Gamma,X,V)$, where $\Gamma=(\Gamma_1,\ldots,\Gamma_g)$ and $V=(V_1,\ldots,V_{m'})$, and let $\mathcal I\subseteq\mathcal T$ be the ideal generated by the elements $P(\theta,\gamma,X,\varphi(X))$ with $P\in\mathfrak J$. Let $\fP$ be a minimal prime of $\mathcal I$, and let $H=\dim\mathcal T/\fP$.

Then there are a Gauss field $L$ of dimension $b+H$, containing $L_c$ isometrically and with marking $(\theta,\zeta_1,\ldots,\zeta_{b+H})$, and $u\in L^n$ with $\norm u\le q^{-a}$, such that the following hold.
\begin{enumerate}
\item For $f\in\mathcal T$ one has $f(u)=0$ if and only if $f\in\fP$.
\item There are polynomials $\chi_1,\ldots,\chi_H$ over $\mathbb F_p$ with $\zeta_{b+j}=\chi_j(\theta^au)$.
\item Let $\eta=(\theta,\zeta_1,\ldots,\zeta_{b+H},\gamma,u,\varphi(u))$ and let $\mathbf X$ be its locus over $\FF$. Then $\dim\mathbf X=\trdeg_\FF\FF(\theta,\gamma,u,\varphi(u))$. Moreover there is $\varrho>0$ such that $\eta$ is the only point $x'=(\theta,\zeta_1,\ldots,\zeta_{b+H},\gamma',u',v')\in\mathbf X(M)$ with $\norm{x'-\eta}\le\varrho$ and $v'=\varphi(u')$.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:noether} to $\fP$ in the variables $Y=\theta^aX$, and Lemma~\ref{lem:embedding} with $K=L_c$. By Lemma~\ref{lem:gaussbasic}(c), the field $K'$, with the additional elements $\zeta_{b+j}=\chi_j$, is a Gauss field of dimension $b+H$, and so is its finite extension $L$. We obtain $\iota\colon\mathcal T/\fP\to L$, and we let $u=\theta^{-a}\iota(Y)$. Then (a) holds because $\iota$ is injective and $\iota(f)=f(u)$, and (b) holds because $\iota(\chi_j(Y))=\chi_j(\iota(Y))$.

In (c), the first assertion holds because $\zeta_1,\ldots,\zeta_b$ occur among the $\gamma_l$ and $\zeta_{b+j}$ is a polynomial over $\mathbb F_p$ in $\theta^au$. For the isolation, let $x'$ be as in (c). For each $l$ choose a polynomial $\mu_l(x_0,x_1,\ldots,x_b,T)$ over $\FF$ with $\mu_l(\theta,\zeta,\gamma_l)=0$ whose leading coefficient in $T$ is a nonzero polynomial in $(x_0,\ldots,x_b)$, obtained by clearing denominators in the minimal polynomial of $\gamma_l$. It vanishes on $\mathbf X$, so $\mu_l(\theta,\zeta,\gamma'_l)=0$, and by Lemma~\ref{lem:gaussbasic}(b) the polynomial $\mu_l(\theta,\zeta,T)$ is nonzero. If $\varrho$ is smaller than the distance from $\gamma_l$ to the other roots of these polynomials, then $\gamma'=\gamma$. Every $P\in\mathfrak J$ vanishes at $\eta$, hence on $\mathbf X$, so $P(\theta,\gamma,u',\varphi(u'))=0$, and the kernel $\fq'$ of evaluation at $u'$ on $\mathcal T$ contains $\mathcal I$. Note that $\norm{u'}\le q^{-a}$ when $\varrho\le q^{-a}$. Let $\fP_1,\ldots,\fP_\tau$ be the minimal primes of $\mathcal I$ other than $\fP$, choose $a_i\in\fP_i\setminus\fP$, and let $\alpha=a_1\cdots a_\tau$. By (a), $\alpha(u)\ne0$, and since elements of $\mathcal T$ are Lipschitz on the polydisc, $\alpha(u')\ne0$ for $\varrho$ small enough. The prime $\fq'$ contains a minimal prime of $\mathcal I$, which cannot be one of the $\fP_i$, so $\fP\subseteq\fq'$, and evaluation at $u'$ factors through $\mathcal T/\fP$. The relations $\zeta_{b+j}=\chi_j(\theta^au)$, after multiplication by a power of $\theta$ if $a<0$, are polynomial relations over $\FF$ satisfied by $\eta$, so they hold at $x'$, and evaluation at $u'$ sends $\chi_j$ to $\zeta_{b+j}$. The continuous evaluation maps among the $L_c$-algebra homomorphisms $\mathcal T/\fP\to M$ which send each $\chi_j$ to $\zeta_{b+j}$ preserve the values of all convergent series in the $\chi_j$ by continuity. They thus induce distinct $M$-algebra homomorphisms from $(\mathcal T/\fP)\otimes_{L_c\langle\chi\rangle}M$ to $M$, and there are finitely many, because this algebra is finite-dimensional over $M$. Each evaluation is determined by the image of $X$. One of them is $\iota$, with image $u$. If $\varrho$ is smaller than the distance from $u$ to the images of $X$ under the others, then $u'=u$, hence $v'=\varphi(u)$ and $x'=\eta$.
\end{proof}

\section{From functions to numbers}\label{sec:transfer}

Let $Q$ be the least common power of the constant field sizes of the modules in Theorem~\ref{thm:transfer}, and let $\FF=\mathbb F_Q$. Choose a finite extension $k_0$ of $\FF(\theta)$ containing all module coefficients and the inverses of all leading coefficients. Use the fixed embedding into $\Cinf$ in setting (N). For formal coefficients we identify the algebraic closure of $k$ in $C$ with $\bar k$ as in the introduction. Let $\varphi(U)$ consist of the exponential values and the evaluated Taylor columns in the theorem, with $U=(U_1,\ldots,U_n)$ a tuple of indeterminates. Each entry is entire with coefficients in $k_0$. Write $\GG(U)$ for the concatenation of the corresponding unevaluated columns. Every coefficient in $t$ of every entry is again an entire series over $k_0$.

\subsection{Preserving the functional degree}
The specialization must not lower the functional transcendence degree on the right of \eqref{master}. We encode this degree by determinants that a single prime ideal can preserve.
For the additional assertion of the theorem include all coefficients of the specified series in the finite field extension $k_0$. Every nonvanishing in the assertion will be preserved by exactly the same prime ideal argument as the determinants below. Let $D_0$ be the functional transcendence degree on the right of \eqref{master}. Choose $D_0$ entries of $\GG(\xi)$ algebraically independent over $L(t)$, and denote the corresponding functions of $U$ by $H_1,\ldots,H_{D_0}$. For each integer $b\ge1$ form the finite list
\[
 t^j H_1^{a_1}\cdots H_{D_0}^{a_{D_0}},
\]
where $0\le j,a_1,\ldots,a_{D_0}\le b$. At $\xi$ their matrix of coefficients in $t$, with one column for each member of this list, has full column rank over $L$. Indeed a dependence is a polynomial relation after collecting powers of $t$. Thus a finite square minor of full size is nonzero. For each $b$ we choose one such determinant $D_b(U)$. It is an entire series over $k_0$ since each of its entries uses only finitely many coefficients. Any specialization preserving all the nonvanishings $D_b(\xi)\ne0$ has functional degree at least $D_0$, even over a larger coefficient field. It suffices to preserve a single prime ideal to achieve this for every $b$.

\subsection{The coefficient field and the dimension of the germ}
Let $d_0=\trdeg_B B(\xi,\varphi(\xi))$. We will construct a Gauss field $L_c$ of dimension $b_0$, a tuple $\gamma$ as in Proposition~\ref{prop:special} and a prime $\fq$ of $\mathcal T=L_c\langle\theta^aU\rangle$ for an appropriate integer $a$. The prime will contain the graph equations for the given locus, have quotient of dimension at least $h$, and contain none of the $D_b$.

First let $B=k$. Take $L_c$ to be the completion of $k_0$ in $\Cinf$, $b_0=0$ and $\gamma$ a tuple of field generators including the module coefficients and the inverses just specified. Choose $a$ so that all $a_i$ lie in the disc of radius $q^{-a}$. Expansion at $(a_i)$ followed by substitution $U_i-a_i\mapsto x_i$ gives a homomorphism $\mathcal T\to S$. Denote its kernel by $\fq$. The defining equations over $k_0$ of the locus of $(\xi,\varphi(\xi))$ vanish under this substitution, and none of the determinants does.

Here the centre need not be rational over $L_c$. To see that $\dim\mathcal T/\fq\ge h$, extend the ideal to $\Cinf\langle\theta^a U\rangle$. The completion of this quotient at the centre maps onto $S$, because its ambient completion is $\Cinf[[U_i-a_i:i]]$ and the $x_i$ topologically generate $S$. On the other hand the extended quotient has dimension at most $\dim\mathcal T/\fq$. Indeed the successive distinguished equations in Lemma~\ref{lem:noether} remain distinguished over $\Cinf$ and Weierstrass division at each stage still gives a finite map from the same number of variables. This argument only needs finiteness after extension. Completion preserves local dimension, proving the assertion.

Now let $B=C$ and present $S=C[[U]]/\fp$ using the specified generators. Take generators of the ideal of the locus of $(\xi,\varphi(\xi))$ over $C$, and let $K$ be generated over $k_0$ by their coefficients. Choose a transcendence basis $\kappa_1,\ldots,\kappa_{b_0}$ over $k_0$. Embed $K$ into a finite extension $L_c$ of the Gauss completion of the completion of $k_0$ with $b_0$ independent variables, sending the $\kappa_i$ to these variables. This is possible since the remaining extension is finite. We identify $K$ with its image when extending power series coefficientwise. Let $\gamma$ consist of the chosen basis, the coefficients of the equations and the generators used in setting (N).

There is a short way to preserve the dimension without choosing a norm on $C$. Contract $\fp$ to $\fp_0$ in $K[[U]]$. The quotient by $\fp_0$ has dimension at least $h$. Indeed for any field extension $K'/K$ and ideal $I\subset K[[U]]$, the quotient by $IK'[[U]]$ has the same Hilbert-Samuel function as the quotient by $I$, by reduction modulo each power of $(U)$ and scalar extension. Apply this first to $K'=C$ and use $\fp_0 C[[U]]\subseteq\fp$. Next take $K'=L_c$ and a minimal prime $\fq_0$ of $\fp_0 L_c[[U]]$ of maximal dimension. It contracts to $\fp_0$ by flatness and going down. For clarity, $K[[U]]\to K'[[U]]$ is flat by the local criterion for flatness \cite[Chapter 8]{matsumura1986}, since the target is Noetherian and complete and the associated graded extension $K[U]\to K'[U]$ is flat. Equivalently, each reduction modulo $(U)^j$ is free over the corresponding reduction of $K[[U]]$, by a vector space basis of $K'$ over $K$.

Take $a=0$ and $\fq=\fq_0\cap\mathcal T$. The completion at the origin of $\mathcal T/\fq$ surjects onto $L_c[[U]]/\fq_0$, so $\dim\mathcal T/\fq\ge h$. The graph equations belong to $\fq$ and none of the $D_b$ does, by contraction. In particular no topology on the field of the original formal coefficients has been used.

In either case write the chosen equations as polynomials in $(\theta,\gamma,U,V)$ over $\FF$, clearing any nonzero constant denominators. Their common zero set in $(U,V)$ over the chosen coefficient field has dimension $d_0$, by invariance of dimension under field extension. Let $\mathcal I$ be their ideal after substituting $V=\varphi(U)$ in $\mathcal T$. Choose a minimal prime $\fP\subseteq\fq$ of $\mathcal I$. Its dimension $H$ (the dimension of its quotient) is at least $h$. Proposition~\ref{prop:special} gives an isolated graph point $\eta$ with $b_0+H$ marking variables in addition to $\theta$. Denote its input by $u$, its Gauss field by $L_*$ and the completed algebraic closure by $M$. It contains an isometric copy of $\Cinf$ compatible with $k_0$, by extending the inclusion of the completion of $k_0$ to algebraic closures and completing. The locus $X$ of $\eta$ over $\FF$ satisfies
\begin{equation}\label{topbound}
 \dim X\le 1+b_0+d_0,\qquad
 \trdeg_{M(t)}M(t)(\GG(u))\ge D_0 .
\end{equation}
The first inequality uses the polynomial normalization coordinates and $\trdeg_\FF\FF(\theta,\gamma)=1+b_0$. The second follows from the determinants, since $D_b\notin\fP$ for every $b$.

\subsection{Verification of the lifting hypotheses}
We take $y$ to be projection onto the evaluated Taylor columns. For each module apply $J_{l_i-1}$ to \eqref{comp} and iterate until the coefficient Frobenius is $\sigma_Q$. Use the coordinates for $\theta,\gamma$ and the exponential values to write the resulting affine maps as polynomials over $\FF$. In particular an inverse leading coefficient is a separate coordinate with its polynomial inverse relation. Taking the direct sum gives the required system with $G=\GG(u)$.

For (L1), every determinant on substituting $t=x_0$ is a product of nonzero constants, powers of inverse leading coefficients and factors $x_0-x_0^{q^j}$ with $j>0$. The inverse relations hold on $X$ and $x_0$ is transcendental on a dominant marking. For (L2), write $v_i'$ for the nearby exponential coordinate and use the analytic branch
\[
 u_i^*=u_i+\log_{\phi_i}(v_i'-e_{\phi_i}(u_i)),\qquad G_x=\GG(u^*).
\]
On $X$ near the point at fixed marking the coefficients in $\gamma$ stay fixed since each satisfies a nonzero polynomial with the marking fixed. Hence the difference equation holds there. The partial fractions and local isometry give uniform bounds and Lipschitz estimates in the radius $q$ norm. For example, on a fixed bounded input disc of radius $R$ each additive term of degree $d$ and coefficient norm $c$ has Lipschitz constant at most $cR^{d-1}$, and the resulting constants are bounded by convergence. The inverses of the matrices are bounded in Gauss norm near the point by the determinant formula. Evaluation at $\theta$ gives analytic functions of $x$ on a sufficiently small ball. If $E(x)=0$ on $X$, then \eqref{tel} forces each input coordinate to equal $u_i^*$, because the algebraic relation \eqref{tel} holds everywhere on $X$. All graph equations then hold, so the isolation in Proposition~\ref{prop:special} proves (L4).

Finally, truncate each partial fraction sum for $\Dt a\sigma^j f$ at $n=s+s_0$ for an integer $s\ge0$. The estimate following \eqref{crec} gives a uniform tail bound $q^{-q^s}$ by increasing the fixed $s_0$. The denominators are powers $(\theta^{b^{n+j}}-t)^{a+1}$, where $b$ denotes the constant field size of the block. Dividing each factor by its constant term gives a unit of norm one throughout the disc. Their product over the finite list of columns and $n\le s+s_0$ has degree $O(s+1)$, as do the numerators after clearing denominators. This proves (L3). Theorem~\ref{thm:lifting} and \eqref{topbound} now give
\[
 1+b_0+d_0\ge \dim X\ge 1+b_0+H+D_0\ge 1+b_0+h+D_0.
\]
Cancelling proves \eqref{master}. For the second assertion, all $D\in\mathcal D$ avoid $\fq$ by the same contraction argument. Thus $D(u)\ne0$ simultaneously, and we may use $d$ instead of $D_0$ in the last estimate.

\section{Endomorphisms and restriction of scalars}\label{sec:norm}

In Sections~\ref{sec:norm} to~\ref{sec:joint} all modules are over $A=\Fq[T]$ with $T$ acting on the tangent space by $\theta$. Thus their coefficient Frobenius is $\sigma=\sigma_q$. We first explain which arguments must be counted together. A morphism $\phi\to\psi$ is an additive $\Fq$-linear polynomial $P$ with $P\phi_T=\psi_TP$, where multiplication denotes composition. A nonzero morphism is an isogeny. Its linear coefficient $dP$ is nonzero, since comparison of the lowest nonzero terms otherwise gives $\theta^{q^i}=\theta$ for some $i>0$. Uniqueness of the exponential series gives
\[
 P(e_\phi(u))=e_\psi((dP)u).
\]
In particular a morphism is determined by $dP$.

We recall the analytic uniformization theorem for Drinfeld modules \cite[Chapter 4]{goss1996}. The kernel $\Lambda_\phi$ of $e_\phi$ in $\Cinf$ is a discrete free $A$-module of rank $r$. Every such lattice occurs and the scalars carrying one lattice into another are exactly the differentials of morphisms. In particular isogenies admit reverse isogenies whose composites are multiplication by a nonzero polynomial in $A$, by clearing the finite index of the image lattice. These statements about lattices are the standard uniformization input. For modules over $\bar k$ every morphism has algebraic coefficients. In fact its finite kernel is stable under $\phi_T$ and so is killed by some nonzero element of $A$ by finite dimensionality over $\Fq$. All its roots are therefore algebraic. Comparison of highest terms in the intertwining identity makes the leading coefficient algebraic as well. This argument also applies over an algebraically closed extension. It shows in particular that existence of a morphism over a larger field gives one over $\bar k$.

Identify the endomorphism ring $R_\phi$ with its differentials. It is an $A$-submodule of the finite free module $\End_A(\Lambda_\phi)$, hence finite free. Its fraction field $E_\phi=kR_\phi$ is a field since it is a finite dimensional domain over $k$. It is precisely the set of scalars preserving $P_\phi=k\Lambda_\phi$, by clearing denominators on a lattice basis. Thus
\[
 \dim_{E_\phi}P_\phi=r/[E_\phi:k].
\]
The space $P_\phi$ consists of the arguments whose exponentials are torsion, that is, killed by a nonzero $\phi_a$ with $a\in A$. For a translated argument the same conclusion follows because $e_\phi$ is invertible for formal composition at zero. In setting (F) only the zero argument can have torsion exponential.

\subsection{Comparison of columns}
We call two fields in a common overfield algebraically equivalent if their compositum is algebraic over each of them. A list of observations is compared over $\bar k$ at $\theta$ and over $L(t)$ before evaluation. Adjoining $\bar k$ in setting (N) leaves transcendence degrees unchanged.

\begin{lemma}\label{isog}
For an isogeny $P:\phi\to\psi$, the observations of length $l$ at $u$ for $\phi$ and at $(dP)u$ for $\psi$ generate algebraically equivalent fields. The unevaluated columns generate the same field over $L(t)$. For a single module, the observations of length $l$ at any $E_\phi$-linear combination of arguments are algebraic over those of length at least $l$ at the arguments. The analogous functional assertion holds with field membership.
\end{lemma}
\begin{proof}
Write $P(Z)=\sum_i b_i Z^{q^i}$. Coefficient comparison gives, for $j\ge1$,
\[
 \sigma^j f_{\psi,(dP)u}=\sum_i b_i^{q^j}\sigma^{i+j} f_{\phi,u}.
\]
Higher positive twists are polynomial expressions in $t$, the entries of $G_{\phi,u}$ and the endpoint $e_\phi(u)$ by \eqref{comp}. These identities persist after Taylor expansion and evaluation. To reverse the comparison, use a reverse isogeny. For $a\in A\setminus\{0\}$ the shift identity gives $f_{\phi,a(\theta)u}=a(t)f_{\phi,u}+R(t)$ where $R$ has coefficients in $\bar k[e_\phi(u)]$, by induction on the degree. The endpoint $e_\phi(u)$ is algebraic over $\bar k(e_\phi(a(\theta)u))$. The Taylor multiplier $a(t+\epsilon)$ is invertible modulo $\epsilon^l$ both over $L(t)$ and at $\theta$. This recovers the original data. Additivity and a common denominator give the last assertion.
\end{proof}

\subsection{Separating the endomorphism field}
We recall the normalization behind the numerical family inequality of \cite[Section 7]{baker2026rank}. Let $m$ be the inseparable degree of $E=E_\phi$ over $k$. Then
\begin{equation}\label{sep}
 \theta^{1/m}\in E,\qquad E^m/k\ \text{is separable},\qquad E=E^m(\theta^{1/m}).
\end{equation}
Indeed a function field $E$ of one variable over a finite field satisfies $[E:E^p]=p$ by the tower law and Frobenius. A nonconstant element $z$ is separating precisely when $z\notin E^p$, by the differential criterion for separability (equivalently $z$ is a $p$-basis). Starting at $\theta$, each time the extension is inseparable one may take a $p$-th root in $E$, decreasing the inseparable degree by a factor $p$. Raising to the power $m$ proves the second assertion and disjointness of separable and purely inseparable extensions proves the last.

Let $\mathcal O_E$ be the integral closure of $A$ in $E$. Since $R_\phi$ is an order, some nonzero $a\in A$ satisfies $a\mathcal O_E\subseteq R_\phi$. The lattice $\Lambda^*=\mathcal O_E\Lambda_\phi$ is between $\Lambda_\phi$ and $a^{-1}\Lambda_\phi$. The associated module $\phi^*$ and the isogeny of differential one from $\phi$ are defined over $\bar k$. Indeed the kernel consists of algebraic torsion points, the linear coefficient fixes the scalar of the isogeny, and the intertwining identity then determines the target polynomial by comparing coefficients. The endomorphism ring of $\phi^*$ is $\mathcal O_E$, since any scalar preserving the lattice belongs to $E$ and is integral by its action on the lattice.

The element $\theta^{1/m}$ therefore gives an endomorphism $D$ whose $m$-fold composite is $\phi_T^*$. Its degree in $q$-powers is $n=r/m$. For a polynomial or series $H$ we write $H^{(m)}$ for the result of raising its coefficients to the power $m$ while leaving its variables fixed. The module $\psi$ given by $\psi_T=D^{(m)}$ has rank $n$ and
\begin{equation}\label{midentity}
 e_\psi(u^m)=e_{\phi^*}(u)^m,\qquad
 \Lambda_\psi=\Lambda^{*\,m},\qquad E_\psi=E^m .
\end{equation}
Here $\Lambda^{*\,m}$ denotes the set of $m$-th powers. The first identity follows from $D(e_{\phi^*}(u))=e_{\phi^*}(\theta^{1/m}u)$ and uniqueness. For the last, $k\Lambda_\psi=(k\Lambda^*)^m$ since $\Lambda^*$ is stable under $\theta^{1/m}$, and one compares stabilizers. We refer to $\psi$ as the normalized module.

Conversely, for a module $\psi$ with separable endomorphism field and any $p$-power $m$, the $m$-fold composite of $\psi_T^{(1/m)}$ defines a module $\chi$ of rank $m\rank\psi$. The same exponential identity gives $\Lambda_\chi=\Lambda_\psi^{1/m}$. It is stable under $\theta^{1/m}$ and $k\Lambda_\chi=(k\Lambda_\psi)^{1/m}$. Thus $E_\chi=E_\psi^{1/m}$. For example, taking $\psi$ to be the Carlitz module and $m=p$ gives $e_\chi(1)^p=e_C(1)$. Counting the two arguments independently would give a false conclusion even though the two original ranks differ.

\subsection{How many Taylor coefficients survive restriction?}
The following calculation allows unequal orders even when two modules become isogenous only after normalization.

\begin{lemma}\label{reshape}
For $\phi$ and its normalized module $\psi$, observations of length $l$ for $\phi$ at $u$ and of length $ml$ for $\psi$ at $u^m$ generate algebraically equivalent fields over $\bar k$. The functional fields over $L(t)$ are also algebraically equivalent.
\end{lemma}
\begin{proof}
By Lemma~\ref{isog} we may replace $\phi$ by $\phi^*$ and keep the argument. Write $f=f_{\phi^*,u}$ and use a variable $s$ for the generating function of $\psi$. Let $D^{\circ a}(Z)=\sum_{d=0}^{na}b_{ad}Z^{q^d}$ with $b_{a,na}\ne0$ and $D^{\circ0}(Z)=Z$. Group the indices of the generating series for $\psi$ in blocks of $m$. For $1\le j\le n$ this gives
\begin{align}
 \sigma^j f_{\psi,u^m}(s)
 &=\sum_{a=0}^{m-1}s^{m-1-a} B_{aj}(s^m), \label{split}\\
 B_{aj}(t)&=\sum_{d=0}^{na} b_{ad}^{m q^j}(\sigma^{d+j} f)^{(m)}(t).\nonumber
\end{align}
Indeed the coefficient of $s^{m(i+1)-1-a}$ before twisting is $e_{\phi^*}(\theta^{a/m}u/\theta^{i+1})^m$. Applying $D^{\circ a}$ to the division point at index $i$ gives exactly this expression before the $m$-th power. In the order of increasing $a$ and then $j$, the change of coordinates from the $mn$ positive twists with coefficients raised to $m$ to the $B_{aj}$ is triangular with nonzero diagonal.

Substitute $s=\theta+w$ and reduce modulo $w^{ml}$. Since $(\theta+w)^m=\theta^m+w^m$, the $m$ polynomials $(\theta+w)^{m-1-a}$ form a basis over $\bar k[w^m]/(w^{ml})$ of $\bar k[w]/(w^{ml})$, by a triangular change from $1,w,\ldots,w^{m-1}$. The same is true after scalar extension. Thus for each $j$ the left hand coefficients recover all length $l$ expansions of $B_{aj}$ at $\theta^m$ and conversely. For any of the positive twists $H$, the coefficient of $(w^m)^i$ in $H^{(m)}(\theta^m+w^m)$ is $(\Dt i H(\theta))^m$. Together with \eqref{midentity} this proves the first assertion. For the functional assertion substitute $s=t+w$ in \eqref{split} and use the same basis over $L(t)$. In this case $(\Dt i H(t))^m$ occurs. The two comparisons require only adjoining $m$-th roots, and make sense in an algebraic closure of the relevant fraction field even when $S$ is imperfect.
\end{proof}

\section{Independence of the nonperiodic directions}\label{sec:galois}

We now calculate the functional contribution of arguments independent modulo periods. The order zero strategy of using division points and separating the different isogeny classes is due to Baker \cite[Sections 4 and 7]{baker2026rank}. We include the arguments, working throughout with the normalized modules. This permits the use of separable endomorphism fields in the representation theory, even for the application to inseparable fields. The Taylor coefficients enter through the topology of one local field.

Let $\psi_\lambda$ be a finite family of pairwise nonisogenous modules over $\bar k$ with separable endomorphism fields $E_\lambda$ and ranks $n_\lambda$. When considering one of them we omit the index and write $R=R_\psi$, $E=E_\psi$, $n=\rank\psi$. Let $O=\Fq[[t]]$, $K_T=\Fq((t))$, with $T$ acting as $t$, and let $\Omega$ be an algebraic closure of $K_T$. The $T$-adic Tate module and its rationalization are
\[
 T_T\psi=\varprojlim_b\ker\psi_{T^b},\qquad V_\psi=T_T\psi\otimes_O K_T ,
\]
where the transition maps are $\psi_T$. The isomorphism $\Lambda_\psi/T^b\Lambda_\psi\to\ker\psi_{T^b}$ sends $\omega$ to $e_\psi(\omega/\theta^b)$. It is injective by the definition of the lattice and both sides have $q^{bn}$ elements by separability. Thus $V_\psi$ is free of rank $n/[E:k]$ over $E_T=E\otimes_k K_T$, a product of fields, by extension of the $E$-action on the rational lattice.

Let $K$ be a finitely generated extension of $k$ containing all module coefficients and coefficients of a basis of each endomorphism ring. We allow finite enlargements and take a separable closure $K^{\rm sep}$. Write $\Gamma_K=\Gal(K^{\rm sep}/K)$ and $\rho_\psi$ for its action on $V_\psi$. We use two arithmetic theorems on Galois representations.
\begin{enumerate}
\item By Pink's open image theorem \cite[Theorem 0.2]{pink1997}, $\rho_\psi(\Gamma_K)$ is open in $\GL_{E_T}(V_\psi)$. The characteristic map is injective, the field is finitely generated and all geometric endomorphisms are defined over it.
\item The Tate conjecture for Drinfeld modules, proved independently by Taguchi \cite{taguchi1995,taguchi1996} and Tamagawa \cite{tamagawa1994}, in the form stated in \cite[Theorem~1.1]{pinkruetsche2009}, identifies $\operatorname{Hom}_K(\psi,\psi')\otimes_A K_T$ with the equivariant $K_T$-linear maps between the rational Tate modules. This also applies over finite extensions and when the other module has inseparable endomorphism field. The space of intertwiners commutes with scalar extension to $\Omega$, being the common kernel of linear equations in finitely many unknowns.
\end{enumerate}

\subsection{One module}
Let $\alpha_1,\ldots,\alpha_d\in K$ be independent over $R$ for the action by endomorphism polynomials. Choose compatible division points $x_{ib}$ above each $\alpha_i$, so $\psi_T(x_{i1})=\alpha_i$ and $\psi_T(x_{i,b+1})=x_{ib}$. These points are separable over $K$. Write
\[
 c_i(\gamma)=(\gamma x_{ib}-x_{ib})_{b\ge1},\qquad
 c=(c_1,\ldots,c_d).
\]
Then $c(\gamma\delta)=c(\gamma)+\rho_\psi(\gamma)c(\delta)$ with the diagonal action.

\begin{lemma}\label{kum}
The image $W=c(\ker\rho_\psi)$ contains an open $O$-lattice in $V_\psi^d$.
\end{lemma}
\begin{proof}
This is the local Kummer argument. For the adelic theory see \cite{pink2016}. The cocycle law makes $W$ an additive group stable under the linear image. Its $K_T$-span is stable under every $E_T$-linear endomorphism $X$ of $V_\psi$, since $1+t^bX$ lies in the image for sufficiently large $b$. If the span is proper there is a nonzero row $(a_i)\in E_T^d$ with $\sum_i a_iw_i=0$ on $W$. Indeed project to a deficient field factor by its idempotent and use matrix units there. They allow any row of an $n/[E:k]$ by $d$ matrix to be moved to any other row, with the remaining rows set to zero. The possible rows form a proper vector subspace over that factor, so a nonzero linear functional kills them all. Extend by zero on the other factors and clear a power of $t$ to arrange $a_i\in R\otimes_A O$.

Now $z=\sum_i a_ic_i$ factors through the image of $\rho_\psi$, since it vanishes on the kernel. Choose a central scalar $g_0=(1+t^b)I$ there with $b>0$. Computing $z(g_0g)=z(gg_0)$ gives $t^b z(g)=(g-1)z(g_0)$. Choose an $A$-basis $b_s$ of $R$ and truncate the coefficients of each $a_i$ in that basis modulo $t^m$, obtaining $a_{im}=\sum_s P_{ism}(T)b_s$ with $\deg P_{ism}<m$. Let $\zeta_m$ be the $m$-th component of $z(g_0)$. The preceding identity at level $m$ shows that
\[
 y_m=\psi_{T^b}\Big(\sum_i a_{im}(x_{im})\Big)-\zeta_m
 \quad\text{belongs to }K,\qquad
 \psi_{T^m}(y_m)=\psi_{T^b}\Big(\sum_i a_{im}(\alpha_i)\Big).
\]
Indeed the first expression lies in $K^{\rm sep}$ and is fixed by $\Gamma_K$.

We justify the finiteness of the possible $y_m$. Take a normal projective model of $K$ over $\Fq$, obtained by normalizing a projective model, and for each prime divisor $v$ write $P_v(x)=\max(0,-v(x))$, with $P_v(0)=0$. Let $D=q^n$. For a constant $C_v\ge0$ one has
\[
 |P_v(\psi_T(x))-D P_v(x)|\le C_v
\]
for all $x\in K$. In fact above a fixed pole order the leading term strictly dominates every other term, and below it the pole orders of the images are bounded. At places with integral coefficients and unit leading coefficient one can take $C_v=0$. Iteration gives an error at most $C_v(D^j-1)/(D-1)$ for $\psi_{T^j}$. The right hand side of the identity for $\psi_{T^m}(y_m)$ is an $\Fq$-linear combination of $\psi_{T^{j+b}}(b_s(\alpha_i))$ for $j<m$. Its pole order is at most $D^{m+b}(\max_{s,i}P_v(b_s(\alpha_i))+C_v/(D-1))$. Using the lower bound on the left gives a bound for $P_v(y_m)$ independent of $m$ and zero outside a fixed finite set. Thus the $y_m$ belong to the space of global sections of a fixed divisorial sheaf. This space is finite dimensional over a finite field by projectivity \cite[Chapter III, Section 5]{hartshorne1977}, hence finite.

Choose $m'<m''$ arbitrarily large with $y_{m'}=y_{m''}$. Subtracting the two identities after applying $\psi_{T^{m''-m'}}$ to the first gives $a_{i,m''}=T^{m''-m'}a_{i,m'}$ for all $i$ by independence and torsion freeness of $R$. For a nonzero $a_i$ both truncations have the same finite $t$-adic order for large $m'$, a contradiction. Thus $W$ spans. Choose a $K_T$-basis in $W$. By openness every scalar $1+t^c u$ with $u\in O$ belongs to the image for a fixed sufficiently large $c$. Subtracting each basis vector from its multiple proves the lattice assertion.
\end{proof}

\subsection{Taylor expansions of Galois matrices}
For a positive integer $l$ write $T_l=\Omega[\epsilon]/(\epsilon^l)$ and use $J_{l-1}$ on Laurent series in $K_T$, by expanding at $t+\epsilon$. The image of any open additive subgroup of $K_T^d$ under this map is Zariski dense in the affine space $T_l^d$. Indeed it contains the image of $(t^bO)^d$ for some $b$ and $J_{l-1}(t^b)$ is a unit. Choose a power $P$ of $p$ with $P\ge l$. For one coordinate take
\[
 u=\sum_{i=0}^{l-1}t^i u_i,
\]
with $u_i\in\Fq[[t^P]]$. Then $J_{l-1}(u_i)=u_i$. The coordinates are an invertible triangular linear change of the $u_i$ with diagonal one. A product of infinite subsets of a field is Zariski dense by induction on the number of variables. This also proves the assertion for different truncation lengths and for any nonempty open set by translation.

Let $l$ be a maximum length for all modules in this section. Apply $J_{l-1}$ entrywise in period bases to the linear representations. To describe the closure for one module take a $K_T$-basis of the vector space $\End_{E_T}(V_\psi)$. Its Taylor images form a $T_l$-basis of the algebra obtained by scalar extension along $J_{l-1}:K_T\to T_l$, since a nonzero minor stays a unit. This algebra is a product of full matrix algebras over $T_l$. Indeed $E_T$ is separable, so its primitive factors split over $\Omega$ and their simple roots lift uniquely modulo $\epsilon^l$ by Hensel's lemma. Equivalently, tensor a matrix algebra over each factor with $T_l$ and use the lifted roots. Pink's theorem and the density just proved show that the one-module closure in the invertible matrices is the whole unit group of this product, since the Taylor coefficients of the basis coordinates range over a dense set. This holds after any finite extension of $K$.

In particular the simple factors of the representation on columns of length $l$ occur already in length one. They are the standard spaces $V_{\psi,\eta}$ for the embeddings $\eta:E\to\Omega$ over $k$ (using $\theta\mapsto t$), by filtering by powers of $\epsilon$. Each is irreducible on every open subgroup of $\Gamma_K$ by the same density. We need a separation property also after twists. For an integer $a$ the notation $W^{(p^a)}$ on representations over $\Omega$ means applying the indicated field automorphism to the matrices.

\begin{lemma}\label{twistsep}
If $\psi,\psi'$ are distinct members of the normalized family, no twists $V_{\psi,\eta}^{(p^a)}$ and $V_{\psi',\eta'}^{(p^{a'})}$ are isomorphic on an open subgroup of $\Gamma_K$.
\end{lemma}
\begin{proof}
Interchange the modules and untwist both sides so that the comparison is with $V_{\psi',\eta'}^{(1/m)}$ for a power $m$ of $p$. Take the module $\chi$ obtained from $\psi'$ by the converse construction in Section~\ref{sec:norm}, enlarging $K$ by a finite extension as necessary. The Tate module of $\chi$ is obtained by taking $m$-th roots of the towers of $\psi'$ and retaining terms numbered $m,2m,\ldots$. This is a bijection since intermediate terms are recovered by applying $\psi_T'^{(1/m)}$ successively. On the full root tower use the parameter $s$ for this last operator. Then $s^m=t$, and in the transported basis a matrix entry $\sum c_it^i$ becomes $\sum c_i^{1/m}s^i$. This description is equivariant since field automorphisms commute with unique purely inseparable roots. After scalar extension to $\Omega$ the ring is $\Omega[s]/((s-t^{1/m})^m)$. Multiplying its free module by $(s-t^{1/m})^{m-1}$ gives a subrepresentation isomorphic to $(V_{\psi'}\otimes\Omega)^{(1/m)}$ by evaluation at $s=t^{1/m}$.

The alleged isomorphism, preceded by projection onto $V_{\psi,\eta}$ and followed by this inclusion, would give a nonzero intertwiner from $V_\psi$ to $V_\chi$ after scalar extension. The Tate theorem gives an isogeny over a finite extension, hence over $\bar k$. For $m=1$ this contradicts the choice of the family. For $m>1$ it contradicts $E_\psi=E_\chi$, since the latter contains $\theta^{1/m}$ and the former is separable. Isogenous modules have the same field of scalars preserving their rational lattices because these lattices are homothetic.
\end{proof}

\subsection{Joint translations}
For each $\lambda$ take $d_\lambda$ points independent over $R_{\psi_\lambda}$, with compatible divisions as above. Write $V$ for the direct sum of $d_\lambda$ copies of the length $l$ Taylor column space $T_l^{n_\lambda}$ over all $\lambda$. Take the Zariski closure $\widetilde H$ over $\Omega$ of the simultaneous Taylor matrices and cocycles in the semidirect product with $V$. Let $H$ be its projection on the linear part and $U$ its kernel there, viewed as an additive subgroup of $V$. We work with reduced groups over the algebraically closed field $\Omega$. Images of algebraic group homomorphisms are closed \cite[Section 1]{milne2017}. After a finite extension we may assume $\widetilde H$ connected, since the inverse image of the identity component is a closed subgroup of finite index and hence open. All the preceding results remain valid.

\begin{proposition}\label{translate}
One has $U=V$.
\end{proposition}
\begin{proof}
Reduce the linear part modulo $\epsilon$ and call the image $H_0$. It is a connected subgroup of a product of general linear groups projecting onto each factor. Its unipotent radical maps to a normal connected unipotent subgroup in every factor and is therefore trivial. Thus $H_0$ is reductive. Its connected centre maps to scalars on each factor and has nontrivial image there, since the derived group has trivial determinant and a connected reductive group is the product of its connected centre and its derived group \cite{milne2017}. Since a torus is irreducible, choose a point of the central torus with every scalar different from one, avoiding finitely many proper closed subsets. Lift it to $H$. In the split coordinates of the Taylor algebras each block of this lift is a scalar plus a matrix in the ideal $(\epsilon)$. A $p$-power at least $l$ kills every such nilpotent part. The result $z$ is central in $H$ and $z-1$ is invertible on every column.

Lift $z$ to $(z,v)\in\widetilde H$. For $(g,c)\in\widetilde H$ the products in opposite orders have the same linear part, so $(z-1)c-(g-1)v\in U$. For $g$ coming from the kernel of $\rho_{\psi_\lambda}$ the second term projects to zero on the $\lambda$-summand. Lemma~\ref{kum} and Taylor density give surjectivity of the projection of $U$ onto this summand.

Suppose $U$ is proper. Choose a nonzero polynomial $P$ of least degree vanishing on it. For $u\in U$ the polynomial $P(X+u)-P(X)$ has smaller degree and vanishes on $U$, hence is zero. Every coefficient of a positive degree monomial in $X$ in $P(X+Y)-P(X)-P(Y)$ now vanishes on $U$ as a polynomial in $Y$ of smaller degree. The constant term is zero too. Thus $P$ is additive. Such polynomials are sums of single-coordinate $p$-powers with scalar coefficients, by restricting to coordinate axes and using the binomial theorem.

The space of additive polynomials of degree at most $\deg P$ vanishing on $U$ is stable under $H$ by conjugation. Choose a nonzero simple submodule. Its projections onto the additive polynomials of at least two classes must be nonzero, since $U$ projects onto each class. Both projections are then injective. But the space in each class is a sum of Frobenius twists of dual column spaces. Filtering by powers of $\epsilon$, dualizing and twisting shows that a common simple constituent contradicts Lemma~\ref{twistsep}. Thus $U=V$.
\end{proof}

\subsection{From towers to algebraic independence}
For each module choose an $A$-basis $\omega_1,\ldots,\omega_n$ of its period lattice. Let $U_\psi(t)$ be the matrix with columns $G_{\psi,\omega_j}(t)$. Its coefficients are algebraic since the division points are torsion. Its constant matrix is invertible. Indeed the numbers $e_\psi(\omega_j/\theta)$ are a basis of $\ker\psi_T$ over $\Fq$, and the matrix of their powers $q,\ldots,q^n$ is invertible by the Moore determinant criterion. Directly, a row dependence after taking $q$-th roots would give a nonzero additive polynomial of degree at most $q^{n-1}$ vanishing at $q^n$ distinct points.

For arguments $u_{\lambda i}$ in either setting suppose that for each $\lambda$ the endpoints $\alpha_{\lambda i}=e_{\psi_\lambda}(u_{\lambda i})$ are independent over $R_{\psi_\lambda}$. This is equivalent to independence of the arguments over $E_\lambda$ modulo $P_{\psi_\lambda}$ in setting (N), and to linear independence in setting (F). Indeed a row of endomorphisms acts on inputs by its differentials. Conversely clear denominators and multiply a rational period by a nonzero element of $A$ to get an actual period.

\begin{proposition}\label{columns}
The entries of all $\GG_{\psi_\lambda,l}(u_{\lambda i})$ are algebraically independent over $L(t)$ with all entries of the length $l$ Taylor expansions of the matrices $U_{\psi_\lambda}$ adjoined. For one module the length $l$ Taylor columns of any $E$-independent list of actual periods are algebraically independent over $L(t)$ in setting (N).
\end{proposition}
\begin{proof}
Use a common algebraic closure of $L$ containing all division points. In setting (F) the torsion coefficients are interpreted through the fixed copy of $\bar k$. The towers $x_{ib}=e_\psi(u_i/\theta^b)$ are compatible, also for translated or formal arguments. Their coefficients are algebraic and separable over the finitely generated field $K$ generated by the endpoints and the finitely many module and endomorphism coefficients. On each block, with $J=J_{l-1}$, the coefficientwise action satisfies
\[
 \gamma J(U_\psi)=J(U_\psi)J(\rho_\psi(\gamma)),\qquad
 \gamma J(G_{\psi,u_i})=J(G_{\psi,u_i})+J(U_\psi)J(c_i(\gamma)).
\]
Indeed multiplying a tower by $t$ shifts its coefficients by one place with initial zero on a torsion tower. Thus the identities before Taylor expansion follow by reading the coefficients of the division towers in the period basis. The positive twists commute with Galois and fix the entries in $O$.

We detail the descent of a proposed relation. Clear denominators and write it as a linear combination over $L$ of finitely many monomials in $t$, the period entries and the argument entries. The equations for its coefficients are the rows of a matrix over $K^{\rm sep}$, by taking coefficients of $t$. A finite set of rows spans its row space. Consequently its kernel after extension to an algebraic closure of $L$ is spanned by vectors over a finite separable extension of $K$. If some coefficient polynomial in the argument entries remains nonzero after evaluating the period entries, at least one of these spanning vectors has the same property. We can therefore take the relation over a finite extension of $K$ and apply the Galois identities there.

Embed $\Omega$ in an algebraic closure of $\bar L((t))$, where $\bar L$ is an algebraic closure of $L$, extending the natural inclusion of $K_T$. After the identities are substituted, the relation is polynomial in the entries of the Taylor matrices and cocycles. It holds on their Zariski closure, also after this field extension, by expanding the finitely many coefficients in a basis over $\Omega$. Proposition~\ref{translate} allows arbitrary translations with unchanged linear part. Since $J(U_\psi)$ is invertible, these translations fill all argument columns. This contradicts the nonzero coefficient polynomial.

For the period assertion express the chosen periods in the lattice basis as columns of a matrix $C(t)$ over $A$ with $T$ replaced by $t$. Their generating columns are $U_\psi C(t)$, since the endpoint terms in the shift identity vanish. In $V_\psi$ these columns of $C$ are part of an $E_T$-basis by extension of scalars. Hence evaluation of $\End_{E_T}(V_\psi)$ on them is onto the product of the column spaces. A linear right inverse stays a right inverse after Taylor expansion. The open image and Taylor density thus imply that the images of $J(\rho_\psi)J(C)$ are Zariski dense in the whole product. Multiplication by $J(U_\psi)$ preserves this property, and the same coefficient descent rules out any relation.
\end{proof}

\section{Proof of the Main Theorem for modules over \texorpdfstring{$\Fq[T]$}{Fq[T]}}\label{sec:joint}

In this section all modules are over $\Fq[T]$, and we compute the functional transcendence degree on the right of \eqref{master}. Together with Theorem~\ref{thm:transfer}, this proves case (a) of Theorem~\ref{thm:main}. The formula distinguishes the linear combinations of the arguments that are periods from those that give nontrivial division towers. This distinction matters for several modules, since their period fields can overlap.

Let $\phi_1,\ldots,\phi_n$, $l_1,\ldots,l_n$ and $\xi_1,\ldots,\xi_n$ be as in Theorem~\ref{thm:main}, with all modules over $\Fq[T]$. We use the normalization of Section~\ref{sec:norm} and the notation $m_i$, $\psi_\lambda$, $\beta_i$, $u_i$, $b_i$, $E_\lambda$, $n_\lambda$, $W_{\lambda j}$, $P_\lambda$, $C_{\lambda j}$, $d_{\lambda j}$ and $g$ of Section~\ref{ssec:intro-main}. The representatives $\psi_\lambda$ are pairwise nonisogenous modules with separable endomorphism fields, as in Section~\ref{sec:galois}. A linear combination of the $u_i$ is counted at order $j-1$ only if it can be formed from arguments available at that order. In setting (N) we write $\mathcal P$ for the field over $\bar k$ generated by the observations $\Y_{\psi_\lambda,j}(c)$ with $c\in C_{\lambda j}$, so that $g=\trdeg_{\bar k}\mathcal P$. By Lemma~\ref{isog}, a basis of each $C_{\lambda j}$ suffices to generate $\mathcal P$ up to algebraic extension.
\begin{theoremsec}[Joint dimension formula]\label{joint}
With these definitions,
\begin{align}
 \trdeg_{L(t)}L(t)(\GG_{\phi_i,l_i}(\xi_i):i)
   &= g+\sum_\lambda n_\lambda\sum_{j\ge1}d_{\lambda j},\label{exactfunc}\\
 \trdeg_B B(\Y_{\phi_i,l_i}(\xi_i):i)
   &\ge h+g+\sum_\lambda n_\lambda\sum_{j\ge1}d_{\lambda j}.\label{jointineq}
\end{align}
In particular the sum in \eqref{exactfunc} including $g$ is independent of the choices made in normalization.
\end{theoremsec}

\begin{proof}
We first show that for a finite collection of actual periods, with arbitrary lengths, the field of the evaluated observations over $\bar k$ has the same transcendence degree as their functional columns over $\Cinf(t)$. The lower bound is Theorem~\ref{thm:transfer} for constants. For the upper bound collect the functional entries in a list $H(t)$. They have coefficients in $\bar k$ by torsion. For a finite list of monomials in $t,H(t)$ the rank of the coefficient matrix is unchanged by extending $\bar k$ to $\Cinf$, by finite minors. Thus the functional degree is the same over $\bar k(t)$ as over $\Cinf(t)$. Write it as $d$. The kernel of evaluation $\bar k[t,Z]\to\bar k[[t]]$, $Z\mapsto H(t)$, is prime and its quotient has dimension $d+1$. The nonzero element $t-\theta$ cuts out a fibre of dimension at most $d$. The point $H(\theta)$ is in this fibre since all entries converge there. For periods the endpoints are zero and \eqref{tel} recovers the inputs from the evaluations. This proves the upper bound. The same coefficient matrix argument shows that further extension to $L(t)$ leaves the degree unchanged.

By Lemmas~\ref{isog} and~\ref{reshape} we can calculate the functional field using just the $u_i$ with lengths $b_i$ on the representatives. Start from the highest level of each decreasing filtration and work down. Extend a basis of $C_{\lambda,j+1}$ to one of $C_{\lambda j}$. Extend the basis of the image of $W_{\lambda,j+1}$ in the quotient by $P_\lambda$ to one of the image of $W_{\lambda j}$ and lift the additional vectors to $W_{\lambda j}$. Keep the earlier lifts unchanged. Give each new vector length $j$. Together these vectors of length at least $j$ are a basis of $W_{\lambda j}$. Multiply each rational period so chosen by a nonzero element of $A$ to make it an actual period. The basis property is unchanged. At each level both lists are linear combinations of each other using data at least that long. Lemma~\ref{isog} thus gives the same functional field and algebraically equivalent evaluated fields. This change of generators is only used to compute degrees. It need not preserve topological generation of $S$.

The period part has functional degree $g$ by the preceding argument. The remaining lifts over each class are independent modulo rational periods, or simply independent in setting (F). Proposition~\ref{columns} at the maximum length, followed by restriction to the required entries, gives independence over all the period columns. A vector of length $b$ contributes $n_\lambda b$ entries. Counting the vectors at each level gives \eqref{exactfunc}. Theorem~\ref{thm:transfer} applied to the original arguments proves \eqref{jointineq}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(a)}]
The definitions above are those of Section~\ref{ssec:intro-main}, and \eqref{jointineq} is the inequality \eqref{eq:main} with the value of $\Delta$ given in case (a).
\end{proof}

\section{Proof of the Main Theorem for Carlitz exponentials of several ranks}\label{sec:scalar}
In this section we prove case (b) of Theorem~\ref{thm:main}. Let $\mathcal R$ be a nonempty finite set of positive integers, and for $r\in\mathcal R$ let $q_r=q^r$ and $k_r=\mathbb F_{q_r}(\theta)$. The module $C^{(r)}$ of Section~\ref{ssec:intro-drinfeld} is the module $\phi_T(Z)=\theta Z+Z^{q_r}$ over $\FF_{q_r}[T]$ with exponential $e_r$. It has rank one over this ring, and rank $r$ after restriction to $\Fq[T]$. Its observation of length $l$ at $u$ is $\Y_{C^{(r)},l}(u)=(u,e_r(u),\gamma_{C^{(r)},1,a}(u):0\le a<l)$. We have to show that for finite lists of arguments $\xi_{r,i}$, indexed by $r\in\mathcal R$ and $1\le i\le n_r$, with positive lengths $l_{r,i}$, in either setting,
\begin{equation}\label{mixed}
 \trdeg_B B\bigl(\Y_{C^{(r)},l_{r,i}}(\xi_{r,i}):r,i\bigr)
 \ \ge\ h+\sum_{r\in\mathcal R}\sum_{j\ge1}
 \dim_{k_r}\Span_{k_r}\{\xi_{r,i}:l_{r,i}\ge j\}.
\end{equation}
By the second assertion of Theorem~\ref{thm:transfer}, it suffices to bound functional transcendence degrees at numerical points.

We first prove the required independence without using a theorem on Galois representations. There are two issues. Distinct ranks must be separated even when one divides another. Also ordinary logarithmic differentiation misses the Taylor coefficients in orders divisible by $p$. We deal with the first issue by looking at divisors along Frobenius orbits and with the second by taking powers in a group of truncated series.

For a complete algebraically closed extension $M$ of $\kinf$ let $f_{r,u}$ denote $f_{\phi,u}$ for the indicated rank one module and $u\in M$, and let $g_{r,u}=(t-\theta)f_{r,u}$. By \eqref{tel} we have
\[
 \sigma_{q_r} f_{r,u}=g_{r,u}+e_r(u),\qquad f_{r,\theta u}=tf_{r,u}+e_r(u).
\]
In particular $f_{r,c(\theta)u}-c(t)f_{r,u}\in M[t]$ for $c\in\mathbb F_{q_r}[t]$. We may identify $\Cinf$ with a subfield of $M$ by extending the isometric embedding of $\kinf$ to its algebraic closure and completing. Nonzero periods exist by Carlitz uniformization \cite[Chapter 3]{goss1996}. For example if $\lambda_r^{q_r-1}=-\theta$, then on $|Z|\le|\lambda_r|$ the series $e_r(Z)-Z$ is strictly contracting. Indeed the denominator of $Z^{q_r^j}$ has norm $q^{j q_r^j}$ by \eqref{crec}, and $(q_r^j-1)/(q_r-1)<j q_r^j$ for $j>0$. Solving $e_r(w)=\lambda_r$ on this disc gives a nonzero period $\theta w$.

From now on, $s$ is the least common multiple of the elements of $\mathcal R$, $Q=q^s$ and $\FF=\mathbb F_Q$. For $r\in\mathcal R$ let $m_r=s/r$. Let $M$ be a complete algebraically closed valued field containing $\kinf$. We write $\sigma=\sigma_Q$ for the coefficient Frobenius, $\mathsf B=M(t)$, and $\mathsf K=\FF(t)$. All the rings $M((t))$, $M\langle t\rangle$, $\Frac(M\langle t\rangle)$ and $\mathsf B$ are stable under $\sigma$ and $\sigma^{-1}$, and we regard $\Frac(M\langle t\rangle)$ as a subfield of $M((t))$.

\subsection{Fixed fields}

\begin{lemma}\label{lem:rational}
Let $\lambda\in\FF((t))$ and $0\ne h\in M\langle t\rangle$. If $\lambda h\in M\langle t\rangle$, then $\lambda\in\FF(t)$.
\end{lemma}

\begin{proof}
Replacing $\lambda$ by $t^m\lambda$ we may assume $\lambda\in\FF[[t]]$, and since $M$ is algebraically closed we may scale $h$ to Gauss norm one. Let $\kappa$ be the residue field of $M$, which contains $\FF$. Reduction of coefficients is a ring homomorphism from power series with coefficients of absolute value at most one to $\kappa[[t]]$, and it maps elements of $M\langle t\rangle$ of Gauss norm at most one to polynomials. Hence $\lambda\bar h=\overline{\lambda h}$ is a polynomial while $\bar h\ne0$, so there are $d,d'$ and a nonzero $b\in\kappa[t]$ of degree at most $d$ such that $b\lambda$ is a polynomial of degree at most $d'$. This is a system of linear equations for the coefficients of $b$, one for each coefficient of $t^m$ with $m>d'$, and its coefficients lie in $\FF$. Since the rank of a matrix with entries in $\FF$ does not change when the field is enlarged, the system has a nonzero solution $b\in\FF[t]$. Then $b\lambda\in\FF[t]$.
\end{proof}

\begin{lemma}\label{lem:fixed}
The elements of $M((t))$ fixed by $\sigma$ form the field $\FF((t))$, and the elements of $\Frac(M\langle t\rangle)$ fixed by $\sigma$ form $\mathsf K$. In particular $\mathsf B^\sigma=\mathsf K$.
\end{lemma}

\begin{proof}
A Laurent series is fixed if and only if its coefficients satisfy $c^Q=c$, that is, lie in $\FF$. If $f=a/b$ with $a,b\in M\langle t\rangle$ is fixed, then $f\in\FF((t))$ and $fb=a$, so $f\in\mathsf K$ by Lemma~\ref{lem:rational}.
\end{proof}

\subsection{The difference equations}
For $r\in\mathcal R$ and $u\in M$ we define
\[
a_r(t)=\prod_{j=0}^{m_r-1}\bigl(t-\theta^{q_r^j}\bigr),\qquad
b_{r,u}(t)=\sum_{j=0}^{m_r-1}e_r(u)^{q_r^j}\prod_{l=j+1}^{m_r-1}\bigl(t-\theta^{q_r^l}\bigr).
\]
Iterating the scalar equation $m_r$ times gives
\begin{equation}\label{eq:sigmaf}
\sigma f_{r,u}=a_rf_{r,u}+b_{r,u}.
\end{equation}
For each $r\in\mathcal R$ choose a nonzero $\pi_r\in M$ with $e_r(\pi_r)=0$, and let $\omega_r=f_{r,\pi_r}$. Then $\omega_r\ne0$, because its coefficients $e_r(\pi_r/\theta^{i+1})$ are nonzero for large $i$, and $\sigma\omega_r=a_r\omega_r$.

\begin{lemma}\label{lem:weights}
Let $d_r\in\mathbb Z$ for $r\in\mathcal R$ and $h\in\mathsf B^\times$. If $\prod_ra_r^{d_r}=\sigma(h)/h$, then $d_r=0$ for all $r$.
\end{lemma}

\begin{proof}
For $0\le j<s$ let $O_j$ be the set of elements $\theta^{q^{j+s\ell}}$ with $\ell\in\mathbb Z$, where negative exponents denote the unique roots in $M$. These sets are pairwise disjoint because $\theta$ is transcendental over $\FF$. If $h$ has order $o$ at a point $\alpha$, then $\sigma(h)$ has order $o$ at $\alpha^Q$, and $\alpha\mapsto\alpha^Q$ permutes each $O_j$. Hence the sum over $\alpha\in O_j$ of the orders of $\sigma(h)/h$ vanishes. The zeros of $a_r$ are the points $\theta^{q^i}$ with $i\in\{0,r,\ldots,s-r\}$, so $a_r$ has exactly one zero in $O_j$ if $r$ divides $j$ and none otherwise. Taking orders on $O_j$ we obtain $\sum_{r\mid j}d_r=0$ for every $0\le j<s$, where every $r$ divides $0$. If some $d_r$ were nonzero, let $r_0$ be the least such rank. If $r_0<s$, the relation for $j=r_0$ gives $d_{r_0}=0$, since all other divisors of $r_0$ in $\mathcal R$ are smaller. If $r_0=s$, the relation for $j=0$ gives the same contradiction.
\end{proof}

\begin{lemma}\label{lem:norat}
Let $w\in M$. If $f_{r,w}\in\mathsf B$, then $w=0$.
\end{lemma}

\begin{proof}
Write $f_{r,w}=P/R$ with $P,R\in M[t]$ coprime and $R$ monic. The scalar difference equation gives $\sigma_{q_r}(P)R=\sigma_{q_r}(R)\bigl((t-\theta)P+e_r(w)R\bigr)$. Since $\sigma_{q_r}(P)$ and $\sigma_{q_r}(R)$ are coprime, $\sigma_{q_r}(R)$ divides $R$, and both are monic of the same degree, so $R\in\mathbb F_{q_r}[t]$. Suppose $w\ne0$ and let $x_i=e_r(w/\theta^{i+1})$, so that $\abs{x_i}=\abs wq^{-i-1}$ for large $i$ by local isometry. Write $R=\sum_{j=0}^dc_jt^j$ with $c_d=1$ and $c_j\in\mathbb F_{q_r}$. For large $N$ the coefficient of $t^N$ in $Rf_{r,w}$ is $\sum_jc_jx_{N-j}$, whose term with $j=d$ has absolute value strictly larger than all other terms. This coefficient is therefore nonzero for all large $N$, contradicting $Rf_{r,w}=P$.
\end{proof}

\begin{proposition}\label{prop:zeroth}
Suppose that for each $r\in\mathcal R$ the elements $\pi_r,u_{r,1},\ldots,u_{r,n_r}$ of $M$ are linearly independent over $k_r$. Then the functions $\omega_r$ for $r\in\mathcal R$ and $f_{r,u_{r,i}}$ for $r\in\mathcal R$ and $1\le i\le n_r$ are algebraically independent over $\mathsf B$.
\end{proposition}

\begin{proof}
Write $f_{r,i}=f_{r,u_{r,i}}$ and $b_{r,i}=b_{r,u_{r,i}}$. Suppose a nontrivial relation exists, and let $I$ be the kernel of the evaluation homomorphism from $\mathsf B[X_r,X_{r,i}]$ at $X_r=\omega_r$, $X_{r,i}=f_{r,i}$. Let $\Sigma$ be the ring endomorphism of $\mathsf B[X_r,X_{r,i}]$ which acts by $\sigma$ on coefficients and sends $X_r\mapsto a_rX_r$ and $X_{r,i}\mapsto a_rX_{r,i}+b_{r,i}$. Applying $\sigma$ to a relation shows $\Sigma(I)\subseteq I$. Choose a monomial order and $P\in I\setminus\{0\}$ with minimal leading monomial and leading coefficient one. For a monomial $X^\gamma$ the image $\Sigma(X^\gamma)$ equals $a^{w(\gamma)}X^\gamma$ plus a combination of proper divisors of $X^\gamma$, where $a^{w}=\prod_ra_r^{w_r}$ and $w_r(\gamma)$ is the total degree of $X^\gamma$ in the variables of rank $r$. Hence $\Sigma(P)-a^{w}P$, with $w$ the weight of the leading monomial, lies in $I$ and has a smaller leading monomial, so it vanishes and $\Sigma(P)=a^wP$.

Write $P=\sum_\beta X^\beta P_\beta$, where $X^\beta$ runs over monomials in the variables $X_r$ and $P_\beta\in\mathsf B[X_{r,i}]$. Let $\tau$ be the endomorphism of $\mathsf B[X_{r,i}]$ acting by $\sigma$ on coefficients and by $X_{r,i}\mapsto a_rX_{r,i}+b_{r,i}$. Then $a^\beta\tau(P_\beta)=a^wP_\beta$ for all $\beta$. If all $P_\beta$ were constants, Lemma~\ref{lem:weights} would give $\beta=w$ whenever $P_\beta\ne0$, so $P$ would be a multiple of the monomial $X^w$, which does not vanish at the point $(\omega_r)$. Hence there is a nonconstant $Q\in\mathsf B[X_{r,i}]$ with $a^{\mathbf m}\tau(Q)=a^{\mathbf w}Q$ for some $\mathbf m,\mathbf w\in\mathbb Z^{\mathcal R}$. Among all such pairs choose $Q$ of minimal total degree.

For $j\ge1$ the chain rule gives $a^{\mathbf m+j\mathbf e_r}\tau(\mathcal D^{[j]}_{X_{r,i}}Q)=a^{\mathbf w}\mathcal D^{[j]}_{X_{r,i}}Q$, where $\mathbf e_r$ is the unit vector of rank $r$. By minimality all these derivatives are constants, and by Lemma~\ref{lem:weights} a nonzero one occurs only if $\mathbf w-\mathbf m=j\mathbf e_r$, in which case it is fixed by $\sigma$ and lies in $\mathsf K$ by Lemma~\ref{lem:fixed}. Since $Q$ is nonconstant, some such derivative is nonzero, and this determines a rank $r_0$ and an order $d\ge1$ with $\mathbf w-\mathbf m=d\mathbf e_{r_0}$. Thus all positive order Hasse derivatives of $Q$ vanish except those of order $d$ in the variables of rank $r_0$, which are constants $c_i\in\mathsf K$. The Taylor formula, applied successively to each variable, gives $Q=Q(0)+\sum_ic_iX_{r_0,i}^d$ with some $c_i\ne0$. For such $i$ the derivatives $\mathcal D^{[j]}(c_iX_{r_0,i}^d)=c_i\binom djX_{r_0,i}^{d-j}$ with $0<j<d$ vanish, so $d=p^v$ for some $v\ge0$. Comparing constant terms in $a^{\mathbf m}\tau(Q)=a^{\mathbf m+d\mathbf e_{r_0}}Q$ gives
\[
\sum_ic_ib_{r_0,i}^{p^v}=\sigma(g)-a_{r_0}^{p^v}g,\qquad g=-Q(0)\in\mathsf B.
\]

We reduce to $v=0$. Since $M$ is perfect, every $x\in\mathsf B$ has a unique expansion $x=\sum_{l=0}^{p-1}t^lx_l^p$ with $x_l\in\mathsf B$, and $\sigma(x)=\sum_lt^l\sigma(x_l)^p$. If $v>0$, expanding $c_i$ and $g$ in this way and comparing components gives $\sum_ic_{i,l}b_{r_0,i}^{p^{v-1}}=\sigma(g_l)-a_{r_0}^{p^{v-1}}g_l$ for each $l$, where $c_{i,l}\in\mathsf K$ by uniqueness, and some row $(c_{i,l})_i$ is nonzero. After $v$ steps we obtain $c\in\mathsf K^{n_{r_0}}\setminus\{0\}$ and $g\in\mathsf B$ with $\sum_ic_ib_{r_0,i}=\sigma(g)-a_{r_0}g$. Then $\Psi=\sum_ic_if_{r_0,i}-g$ satisfies $\sigma\Psi=a_{r_0}\Psi$ by \eqref{eq:sigmaf}, so $\Psi/\omega_{r_0}$ is a $\sigma$-fixed element of $\Frac(M\langle t\rangle)$ and lies in $\mathsf K$. We have found a nonzero vector $(c_0,c_1,\ldots,c_{n_{r_0}})\in\mathsf K^{n_{r_0}+1}$ with $c_0\omega_{r_0}+\sum_ic_if_{r_0,i}\in\mathsf B$.

Among all nonzero vectors with this property choose one with minimal support and with a coefficient equal to one. Applying $\sigma_{q_{r_0}}$, which acts on $\mathsf K$ as the $q_{r_0}$-power map on $\FF$, and using the scalar difference equation, we find $(t-\theta)\bigl(\sigma_{q_{r_0}}(c_0)\omega_{r_0}+\sum_i\sigma_{q_{r_0}}(c_i)f_{r_0,i}\bigr)\in\mathsf B$. The difference of the two vectors has smaller support, so it vanishes, and all $c_i$ lie in $\mathbb F_{q_{r_0}}(t)$. Clearing denominators we may assume $c_i\in\mathbb F_{q_{r_0}}[t]$. By the polynomial multiplication identity above the function $f_{r_0,w}$ with $w=c_0(\theta)\pi_{r_0}+\sum_ic_i(\theta)u_{r_0,i}$ lies in $\mathsf B$, so $w=0$ by Lemma~\ref{lem:norat}. Since substitution $t\mapsto\theta$ is injective on $\mathbb F_{q_{r_0}}[t]$, this is a nontrivial linear relation over $k_{r_0}$, contrary to the hypothesis.
\end{proof}

\subsection{Logarithmic coordinates of the homogeneous solutions}
Let $N_r\ge0$ for $r\in\mathcal R$, and write $J_r=J_{N_r}$ for the truncated Taylor map in $t$. Then $\Omega_r=J_r(\omega_r)$ is a unit of $\Frac(M\langle t\rangle)[\epsilon]/(\epsilon^{N_r+1})$, since its constant term is $\omega_r\ne0$, and
\[
\sigma\Omega_r=a_r(t+\epsilon)\,\Omega_r .
\]
For a unit $v$ of a truncated ring $R[\epsilon]/(\epsilon^{N+1})$ let $\ell(v)=\epsilon v'/v$, where one differentiates a representative in $\epsilon$. Multiplication by $\epsilon$ makes the result independent of the representative. The map satisfies $\ell(vu)=\ell(v)+\ell(u)$, and it commutes with coefficient Frobenius. For $1\le m\le N_r$ with $p\nmid m$ define
\[
W_{r,m}=[\epsilon^m]\,\ell(\Omega_r),\qquad d_{r,m}=(-1)^{m-1}\sum_{j=0}^{m_r-1}\bigl(t-\theta^{q_r^j}\bigr)^{-m}.
\]
Since $\ell(c+\epsilon)=\sum_{m\ge1}(-1)^{m-1}c^{-m}\epsilon^m$ for a unit $c$, we obtain
\begin{equation}\label{eq:ghost}
\sigma W_{r,m}=W_{r,m}+d_{r,m}.
\end{equation}

\begin{lemma}\label{lem:ghost}
\leavevmode
\begin{enumerate}
\item There is no identity $\sum_{r,m,v}c_{r,m,v}d_{r,m}^{p^v}=\sigma(g)-g$ with $g\in\mathsf B$ and finitely many $c_{r,m,v}\in\mathsf K$, not all zero.
\item The functions $\omega_r$ and $W_{r,m}$, for $r\in\mathcal R$ and $1\le m\le N_r$ with $p\nmid m$, are algebraically independent over $\mathsf B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $0\le j<s$ let $\alpha_\ell=\theta^{q^{j+s\ell}}$ be the points of the orbit $O_j$ of Lemma~\ref{lem:weights}. For $f\in\mathsf B$ and $L\ge1$ let $c_{-L}(f,\alpha)$ be the coefficient of $(t-\alpha)^{-L}$ in the Laurent expansion of $f$ at $\alpha$, and define
\[
S_{j,L}(f)=\sum_{\ell\in\mathbb Z}\sigma^{-\ell}\bigl(c_{-L}(f,\alpha_\ell)\bigr),
\]
a finite sum. Since $\sigma$ maps the expansion of $g$ at $\alpha_{\ell-1}$ to the expansion of $\sigma(g)$ at $\alpha_\ell$, we have $c_{-L}(\sigma g,\alpha_\ell)=\sigma(c_{-L}(g,\alpha_{\ell-1}))$ and therefore $S_{j,L}(\sigma g)=S_{j,L}(g)$. Suppose an identity as in (a) holds. Let $L$ be the largest value of $mp^v$ for which some $c_{r,m,v}$ is nonzero. Its factorization $L=mp^v$ with $p\nmid m$ is unique. Among the ranks with $c_{r,m,v}\ne0$ for this pair choose the least, $r_0$, and let $j=r_0$ if $r_0<s$ and $j=0$ otherwise. The function $d_{r,m'}^{p^{v'}}=\pm\sum_{l}(t-\theta^{q_r^l})^{-m'p^{v'}}$ has poles only at the points $\theta^{q^i}$ with $i\in\{0,r,\ldots,s-r\}$, and among the points of $O_j$ only at $\alpha_0$, and only if $r$ divides $j$. The coefficients $c_{r,m,v}$ are regular and nonzero at the points of $O_j$, since these are transcendental over $\FF$. By maximality of $L$, the only term contributing to $S_{j,L}$ of the left side is the term with $(r,m,v)=(r_0,m,v)$, because a rank $r$ dividing $j$ with $c_{r,m,v}\ne0$ satisfies $r\ge r_0$ and hence $r=r_0$. Its contribution is $\pm c_{r_0,m,v}(\alpha_0)\ne0$, whereas $S_{j,L}(\sigma g-g)=0$. This contradiction proves (a).

(b) First we show that the $W_{r,m}$ alone are algebraically independent. Let $I$ be the ideal of relations in $\mathsf B[X_{r,m}]$ and let $\tau$ act by $\sigma$ on coefficients and by $X_{r,m}\mapsto X_{r,m}+d_{r,m}$. Then $\tau(I)\subseteq I$, and as in the proof of Proposition~\ref{prop:zeroth} an element of $I$ with minimal leading monomial and leading coefficient one is fixed by $\tau$. So if $I\ne0$, there is a nonconstant polynomial fixed by $\tau$. Choose a nonconstant $Q$ with $\tau(Q)=Q$ of minimal total degree. Every positive order Hasse derivative of $Q$ is again fixed by $\tau$ and of smaller degree, hence a constant in $\mathsf K$. As before, $Q=Q(0)+\sum_{r,m,v}c_{r,m,v}X_{r,m}^{p^v}$ with $c_{r,m,v}\in\mathsf K$ not all zero, and comparing constant terms in $\tau(Q)=Q$ gives $\sum c_{r,m,v}d_{r,m}^{p^v}=\sigma(g)-g$ with $g=-Q(0)$, contradicting (a).

Now let $P\ne0$ be a relation among the $\omega_r$ and the $W_{r,m}$, chosen with minimal leading monomial for a lexicographic order in which the variables $X_r$ for $\omega_r$ come first, and normalized. The endomorphism $\Sigma$ acting by $\sigma$ on coefficients, by $X_r\mapsto a_rX_r$ and by $X_{r,m}\mapsto X_{r,m}+d_{r,m}$ preserves the ideal of relations, and as before $\Sigma(P)=a^{w}P$, where $w$ is the weight of the leading monomial in the variables $X_r$. Write $P=\sum_\beta X^\beta P_\beta$ with $P_\beta\in\mathsf B[X_{r,m}]$. Then $a^\beta\tau(P_\beta)=a^wP_\beta$, and comparing leading coefficients in the variables $X_{r,m}$ gives $\sigma(c)/c=a^{w-\beta}$ for a nonzero $c\in\mathsf B$, so $\beta=w$ by Lemma~\ref{lem:weights}. Thus $P=X^wP_w$, and $P_w(W)=0$ because the $\omega_r$ are nonzero. This contradicts the first part.
\end{proof}

\subsection{Difference torsors}

\begin{lemma}[compare {\cite[Section~4]{papanikolas2008}}]\label{lem:torsor}
Let $(\mathsf B,\sigma)$ be a field with an automorphism, with fixed field $\mathsf K$. Let $H$ be an affine algebraic group over $\mathsf K$, let $E\supseteq\mathsf B$ be a field on which $\sigma$ extends to an automorphism with $E^\sigma=\mathsf K$, and let $\Psi\in H(E)$ and $\mathcal M\in H(\mathsf B)$ satisfy $\sigma(\Psi)=\mathcal M\Psi$. Suppose $E=\mathsf B(\Psi)$ is generated by the coordinates of $\Psi$. Let $X\subseteq H_{\mathsf B}$ be the locus of $\Psi$ over $\mathsf B$ and let $\Lambda$ be an algebraic closure of $E$. Then there is a closed subgroup $G\subseteq H_\Lambda$ with
\[
X(\Lambda)=\Psi\,G(\Lambda),\qquad\dim G=\trdeg_{\mathsf B}E.
\]
If $\varphi\colon H\to H'$ is a homomorphism to a connected affine algebraic group over $\mathsf K$ such that the locus of $\varphi(\Psi)$ over $\mathsf B$ is all of $H'_{\mathsf B}$, then $\varphi(G(\Lambda))=H'(\Lambda)$.
\end{lemma}

\begin{proof}
Let $\fP\subset\mathsf B[H]$ be the ideal of polynomial functions vanishing at $\Psi$, so that $\mathsf B[X]=\mathsf B[H]/\fP$ embeds into $E$. For $f\in\fP$ we have $0=\sigma(f(\Psi))=(\sigma f)(\mathcal M\Psi)$, so the translate of $\sigma f$ by $\mathcal M$ lies in $\fP$. Let $J\subseteq E[H]$ be the ideal of the translate $\Psi^{-1}X_E$, that is, the set of $f$ with $f(\Psi^{-1}\,\cdot\,)\in\fP E[H]$. The previous observation and $\sigma(\Psi)^{-1}\mathcal M=\Psi^{-1}$ show that $J$ is stable under $\sigma$ acting on coefficients. Choose a $\mathsf K$-basis of $\mathsf K[H]$ and an increasing exhaustion by finite-dimensional subspaces $V_n$. Each $J\cap(E\otimes_{\mathsf K}V_n)$ is a $\sigma$-stable $E$-subspace. Its basis in reduced row echelon form with respect to the chosen basis is mapped by $\sigma$ to a basis of the same subspace in reduced row echelon form, so its entries are fixed by $\sigma$ and lie in $\mathsf K$. Hence $J$ is generated by $\mathfrak G=J\cap\mathsf K[H]$. Let $G\subseteq H_\Lambda$ be the reduced zero set of $\mathfrak G$. Then $X(\Lambda)=\Psi G(\Lambda)$.

Let $P\in\mathfrak G$. The function $F(y_1,y_2)=P(y_1^{-1}y_2)$ on $H\times H$ has an image in $\mathsf B[X]\otimes_{\mathsf B}\mathsf B[X]$. The homomorphism $\mathsf B[X]\otimes_{\mathsf B}\mathsf B[X]\to E\otimes_{\mathsf B}\mathsf B[X]$ given by evaluation at $\Psi$ in the first factor is injective, because $\mathsf B[X]\to E$ is injective and $\mathsf B$ is a field. The image of $F$ is the class of $P(\Psi^{-1}y_2)$, which vanishes because $P\in J$. Hence $P(x_1^{-1}x_2)=0$ for all $x_1,x_2\in X(\Lambda)$. Writing $x_i=\Psi g_i$ with $g_i\in G(\Lambda)$ shows that $g_1^{-1}g_2\in G(\Lambda)$. Since $\Psi\in X$, the identity lies in $G$, and $G$ is a subgroup. The translation by $\Psi$ is an isomorphism $G\to X_\Lambda$ on reduced spaces, and $\dim X=\trdeg_{\mathsf B}E$ because $E$ is the function field of $X$, which gives the dimension formula.

For the last assertion, the scheme-theoretic image of $X$ in $H'_{\mathsf B}$ is defined by the kernel of $\mathsf B[H']\to\mathsf B[X]$, which is zero by hypothesis, and taking kernels commutes with the flat extension $\mathsf B\to\Lambda$. Since $\Lambda[H']$ is a domain, $\varphi(X(\Lambda))=\varphi(\Psi)\varphi(G(\Lambda))$ is Zariski dense in $H'(\Lambda)$. The image of an algebraic group homomorphism is closed, so $\varphi(G(\Lambda))=H'(\Lambda)$.
\end{proof}

\subsection{Independence of the prolonged generating functions}

\begin{proposition}\label{thm:functional}
For $r\in\mathcal R$ let $u_{r,1},\ldots,u_{r,n_r}\in M$ be linearly independent over $k_r$. Then the functions
\[
\Dt ag_{r,u_{r,i}},
\]
where $r\in\mathcal R$, $1\le i\le n_r$ and $0\le a\le N_r$, are algebraically independent over $M(t)$.
\end{proposition}

\begin{proof}
We first assume that for each $r$ the elements $\pi_r,u_{r,1},\ldots,u_{r,n_r}$ are linearly independent over $k_r$. Let $T_r=\mathsf K[\epsilon]/(\epsilon^{N_r+1})$ and let $H_r$ be the affine algebraic group over $\mathsf K$ whose points in a $\mathsf K$-algebra $R$ are pairs $(\alpha,\beta)$ with $\alpha\in(T_r\otimes R)^\times$ and $\beta\in(T_r\otimes R)^{n_r}$, multiplied by $(\alpha,\beta)(\alpha',\beta')=(\alpha\alpha',\beta+\alpha\beta')$. Let $H=\prod_rH_r$, so that $\dim H=\sum_r(N_r+1)(1+n_r)$. Write $F_{r,i}=J_r(f_{r,u_{r,i}})$ and let $\Psi\in H(\Frac(M\langle t\rangle))$ have coordinates $(\Omega_r,(F_{r,i})_i)_r$. By \eqref{eq:sigmaf} we have $\sigma\Psi=\mathcal M\Psi$ with $\mathcal M=(a_r(t+\epsilon),(b_{r,u_{r,i}}(t+\epsilon))_i)_r\in H(\mathsf B)$. Let $E=\mathsf B(\Psi)$. It is stable under $\sigma$ and $\sigma^{-1}$, since $\sigma^{-1}\Psi=\sigma^{-1}(\mathcal M)^{-1}\Psi$, and $E^\sigma=\mathsf K$ by Lemma~\ref{lem:fixed}. Let $G\subseteq H_\Lambda$ be the subgroup given by Lemma~\ref{lem:torsor}. We show that $G(\Lambda)=H(\Lambda)$.

The projection taking constant terms in $\epsilon$ is a homomorphism from $H$ onto $\prod_r(\mathbb G_m\ltimes\mathbb G_a^{n_r})$, and the image of $\Psi$ has Zariski dense locus over $\mathsf B$ by Proposition~\ref{prop:zeroth}. Hence the projection of $G(\Lambda)$ onto this group is surjective.

Next consider the homomorphism
\[
\lambda\colon\prod_rT_r^\times\longrightarrow\prod_r\Bigl(\mathbb G_m\times\prod_{1\le m\le N_r,\ p\nmid m}\mathbb G_a\Bigr),\qquad(v_r)_r\mapsto\bigl(v_{r,0},([\epsilon^m]\ell(v_r))_m\bigr)_r,
\]
where $v_{r,0}$ is the constant term. Composed with the projection $(\alpha,\beta)\mapsto\alpha$ it maps $\Psi$ to $(\omega_r,(W_{r,m})_m)_r$, which has Zariski dense locus over $\mathsf B$ by Lemma~\ref{lem:ghost}(b). By Lemma~\ref{lem:torsor}, the image $\mathcal P$ of $G(\Lambda)$ in $\mathcal U=\prod_r(T_r\otimes\Lambda)^\times$ satisfies $\lambda(\mathcal P)=\lambda(\mathcal U)$. We determine the kernel of $\lambda$ on $\mathcal U$. A unit with constant term one has a unique factorization $v=\prod_{d=1}^{N}(1-c_d\epsilon^d)$ with $c_d\in\Lambda$, obtained by solving successively for $c_d$, and
\[
[\epsilon^m]\,\ell(v)=-\sum_{d\mid m}d\,c_d^{m/d}.
\]
If these coefficients vanish for all $m\le N$ prime to $p$, induction on $m$ gives $c_m=0$ for all such $m$, so $v=\prod_{d}(1-c_{pd}\epsilon^{pd})$ is the $p$-th power of $\prod_d(1-c_{pd}^{1/p}\epsilon^d)$, because $\Lambda$ is perfect. Conversely $\ell(v^p)=0$. Hence the kernel of $\lambda$ on $\mathcal U$ is the group $\mathcal U_1^p$ of $p$-th powers of units with constant terms one. Given $v\in\mathcal U$, write $v=hv_1^p$ with $h\in\mathcal P$ and $v_1\in\mathcal U_1$, then $v_1=h_1v_2^p$ in the same way, and so on. After $a$ steps $v\in\mathcal P\,\mathcal U_1^{p^a}$, and $\mathcal U_1^{p^a}=1$ as soon as $p^a>\max_rN_r$. Hence $\mathcal P=\mathcal U$.

Let $\mathcal L\subseteq G(\Lambda)$ be the kernel of the projection to $\mathcal U$. It consists of elements $(1,\beta)$ with $\beta$ in $\mathcal V=\prod_r(T_r\otimes\Lambda)^{n_r}$, and we identify it with an additive subgroup of $\mathcal V$. Conjugation gives $(\alpha,\beta')(1,\beta)(\alpha,\beta')^{-1}=(1,\alpha\beta)$, so $\mathcal L$ is stable under multiplication by every element of $\mathcal U$. Every element of the ring $\mathcal T=\prod_r(T_r\otimes\Lambda)$ is a sum of two units (subtract a nonzero scalar different from all its constant entries), so $\mathcal L$ is a $\mathcal T$-submodule of $\mathcal V$. Choose $c\in\Lambda\setminus\{0,1\}$. By the surjectivity of the zeroth projection there are $g_1,g_2\in G(\Lambda)$ whose constant terms are the scalar $c$ in every block with zero translation part, and the identity with an arbitrary translation part $b\in\prod_r\Lambda^{n_r}$, respectively. The commutator $g_1g_2g_1^{-1}g_2^{-1}$ lies in $\mathcal L$ and has constant term $(c-1)b$. Hence the reduction of $\mathcal L$ modulo the radical of $\mathcal T$ is all of $\prod_r\Lambda^{n_r}$, and Nakayama's lemma for the finitely generated $\mathcal T$-module $\mathcal V$ (the radical of $\mathcal T$ is nilpotent) gives $\mathcal L=\mathcal V$. Together with $\mathcal P=\mathcal U$ this shows $G(\Lambda)=H(\Lambda)$. By Lemma~\ref{lem:torsor}, $\trdeg_{\mathsf B}E=\dim H$, which is the number of coordinates of $\Psi$. Hence these coordinates are algebraically independent over $\mathsf B$.

In general, let $U_r$ be the $k_r$-span of $u_{r,1},\ldots,u_{r,n_r}$, and let $\mathcal R_1$ and $\mathcal R_2$ be the sets of ranks with $\pi_r\notin U_r$ and with $\pi_r\in U_r$, respectively. For $r\in\mathcal R_1$ the family $\pi_r,u_{r,1},\ldots,u_{r,n_r}$ is linearly independent over $k_r$. For $r\in\mathcal R_2$ choose a basis $w_{r,1}=\pi_r,w_{r,2},\ldots,w_{r,n_r}$ of $U_r$, so that the family $\pi_r,w_{r,2},\ldots,w_{r,n_r}$ is linearly independent over $k_r$. By the first part, applied to these families, the coordinates of the truncated series $J_r(f_{r,u_{r,i}})$ for $r\in\mathcal R_1$ and of the truncated series $J_r(f_{r,w_{r,i}})$ for $r\in\mathcal R_2$, $1\le i\le n_r$, together form an algebraically independent set $\mathcal S$ over $\mathsf B$ with $\sum_r(N_r+1)n_r$ elements. Now let $r\in\mathcal R_2$ and let $u\in U_r$. Writing $u$ in the basis $(w_{r,j})$ and clearing denominators, there are $b,a_j\in\mathbb F_{q_r}[\theta]$ with $b\ne0$ and $b(\theta)u=\sum_ja_j(\theta)w_{r,j}$. By the polynomial multiplication identity above, $b(t)f_{r,u}-\sum_ja_j(t)f_{r,w_{r,j}}\in M[t]$, and applying $J_r$ gives
\[
b(t+\epsilon)J_r(f_{r,u})\equiv\sum_ja_j(t+\epsilon)J_r(f_{r,w_{r,j}})\pmod{M[t][\epsilon]} .
\]
Since $b(t+\epsilon)$ is a unit of $\mathsf B[\epsilon]/(\epsilon^{N_r+1})$, the coordinates of $J_r(f_{r,u})$ lie in the field generated over $\mathsf B$ by those of the $J_r(f_{r,w_{r,j}})$. Exchanging the roles of the two bases of $U_r$ gives the converse. Hence the field generated over $\mathsf B$ by the coordinates of all $J_r(f_{r,u_{r,i}})$ equals $\mathsf B(\mathcal S)$, which has transcendence degree $\sum_r(N_r+1)n_r$. Since this is also the number of these coordinates, they are algebraically independent. Finally $J_r(g_{r,u})=(t+\epsilon-\theta)J_r(f_{r,u})$, and multiplication by the unit $t+\epsilon-\theta$ is an invertible triangular transformation of the coordinates over $\mathsf B$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(b)}]
Order each list by decreasing length and retain an argument precisely when it enlarges the span over $k_r$ of the preceding ones. At each threshold $j$ the retained arguments of length at least $j$ are a basis for the corresponding span. Consequently the double sum in the statement is the sum of the retained lengths.

Apply Theorem~\ref{thm:transfer} in its specialization form, retaining the whole input list so that the family still generates $S$. Use as nonvanishing conditions all nonzero $k_r$-linear combinations of the retained arguments in each block. Their coefficients lie in $\FF(\theta)$. At every resulting numerical point Proposition~\ref{thm:functional}, applied first at the maximum length in each nonempty block and then to a sublist of its coordinates, gives independence of all the retained Taylor coefficients of $g$. They have the same functional degree as the Taylor coefficients of $\sigma_{q_r} f$, since they differ only by a constant in order zero. The left side of \eqref{mixed} contains the observations at all arguments, so this proves \eqref{mixed}, which is \eqref{eq:main} with the value of $\Delta$ given in case (b).
\end{proof}

\section{Proofs of the consequences}\label{sec:consequences}

In this section we deduce the consequences stated in Section~\ref{ssec:intro-consequences} from Theorem~\ref{thm:main}. We begin with the Carlitz exponentials, where only case (b) is needed.

\subsection{Carlitz exponentials of several ranks}
\begin{proof}[Proof of Corollary~\ref{cor:carlitz}]
The coefficients of $C^{(r)}$ lie in $k$, so Lemma~\ref{tri}, applied in rank one, shows that over $\bar k$ the observation $\Y_{C^{(r)},l}(\xi)$ generates the same field as $\xi$ and the values $e_r^{[a]}(\xi)$ with $0\le a<l$, in both settings. Adjoining $\bar k$ does not change transcendence degrees over $k$, and in setting (F) the field $\bar k$ is already contained in $B=C$. Hence the left sides of Corollary~\ref{cor:carlitz} and of \eqref{eq:main} have the same transcendence degree over $B$, and case (b) of Theorem~\ref{thm:main} gives the corollary.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:denis}]
Take setting (N) with $S=\Cinf$, so that $h=0$, the arguments are the numbers $u_i$ and $B=k$, and take $r_i=1$ for all $i$. If the $u_i$ are linearly independent over $k$, then for every $j\ge1$ the span of the $u_i$ with $l_i\ge j$ has dimension equal to the number of these $u_i$, so the sum over $j$ in Corollary~\ref{cor:carlitz} is $l_1+\cdots+l_n$. Taking all $l_i=1$ gives \eqref{eq:denis}, and taking all $l_i=N+1$ gives \eqref{eq:denis-der}.
\end{proof}

For example, the two arguments $X$ and $X+c$ of Section~\ref{ssec:intro-families} form the family $S=\Cinf[[X]]$ of dimension one in setting (N), and $X$ and $X+c$ are linearly independent over $k$. Corollary~\ref{cor:carlitz} gives transcendence degree at least $1+2=3$ over $k$. Over $\Cinf$ the bound would be false, since $c$ and $e_C(c)=e_C(X+c)-e_C(X)$ are constants, and this is why the base field in setting (N) is $k$.

\subsection{Drinfeld modules of every rank}
Let $\phi$, $E$ and $\rho_j$ be as in Corollary~\ref{cor:single}. For a single module the period term $g$ of Theorem~\ref{thm:main} is explicit. Indeed the period assertion of Proposition~\ref{columns} gives $g=n_\lambda\sum_j\dim_{E_\lambda} C_{\lambda j}$ by using an adapted basis. The power map to the normalized arguments preserves the dimensions of spans since $E^m=E_\lambda$, and every level is repeated $m$ times. As $n_\lambda m=r$, case (a) of Theorem~\ref{thm:main} gives
\begin{equation}\label{one}
 \trdeg_B B(\Y_{\phi,l_i}(\xi_i):i)\ \ge\ h+r\sum_{j\ge1}\rho_j ,
\end{equation}
which is the first inequality of Corollary~\ref{cor:single}.

\begin{proof}[Proof of Corollary~\ref{cor:single}]
It remains to justify the two projected inequalities. Retain independent arguments by decreasing length as in the proof of Theorem~\ref{thm:main}(b), now over $E$. Each omitted argument is a linear combination of retained ones, so their varying parts still generate $S$. At length one discard at most $(r-1)\rho_1$ quasi-logarithms by \eqref{tel}. For arbitrary lengths use Lemma~\ref{tri} and discard at most $(r-1)\sum_j\rho_j$ coefficients. A field generated by adjoining $d$ elements has relative transcendence degree at most $d$. This proves both inequalities.
\end{proof}

For example, adjoining the observations at a basis of the period lattice to length $l$ contributes exactly $lr^2/[E:k]$ by \eqref{one} and Lemma~\ref{isog}, since an $E$-basis of the rational lattice suffices and each actual period contributes at most $rl$ by \eqref{tel}. If all the other lengths are $l$ and $d$ is the dimension of their span modulo $k\Lambda_\phi$, the lower bound with this field adjoined becomes
\[
 h+l r^2/[E:k]+lr d.
\]
For $h=0$ and algebraic endpoints this is an equality by choosing $d$ lifts and using \eqref{tel} to eliminate the inputs. The length one case gives the period and logarithm count of Chang and Papanikolas \cite[Theorems~1.2.2 and~1.2.3]{changpapanikolas2012}. The higher order observations are intrinsic Taylor coefficients in $t$. Lemma~\ref{tri} concerns coefficient derivatives with fixed argument. A total derivative of a varying logarithm requires also differentiating the argument.

\subsection{Carlitz periods}
The proof of Corollary~\ref{cor:periods} illustrates the difference between differentiating the coefficients of a series and differentiating a value. We keep the element $\lambda_\theta$ with $\lambda_\theta^{q-1}=-\theta$ of Section~\ref{ssec:intro-consequences}.

Let $F_1=\kinf(\lambda_\theta)$. Since $\abs{\lambda_\theta}=q^{1/(q-1)}$, the powers $\lambda_\theta^i$ with $0\le i<q-1$ have absolute values in distinct cosets of $q^{\mathbb Z}$, so $\abs{\sum_if_i\lambda_\theta^i}=\max_i\abs{f_i}\abs{\lambda_\theta}^i$ for $f_i\in\kinf$. We define a ring homomorphism $\mathsf D\colon F_1\to F_1[[w]]$ which extends $f(\theta)\mapsto f(\theta+w)$ on $k$. For $f=\sum_{n\ge n_0}c_n\theta^{-n}\in\kinf$ let $\mathsf D(f)=\sum_nc_n(\theta+w)^{-n}$, expanded in $w$. The coefficient of $w^j$ is $\sum_nc_n\binom{-n}j\theta^{-n-j}$, which converges and has absolute value at most $q^{-j}\abs f$, and $\mathsf D$ is a ring homomorphism on $\kinf$ by continuity. Let $\beta\in\mathbb Z_p$ be the inverse of $q-1$, let $(1+X)^{\beta}=\sum_j\binom\beta jX^j\in\mathbb F_p[[X]]$ be the reduction of the binomial series, and let $\Lambda=\lambda_\theta(1+w/\theta)^\beta$. Then $\Lambda^{q-1}=\lambda_\theta^{q-1}(1+w/\theta)=-(\theta+w)$, so $\mathsf D(\sum_if_i\lambda_\theta^i)=\sum_i\mathsf D(f_i)\Lambda^i$ defines a ring homomorphism on $F_1=\kinf[T]/(T^{q-1}+\theta)$. The coefficients of $\Lambda^i$ have absolute value at most $\abs{\lambda_\theta}^i$, so the coefficient of $w^j$ in $\mathsf D(f)$ has absolute value at most $\abs f$ for every $f\in F_1$. We write $f^{(j)}$ for this coefficient. On $k$ it is the hyperderivative $f^{[j]}$, and the family $(f^{(j)})_j$ is the family of hyperderivatives on $F_1$ considered in \cite{maurischat2022}.

Let $\varpi\in F_1$ be a nonzero period of $e_C$, for instance $\varpi=\widetilde\pi$ \cite[Chapter~3]{goss1996}, and let $Z(w)=\mathsf D(\varpi)=\varpi+Z_+(w)$ with $Z_+\in wF_1[[w]]$. Since $e_C(\varpi)=\sum_j\varpi^{q^j}/D_j$ converges, and each coefficient of $\mathsf D$ is a bounded additive map, applying $\mathsf D$ termwise gives
\[
0=\mathsf D(e_C(\varpi))=\sum_{j\ge0}\frac{Z(w)^{q^j}}{D_j(\theta+w)}=e_{1,w}(\varpi)+e_{1,w}(Z_+),
\]
where $e_{1,w}$ is the Carlitz series with $\theta$ replaced by $\theta+w$ and the last equality uses additivity. By definition $e_{1,w}(\varpi)=\sum_ae_C^{[a]}(\varpi)w^a$. In $e_{1,w}(Z_+)=Z_++\sum_{j\ge1}Z_+^{q^j}/D_j(\theta+w)$ the coefficient of $w^a$ equals $\varpi^{(a)}$ plus a polynomial over $k$ in $\varpi^{(1)},\ldots,\varpi^{(a-1)}$, because $Z_+^{q^j}$ involves only coefficients $\varpi^{(b)}$ with $bq^j\le a$. Hence $e_C^{[a]}(\varpi)=-\varpi^{(a)}$ plus such a polynomial for $a\ge1$, while $e_C^{[0]}(\varpi)=0$, and for every $N$
\[
k\bigl(\varpi,e_C^{[1]}(\varpi),\ldots,e_C^{[N]}(\varpi)\bigr)=k\bigl(\varpi,\varpi^{(1)},\ldots,\varpi^{(N)}\bigr).
\]
By Corollary~\ref{cor:carlitz} with a single rank $r=1$, length $N+1$ and the single input $\varpi\ne0$, this field has transcendence degree at least $N+1$. Hence $\varpi,\varpi^{(1)},\ldots,\varpi^{(N)}$ are algebraically independent over $k$ for every $N$.
This proves the assertion of Corollary~\ref{cor:periods} on the hyperderivatives of $\widetilde\pi$. More generally, for independent algebraic inputs $\alpha_i$ over $k$, the list $\varpi,\alpha_1,\ldots,\alpha_n$ is linearly independent over $k$ since $\varpi$ is transcendental. Give it arbitrary positive lengths. At the period the order zero output is zero. The period itself and its derivatives of positive order below its length, together with the coefficient derivatives at the $\alpha_i$ including order zero, are therefore algebraically independent by the same count. In particular $e_C(1)$ and $\widetilde{\pi}$ are algebraically independent for every $q$. For $q\ge3$ this is due to Denis \cite[Corollary~2(a)]{denis1995}. The statement with the period of length one and arbitrary equal lengths at algebraic inputs appears in \cite{todorov2026factorial}.

\subsection{Iterated exponentials}
\begin{proof}[Proof of Corollary~\ref{cor:iterations}]
We argue by induction on $n$, starting with the empty list. Assume that $z_1,\ldots,z_{n-1}$ are algebraically independent over $k$. Then $1,z_1,\ldots,z_{n-1}$ are linearly independent over $k$, since a linear relation would be an algebraic relation among the $z_i$. The field generated by these $n$ elements together with their exponentials is $k(z_1,\ldots,z_n)$, and by Corollary~\ref{cor:denis} its transcendence degree is at least $n$.
\end{proof}

\subsection{Trees of values}
The same induction applies to all the independent observations in \eqref{one}. This gives an example in which the number of independent elements grows with the derivative order at each vertex. Let $\phi$ be a Drinfeld module and let $H$ be the set of $u\in\Cinf$ with $e_\phi(u)\in\bar k$. This is an $E$-vector space by additivity, the endomorphism identity and division by $\phi_a$ for nonzero $a\in A$. Let $B_\phi$ be the field over $\bar k$ generated by $\Y_{\phi,l}(w)$ for all $w\in H$ and $l\ge1$.

For an input $u$ and a positive length $l$, take the following $rl$ outputs:
\[
 e_\phi(u),\quad F_1(u),\ldots,F_{r-1}(u),\quad
 \Dt aG_{\phi,u}(\theta),
\]
where $1\le a<l$. Here the final columns are read entry by entry. With $u$ given, these outputs recover the entire list $\Y_{\phi,l}(u)$ by \eqref{tel}.

\begin{corollary}\label{cor:trees}
Take finitely many algebraic roots independent over $E$. At each vertex $u$ choose a positive integer $l(u)$ and take the displayed outputs as its children. The values at all vertices other than the roots are algebraically independent over $B_\phi$.
\end{corollary}
\begin{proof}
We first show that for a finite list $u_i$ independent modulo $H$, the outputs of the specified lengths are independent over $B_\phi$ provided the $u_i$ are algebraic over the field generated by $B_\phi$ and those outputs. To justify the finite count, consider any finite set of coefficients from $B_\phi$ and include also the finitely many coefficients needed in equations of algebraicity for the inputs. All of them belong, up to algebraic extension, to the field generated by observations of a common length $b$ at a finite $E$-independent list $w_1,\ldots,w_s\in H$, by Lemma~\ref{isog}. The transcendence degree of this field is at most $rsb$, because the endpoints are algebraic and the inputs are recovered by \eqref{tel}. The combined input list is independent, so \eqref{one} requires at least $rsb+r\sum_i l(u_i)$ dimensions. Since the inputs are algebraic over the chosen field with the outputs adjoined, the outputs must supply all $r\sum_i l(u_i)$ dimensions. This applies to every finite choice of coefficients.

By the projected length one inequality, $H\cap\bar k=\{0\}$. Thus the roots are independent modulo $H$. Suppose all values produced through depth $a$ are independent over $B_\phi$. Then the vertices at depths zero through $a$ are independent modulo $H$, since any relation involving a nonroot would give a linear relation over $B_\phi$, and a relation involving only roots has already been excluded. Use all these vertices as the input list. Each input is either algebraic or already one of the outputs of that list. The first paragraph proves independence through depth $a+1$. Induction proves the claim, since every finite collection occurs at finite depth.
\end{proof}

For length one, the tree of exponentials and quasi-logarithms is the one considered by Baker \cite[Theorem~C]{baker2026rank}. The use of all finite lengths in $B_\phi$ and the freedom to choose the length separately at each vertex follow from the filtration in \eqref{one}.

\subsection{Several period fields}\label{ssec:periodfields}
One may add observations of any desired periods as additional constant arguments in setting (N). For example, take all lengths one and include bases of the period lattices of the original modules. Let $P$ denote the joint field of periods and quasi-periods over $\bar k$. For each normalized class let $d_\lambda$ be the dimension of the normalized input span modulo $P_\lambda$, and let $R^*=\sum_\lambda n_\lambda\sum_{j\ge1}d_{\lambda j}$. The normalized period lists span $P_\lambda$ at every occupied level, since an isogeny identifies rational period spaces and \eqref{midentity} maps the power of that space onto the normalized one. Thus $\mathcal P$ and $P$ are algebraically equivalent, by Lemmas~\ref{isog} and~\ref{reshape}. Formula \eqref{jointineq} gives
\[
 \trdeg_k P(\Y_{\phi_i,1}(\xi_i):i)\ge\trdeg_k P+h+R^*.
\]
If only the exponential values and arguments are retained in addition to $P$, then
\begin{equation}\label{familyend}
 \trdeg_k P(\xi_i,e_{\phi_i}(\xi_i):i)\ge\trdeg_k P+h+\sum_\lambda d_\lambda .
\end{equation}
Indeed, select independent images modulo periods in order of decreasing $m_i$. Each selected index contributes $m_i n_\lambda=r_i$ to $R^*$, and their number in that class is $d_\lambda$. Their full columns together with the periods recover all omitted observations up to algebraic extension by the comparison lemmas. Adjoining the missing quasi-logarithms at these selected indices costs at most $\sum_{\rm selected}(r_i-1)=R^*-\sum_\lambda d_\lambda$. This proves \eqref{familyend}. At $h=0$ these are the bounds of Baker \cite[Theorem~D]{baker2026rank}, expressed through the joint period field. Computing this field for a given collection is a separate question.

\subsection{Analytic subvarieties of graphs}
We keep the notation of Corollary~\ref{cor:intersections}, and we assume that the radii of the polydisc $\mathbb B$ lie in $|\Cinf^\times|$. We write $U_{r,i}$, with $1\le i\le n_r$, for the coordinates $U_i$ with $r_i=r$, and similarly $l_{r,i}$ for their lengths. Write $\mathcal A$ for its reduced affinoid algebra and $\mathcal T$ for that of the polydisc.
\begin{proof}[Proof of Corollary~\ref{cor:intersections}]
Let $\fP$ be the prime defining $Y$, write $\mathcal A=\mathcal T/\fP$, and let $h=\dim\mathcal A$. Choose a maximal ideal $\fm$ of $\mathcal A$ of height $h$. Since $\Cinf$ is algebraically closed, $\fm$ is the ideal of a point $a\in\mathbb B$, and by Fact~\ref{fact:affinoid}(e) the completion $\hat{\mathcal A}$ of $\mathcal A_\fm$ is $\Cinf[[U-a]]/\fP\Cinf[[U-a]]$. It has dimension $h$, so it has a minimal prime $\fp'$ with $\dim\hat{\mathcal A}/\fp'=h$. Let $\cO=\hat{\mathcal A}/\fp'$, a formal local domain of dimension $h$ over $\Cinf$, let $x_{r,i}\in\fm_\cO$ be the image of $U_{r,i}-a_{r,i}$, and let $\xi_{r,i}=a_{r,i}+x_{r,i}$. The $x_{r,i}$ topologically generate $\cO$.

The completion $\hat{\mathcal A}$ is flat over the domain $\mathcal A_\fm$, so by going down the minimal prime $\fp'$ contracts to the zero ideal of $\mathcal A_\fm$. Hence $\mathcal A\to\cO$ is injective. For every nonzero $c\in k_r^{n_r}$ the element $\sum_ic_iU_{r,i}$ is nonzero in $\mathcal A$ by hypothesis, so $\sum_ic_i\xi_{r,i}\ne0$ in $\cO$, and every sublist remains independent.

The Taylor expansion at $a$ of an entire function $F$ on $\Cinf$, followed by the substitution of $x$ for $U-a$, defines an element $F(\xi)$ of $\cO$. The map $F\mapsto F(\xi)$ is a ring homomorphism compatible with composition with polynomials, and for additive $F$ it gives $F(a)+F(x)$. In particular the elements $e_r^{[a]}(\xi_{r,i})$ of Corollary~\ref{cor:carlitz} are the images of the functions $e_r^{[a]}(U_{r,i})$ under $\mathcal T\to\cO$. For every $P$ vanishing on $W$ the function $P(U,\varphi(U))$ lies in $\fP$, so $P(\xi,\varphi(\xi))=0$ in $\cO$. Hence the point $(\xi,\varphi(\xi))$ of $\Frac(\cO)$ lies on $W$, and
\[
\trdeg_kk\bigl(\xi_{r,i},e_r^{[a]}(\xi_{r,i})\bigr)=\trdeg_{\bar k}\bar k\bigl(\xi_{r,i},e_r^{[a]}(\xi_{r,i})\bigr)\le\dim W .
\]
Since the $\xi_{r,i}$ are linearly independent over $k_r$ in each block, Corollary~\ref{cor:carlitz} in setting (N) bounds the left side from below by $h+\sum_{r,i}l_{r,i}$, and $h=\dim Y$.
\end{proof}

\section{Formal verification}\label{sec:formal}

All theorems and corollaries of this paper have been formalized in the Lean~4 proof assistant \cite{demoura2021lean4}, using the Mathlib library \cite{mathlib2020}. The Lean source is available on \href{https://github.com/atodorov284/unified-drinfeld-schanuel}{GitHub} and archived on Zenodo \cite{unifieddrinfeldschanuel}. It has been independently verified and registered in the Palomar registry of machine-checked Lean formalizations as entry \texttt{PALOMAR-2026-12-24-000297}, version~1 \cite{palomar2026unifiedschanuel}. It is written for Lean version 4.36.0, Mathlib commit \texttt{fc4f59e} and version 4.36.0 of the Tau Ceti library, and it consists of about 200 files. It contains no unproved statements, and every theorem depends only on the three standard axioms of Lean, namely propositional extensionality, the axiom of choice and the soundness of quotients. The two theorems on Galois representations of Section~\ref{sec:galois}, Pink's open image theorem and the Tate conjecture for Drinfeld modules, are not formalized. They are stated as propositions and appear as hypotheses of the formal versions of Theorem~\ref{thm:main}(a), of the bounds of Section~\ref{ssec:periodfields} and of Corollaries~\ref{cor:single} and~\ref{cor:trees}. The Kummer argument of Section~\ref{sec:galois} is formalized. In this section we describe how the objects of the paper are represented and how the formal statements relate to the results above. The use of AI tools in this work is described in the Declarations at the end of the paper.

\subsection{The formal statements}

In the formalization, $\Fq$ is an arbitrary finite field and $k$ is the field of rational functions over it. The statements in setting (N) do not use a particular construction of $\Cinf$. Instead they hold for every complete, algebraically closed, ultrametric field $K$ over $k$ in which $\abs\theta=q$ and every nonzero constant has absolute value one. Since $\Cinf$ is such a field, the formal statements contain the results as stated in this paper. The coefficient hyperderivatives are defined through the substitution $\theta\mapsto\theta+w$.

A Drinfeld module is given by a power $Q_0$ of $q$ and coefficients $\kappa_1,\ldots,\kappa_r$ that are algebraic over $k$, with $\kappa_r\ne0$, as in Section~\ref{ssec:intro-drinfeld}. The coefficients of the exponential are defined by the recursion \eqref{crec}, and the series $\gamma_{\phi,j,a}$ by \eqref{eq:gamma}. A formal family is a quotient $S=C[[X_1,\ldots,X_n]]/\fp$ by a prime ideal with $x_i=X_i\bmod\fp$, which is no loss of generality because the $x_i$ topologically generate $S$. An additive series is evaluated at $\xi_i=a_i+x_i$ by formal substitution of $x_i$ and by a convergent sum at $a_i$, as in Section~\ref{ssec:intro-families}, and the convergence of every such sum is proved.

The lower bounds are stated in the following equivalent form. For every integer $h$ at most the Krull dimension of $S$, there are $h+\Delta$ entries of the observations that are algebraically independent over $B$. The formal version of Theorem~\ref{thm:main}(a) concerns modules over $\Fq[T]$, as in the paper, and holds for every choice of the normalizations and of the isogeny classes with their representatives, whose existence is also proved. The hypotheses corresponding to Pink's theorem and the Tate conjecture are quantified over finitely generated extensions of $k$. In the second assertion of Theorem~\ref{thm:transfer}, the hypothesis on the generating functions is required for every $k$-embedding of the algebraic closure of $k$ into the auxiliary field $M$. Corollary~\ref{cor:denis} is stated by saying that among the arguments $u_i$ and the values $e_C^{[a]}(u_i)$ with $0\le a<l_i$ there are $l_1+\cdots+l_n$ elements that are algebraically independent over $k$. The conjectures \eqref{eq:denis} and \eqref{eq:denis-der} for $N=p-1$ are stated separately, as lower bounds for the transcendence degree over $k$, with the hyperderivatives $e_C^{[a]}$, which differ from the ordinary derivatives of order below $p$ by the invertible factors $a!$.

\subsection{Checking the statements}

A formal proof is only as reliable as the formal statement it proves. To make the statements easy to check, the repository contains a file \texttt{Challenge.lean} that states the principal results using only Mathlib, together with every definition they use, while their proofs are omitted. These are Theorem~\ref{thm:main}, both assertions of Theorem~\ref{thm:transfer}, Corollary~\ref{cor:denis} with the two conjectures, Corollary~\ref{cor:iterations}, and statements showing that the hypotheses can be satisfied and that every series defining a value converges. The tool \texttt{lake comparator} checks that the formal development proves exactly these statements, with the same definitions. The remaining corollaries are formalized in the same development, with statements that use the same definitions.

\subsection{Correspondence with the paper}

The formal proofs follow the arguments of the paper. The proof of Theorem~\ref{thm:transfer} follows Sections~\ref{sec:series} to~\ref{sec:transfer}, the proof of Theorem~\ref{thm:main}(a) follows Sections~\ref{sec:norm} to~\ref{sec:joint}, the proof of Theorem~\ref{thm:main}(b) follows Section~\ref{sec:scalar}, and the consequences follow Section~\ref{sec:consequences}. Table~\ref{tab:lean} lists the formal statements. Their names are in the namespace \texttt{UnifiedDrinfeldSchanuel}, and the suffixes \texttt{\_arith} and \texttt{\_rel} mark the settings (N) and (F).

\begin{table}[!ht]
    \centering
    \caption{Formal statements of the results.}\label{tab:lean}
    \vspace{0.5em}
    \renewcommand{\arraystretch}{1.25}
    \small
    \begin{tabular}{@{}l@{\hspace{2em}}l@{}}
        \toprule
        Result & Lean declarations\\
        \midrule
        Theorem~\ref{thm:main}(a) & \texttt{mainA\_drinfeld\_arith}, \texttt{mainA\_drinfeld\_rel}\\
        Theorem~\ref{thm:main}(b) & \texttt{mainB\_carlitz\_arith}, \texttt{mainB\_carlitz\_rel}\\
        Corollary~\ref{cor:denis} & \texttt{denis\_schanuel}\\
        Conjecture \eqref{eq:denis} & \texttt{denis\_schanuel\_conjecture}\\
        Conjecture \eqref{eq:denis-der} for $N=p-1$ & \texttt{denis\_schanuel\_derivatives}\\
        Corollary~\ref{cor:carlitz} & \texttt{carlitz\_schanuel\_arith}, \texttt{carlitz\_schanuel\_rel}\\
        Corollary~\ref{cor:single} & \texttt{single\_rank\_*}, \texttt{single\_exp\_*}, \texttt{single\_sep\_*}\\
        Corollary~\ref{cor:periods} & \texttt{carlitz\_periods}, \texttt{carlitz\_period\_hyperderivs},\\
        & \texttt{carlitz\_period\_ec\_one}\\
        Corollary~\ref{cor:iterations} & \texttt{iterated\_exponentials}\\
        Corollary~\ref{cor:intersections} & \texttt{analytic\_graph\_dim}\\
        Theorem~\ref{thm:transfer}, first assertion & \texttt{transfer\_arithmetic}, \texttt{transfer\_relative}\\
        Theorem~\ref{thm:transfer}, second assertion & \texttt{transfer2\_arithmetic}, \texttt{transfer2\_relative}\\
        Corollary~\ref{cor:trees} & \texttt{tree\_values}\\
        Section~\ref{ssec:periodfields} & \texttt{periodField\_obs\_arith}, \texttt{periodField\_exp\_arith}\\
        \bottomrule
    \end{tabular}
\end{table}
\FloatBarrier

\section*{Declarations}
Generative AI tools were used throughout the development of this work. The initial proof idea was obtained together with ChatGPT (Astra 6.3), and the mathematical arguments and abstractions were subsequently developed by the author with its assistance. The formalization in Lean~4 was carried out predominantly by AI agents using Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5, OpenAI Codex (Sol and Luna), DeepSeek V4 Flash and Gemini Helium.

The mathematical arguments and the correspondence between the statements in the manuscript in natural language and their formal Lean counterparts were assessed on multiple occasions using Claude Opus 5.5 and GPT-6.2 Sol. The formal proofs were checked by the Lean kernel, and the formalization was subsequently verified and registered in the Palomar registry.

The manuscript was prepared by the author with the assistance of GPT-6.2 Sol and Claude Opus 5.5.

\newcommand{\doi}[1]{doi:~\href{https://doi.org/#1}{\nolinkurl{#1}}}
\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}